\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Rare zeros of partial sums of the Riemann zeta function}
\newcommand{\TitleLines}{Rare zeros of partial sums\\[.1em]of the Riemann zeta function}
\newcommand{\ShortTitle}{Rare zeros of partial sums of the Riemann zeta function}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rad}{rad}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\oa}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1}{#2}}

\usepackage{tikz}
\newcommand{\dd}{\,d}
\newcommand{\ii}{\mathrm i}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}

\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}

\newcommand{\cU}{\mathcal U}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\wt}{\widetilde}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\sech}{\operatorname{sech}}
\newcommand{\ach}{\operatorname{arcosh}}
\newcommand{\half}{\tfrac12}
\begin{document}
\frontmatterRMF
\begin{abstract}
How many zeros of $\sum_{n\le X} n^{-z}$ lie to the right of $s$,
where $1/2<s<1$ is fixed? Put $B=(\log X)^{1/(1-s)}$. We give an
explicit $c_s>0$ for which the logarithm of their number per unit
height is asymptotic to $-c_s B/\log B$. This holds in every
interval of length $Y$ with $\log Y\ge0.71\,c_s B$. For
$s\le3/4$ we can replace $0.71$ by $0.60$.
We distribute the degree of a polynomial among groups of primes
and determine the best exponent for majorants by sums of
squares with a given bound on their frequencies. Assuming
the rational $abc$ inequality, we give a shorter sufficient
length than the optimum obtained with this degree constraint.

Viewed from a uniformly chosen such zero, the nearby zeros on the
scale $1/\log B$ concentrate on a periodic curve. It is the inverse
image of the Szeg\H{o} curve under an exponential map. We compute
the limiting measure and the spacing on the finer scale $1/\log X$
at all but a vanishing proportion of the neighbours. The proof
locates the primes responsible for cancellation and compares the
growth of a product with that of its remainder after truncation.

We also count points of prescribed value for the coefficients
of $\zeta^\alpha$, $\alpha>0$. For the corresponding random
multiplicative sums we determine the logarithmic size of the planar
density, including at zero. Between two thresholds we compare the
density and the conditional laws of the derivatives with those
of the infinite Euler product, with exponentially small error.
\end{abstract}
\begingroup\small\linespread{.94}\selectfont
\tableofcontents
\endgroup
\section{Zeros to the right of a fixed line}\label{sec:opening}

Draw the line $\Re z=3/4$ and mark the zeros of
\[
                         \zeta_X(z)=\sum_{n\le X} n^{-z}
\]
to its right. How far up the page must one look to see a
representative sample? What does the picture look like if one
zooms in at one of the marks?

For fixed $X$, the mean number of zeros per unit height over
the whole plane is $\log\lfloor X\rfloor/(2\pi)$
\cite[Theorem~2]{GonLed}. As $X$ grows, the fraction of this
mean density outside any fixed neighbourhood of $\Re z=1/2$
tends to zero \cite[Theorem~2.4]{Dubon}. We shall count the
zeros that remain in the right tail. We give a sufficient
length for the interval of observation. The height of the
first such zero is a different question.

\subsection{A count uniform in the starting height}

Throughout, zeros are counted with multiplicity and $X$ tends
to infinity through real values. Fix $1/2<s<1$ and put
\begin{equation}\label{eq:scales}
 L=\log X,\qquad B=L^{1/(1-s)},\qquad R=\log B,\qquad
 V=\frac L R,\qquad N=\frac B R .
\end{equation}
Thus $B^{1-s}=L$ and $B^s V=N$. The choice of $B$ makes the
sum of $p^{-s}$ over the primes between $B$ and $2B$ of order
$V$. Their number is asymptotic to $N$.

We first compute the rate in the count. Define
\begin{equation}\label{eq:bessel}
 I_0(t)=\int_{-\pi}^{\pi} e^{t\cos\theta}\frac{\dd\theta}{2\pi},
 \qquad C_s=\int_0^\infty\log I_0(y^{-s})\,\dd y .
\end{equation}
The integral converges since $0\le\log I_0(t)\le
\min(|t|,t^2/4)$ by the power series and the integral formula.
Let $\kappa$ be the positive solution of
\begin{equation}\label{eq:kappa}
       -\kappa=1+\log\kappa,\qquad \kappa=0.27846\ldots .
\end{equation}
For any real $U$ and $Y>0$ write $n_X(s;U,Y)$ for the number
of zeros of $\zeta_X$ in
\[
          \Re z\ge s,\qquad U<\Im z\le U+Y .
\]

For the length of the interval we use
\begin{equation}\label{eq:length}
 p_s=\frac1{1-s},\qquad
 B_s=\int_0^\infty\sech^{p_s}v\,\dd v,\qquad
 d_s=\min\left\{\delta_s,\frac1{2B_s}\right\},\quad
 \delta_s=\begin{cases}0.60&s\le3/4,\\0.71&s>3/4.\end{cases}
\end{equation}

\begin{thm}\label{thm:count}
Set
\[
             c_s=(1-s)(s/C_s)^{s/(1-s)}\kappa^{1/(1-s)}.
\]
If $\liminf_{X\to\infty}(\log Y)/B\ge d_s c_s$, then
uniformly in $U$,
\begin{equation}\label{eq:count}
             \log\frac{n_X(s;U,Y)}{Y}=-(c_s+o(1))N .
\end{equation}
\end{thm}

For $s=3/4$, the answer is
\[
       \log\frac{n_X(3/4;U,Y)}Y
       \sim -\frac{c_{3/4}(\log X)^4}{4\log\log X}.
\]
Here $B_{3/4}=2/3$ by putting $t=\tanh v$ in
\eqref{eq:length}. One can take
$Y=\exp(0.60\, c_{3/4}(\log X)^4)$.
For $s$ close to $1/2$ the bound $1/(2B_s)$ is better,
approaching $1/2$. It uses a construction with polynomials
in the squared modulus of an average. The bound $\delta_s$
uses polynomials in the individual phases and a
finite calculation with rational numbers. A variational
formula in \eqref{eq:chi} gives a smaller coefficient still.
We do not know the shortest possible length.

The proportion of zeros in this interval of heights that lie
to the right of $s$ has the same logarithmic asymptotic. Indeed
the total number in the interval is
$Y\log\lfloor X\rfloor/(2\pi)+O(X)$ by the argument of
\cite[Theorem~2]{GonLed} with truncation point $\lfloor X\rfloor$.
Apply the count at the two heights, using conjugation for
negative heights and splitting at zero if necessary. Either
endpoint convention follows by taking one-sided limits. Heights
of absolute value at most two cost $O(X)$ by the same count
at a fixed larger height. The polynomial is positive on the
real axis.

\subsection{The view from a zero}

Choose $\rho$ uniformly from the zeros counted in
Theorem~\ref{thm:count}. Around this centre we count \emph{all}
zeros $\rho'$ of $\zeta_X$, including those to the left of $s$
or outside the original interval of heights. Define
\begin{equation}\label{eq:cloud}
       \xi'=R(\rho'-\rho),\qquad
       \cZ_\rho=\frac1V\sum_{\rho'}\delta_{\xi'} .
\end{equation}
Put
\begin{equation}\label{eq:amap}
 a(\xi)=-\kappa e^{-\xi},\qquad
 \Gamma=\{\xi:|a(\xi)|\le1,\ |a(\xi)e^{1-a(\xi)}|=1\}.
\end{equation}
Let $|d\xi|$ denote arc length on $\Gamma$. The curve has period
$2\pi i$. Its rightmost points are $2\pi i k$ and its corners
are $\log\kappa+(2k+1)\pi i$, $k\in\Z$.

\begin{thm}\label{thm:cloud}
Under the hypotheses of Theorem~\ref{thm:count},
$R(\Re\rho-s)\to0$ in probability. For every continuous function
$\varphi$ of compact support in $\C$,
\begin{equation}\label{eq:limitcloud}
 \int\varphi\,\dd\cZ_\rho
       \ \longrightarrow\
   \frac1{2\pi}\int_\Gamma\varphi(\xi)|1-a(\xi)|\,|d\xi|
                      \quad\text{in probability}.
\end{equation}
The measure on the right has mass one per period.
\end{thm}

A vertical interval of length $2\pi/R$ thus contains about $V$
zeros near the curve when viewed from such a centre. More
precisely, one can use any fixed rectangle in $\xi$ of height
$2\pi$ whose two vertical edges lie strictly outside the range
$[\log\kappa,0]$ on opposite sides. Its boundary has zero
limiting mass. The scale of the individual spacings is $1/L$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
 \definecolor{wave}{HTML}{106583}
 \definecolor{point}{HTML}{A44323}
 \begin{scope}[x=2.7cm,y=2.7cm]
 \draw[->,black!55] (-.5,0)--(1.23,0) node[above,black] {$\Re z$};
 \draw[->,black!55] (0,-.59)--(0,.69) node[right,black] {$\Im z$};
 \draw[wave,thick] plot coordinates {
(1.00000,-0.00000) (0.96891,-0.03045) (0.93846,-0.05904) (0.90862,-0.08589)
(0.87939,-0.11109) (0.85074,-0.13474) (0.82266,-0.15693) (0.79514,-0.17773)
(0.76815,-0.19723) (0.74168,-0.21548) (0.71573,-0.23256) (0.69028,-0.24852)
(0.66531,-0.26342) (0.64082,-0.27731) (0.61680,-0.29024) (0.59323,-0.30227)
(0.57011,-0.31342) (0.54742,-0.32374) (0.52516,-0.33328) (0.50332,-0.34205)
(0.48188,-0.35011) (0.46086,-0.35748) (0.44022,-0.36418) (0.41998,-0.37026)
(0.40011,-0.37573) (0.38062,-0.38062) (0.36150,-0.38496) (0.34274,-0.38876)
(0.32433,-0.39205) (0.30628,-0.39485) (0.28857,-0.39718) (0.27120,-0.39906)
(0.25416,-0.40050) (0.23746,-0.40152) (0.22108,-0.40214) (0.20502,-0.40237)
(0.18927,-0.40223) (0.17384,-0.40173) (0.15872,-0.40088) (0.14390,-0.39970)
(0.12938,-0.39820) (0.11516,-0.39639) (0.10123,-0.39428) (0.08760,-0.39189)
(0.07425,-0.38921) (0.06118,-0.38627) (0.04839,-0.38308) (0.03589,-0.37963)
(0.02365,-0.37594) (0.01169,-0.37202) (-0.00000,-0.36788) (-0.01142,-0.36352)
(-0.02258,-0.35895) (-0.03348,-0.35419) (-0.04412,-0.34923) (-0.05450,-0.34408)
(-0.06462,-0.33875) (-0.07449,-0.33325) (-0.08411,-0.32758) (-0.09348,-0.32175)
(-0.10260,-0.31576) (-0.11147,-0.30962) (-0.12010,-0.30334) (-0.12849,-0.29691)
(-0.13663,-0.29036) (-0.14454,-0.28367) (-0.15220,-0.27686) (-0.15964,-0.26993)
(-0.16683,-0.26288) (-0.17379,-0.25573) (-0.18052,-0.24846) (-0.18702,-0.24110)
(-0.19328,-0.23364) (-0.19932,-0.22608) (-0.20513,-0.21844) (-0.21071,-0.21071)
(-0.21606,-0.20290) (-0.22119,-0.19501) (-0.22610,-0.18704) (-0.23078,-0.17901)
(-0.23523,-0.17091) (-0.23947,-0.16274) (-0.24349,-0.15452) (-0.24728,-0.14624)
(-0.25085,-0.13791) (-0.25421,-0.12952) (-0.25734,-0.12110) (-0.26026,-0.11262)
(-0.26296,-0.10411) (-0.26544,-0.09556) (-0.26770,-0.08698) (-0.26975,-0.07837)
(-0.27158,-0.06973) (-0.27319,-0.06107) (-0.27459,-0.05238) (-0.27578,-0.04368)
(-0.27674,-0.03496) (-0.27750,-0.02623) (-0.27803,-0.01749) (-0.27836,-0.00875)
(-0.27846,0.00000) (-0.27836,0.00875) (-0.27803,0.01749) (-0.27750,0.02623)
(-0.27674,0.03496) (-0.27578,0.04368) (-0.27459,0.05238) (-0.27319,0.06107)
(-0.27158,0.06973) (-0.26975,0.07837) (-0.26770,0.08698) (-0.26544,0.09556)
(-0.26296,0.10411) (-0.26026,0.11262) (-0.25734,0.12110) (-0.25421,0.12952)
(-0.25085,0.13791) (-0.24728,0.14624) (-0.24349,0.15452) (-0.23947,0.16274)
(-0.23523,0.17091) (-0.23078,0.17901) (-0.22610,0.18704) (-0.22119,0.19501)
(-0.21606,0.20290) (-0.21071,0.21071) (-0.20513,0.21844) (-0.19932,0.22608)
(-0.19328,0.23364) (-0.18702,0.24110) (-0.18052,0.24846) (-0.17379,0.25573)
(-0.16683,0.26288) (-0.15964,0.26993) (-0.15220,0.27686) (-0.14454,0.28367)
(-0.13663,0.29036) (-0.12849,0.29691) (-0.12010,0.30334) (-0.11147,0.30962)
(-0.10260,0.31576) (-0.09348,0.32175) (-0.08411,0.32758) (-0.07449,0.33325)
(-0.06462,0.33875) (-0.05450,0.34408) (-0.04412,0.34923) (-0.03348,0.35419)
(-0.02258,0.35895) (-0.01142,0.36352) (-0.00000,0.36788) (0.01169,0.37202)
(0.02365,0.37594) (0.03589,0.37963) (0.04839,0.38308) (0.06118,0.38627)
(0.07425,0.38921) (0.08760,0.39189) (0.10123,0.39428) (0.11516,0.39639)
(0.12938,0.39820) (0.14390,0.39970) (0.15872,0.40088) (0.17384,0.40173)
(0.18927,0.40223) (0.20502,0.40237) (0.22108,0.40214) (0.23746,0.40152)
(0.25416,0.40050) (0.27120,0.39906) (0.28857,0.39718) (0.30628,0.39485)
(0.32433,0.39205) (0.34274,0.38876) (0.36150,0.38496) (0.38062,0.38062)
(0.40011,0.37573) (0.41998,0.37026) (0.44022,0.36418) (0.46086,0.35748)
(0.48188,0.35011) (0.50332,0.34205) (0.52516,0.33328) (0.54742,0.32374)
(0.57011,0.31342) (0.59323,0.30227) (0.61680,0.29024) (0.64082,0.27731)
(0.66531,0.26342) (0.69028,0.24852) (0.71573,0.23256) (0.74168,0.21548)
(0.76815,0.19723) (0.79514,0.17773) (0.82266,0.15693) (0.85074,0.13474)
(0.87939,0.11109) (0.90862,0.08589) (0.93846,0.05904) (0.96891,0.03045)
(1.00000,0.00000)
 };
 \fill[point] (-.278465,0) circle (1.6pt)
       node[below left,black,inner sep=2pt] {$-\kappa$};
 \fill[point] (1,0) circle (1.6pt) node[below=2pt,black] {$1$};
 \end{scope}
 \begin{scope}[shift={(8.78cm,.86cm)},x=.65cm,y=1.62cm]
 \draw[->,black!55] (-6.64,0)--(7.02,0) node[below,black] {$\Im\xi$};
 \draw[->,black!55] (0,-1.48)--(0,.48) node[right,black] {$\Re\xi$};
 \draw[black!40,densely dashed] (-3.14159,0)--(-3.14159,-1.278465)
    --(3.14159,-1.278465)--(3.14159,0);
 \draw[wave,thick] plot coordinates {
(-6.28319,0.00000) (-6.22607,-0.00036) (-6.16895,-0.00142) (-6.11183,-0.00320)
(-6.05471,-0.00569) (-5.99759,-0.00889) (-5.94047,-0.01281) (-5.88335,-0.01745)
(-5.82623,-0.02281) (-5.76911,-0.02889) (-5.71199,-0.03569) (-5.65487,-0.04323)
(-5.59775,-0.05150) (-5.54063,-0.06051) (-5.48351,-0.07027) (-5.42639,-0.08077)
(-5.36927,-0.09203) (-5.31215,-0.10405) (-5.25503,-0.11684) (-5.19791,-0.13041)
(-5.14079,-0.14477) (-5.08367,-0.15992) (-5.02655,-0.17587) (-4.96943,-0.19263)
(-4.91231,-0.21023) (-4.85519,-0.22865) (-4.79807,-0.24793) (-4.74095,-0.26807)
(-4.68383,-0.28908) (-4.62671,-0.31099) (-4.56959,-0.33380) (-4.51247,-0.35753)
(-4.45535,-0.38221) (-4.39823,-0.40785) (-4.34111,-0.43447) (-4.28399,-0.46209)
(-4.22687,-0.49074) (-4.16975,-0.52045) (-4.11263,-0.55123) (-4.05551,-0.58312)
(-3.99839,-0.61615) (-3.94127,-0.65035) (-3.88415,-0.68576) (-3.82703,-0.72241)
(-3.76991,-0.76035) (-3.71279,-0.79962) (-3.65567,-0.84027) (-3.59855,-0.88235)
(-3.54143,-0.92592) (-3.48431,-0.97104) (-3.42719,-1.01777) (-3.37007,-1.06619)
(-3.31295,-1.11638) (-3.25583,-1.16842) (-3.19871,-1.22241) (-3.14159,-1.27846)
(-3.08447,-1.22241) (-3.02735,-1.16842) (-2.97023,-1.11638) (-2.91311,-1.06619)
(-2.85599,-1.01777) (-2.79887,-0.97104) (-2.74175,-0.92592) (-2.68463,-0.88235)
(-2.62751,-0.84027) (-2.57039,-0.79962) (-2.51327,-0.76035) (-2.45615,-0.72241)
(-2.39903,-0.68576) (-2.34191,-0.65035) (-2.28479,-0.61615) (-2.22767,-0.58312)
(-2.17055,-0.55123) (-2.11344,-0.52045) (-2.05632,-0.49074) (-1.99920,-0.46209)
(-1.94208,-0.43447) (-1.88496,-0.40785) (-1.82784,-0.38221) (-1.77072,-0.35753)
(-1.71360,-0.33380) (-1.65648,-0.31099) (-1.59936,-0.28908) (-1.54224,-0.26807)
(-1.48512,-0.24793) (-1.42800,-0.22865) (-1.37088,-0.21023) (-1.31376,-0.19263)
(-1.25664,-0.17587) (-1.19952,-0.15992) (-1.14240,-0.14477) (-1.08528,-0.13041)
(-1.02816,-0.11684) (-0.97104,-0.10405) (-0.91392,-0.09203) (-0.85680,-0.08077)
(-0.79968,-0.07027) (-0.74256,-0.06051) (-0.68544,-0.05150) (-0.62832,-0.04323)
(-0.57120,-0.03569) (-0.51408,-0.02889) (-0.45696,-0.02281) (-0.39984,-0.01745)
(-0.34272,-0.01281) (-0.28560,-0.00889) (-0.22848,-0.00569) (-0.17136,-0.00320)
(-0.11424,-0.00142) (-0.05712,-0.00036) (0.00000,0.00000) (0.05712,-0.00036)
(0.11424,-0.00142) (0.17136,-0.00320) (0.22848,-0.00569) (0.28560,-0.00889)
(0.34272,-0.01281) (0.39984,-0.01745) (0.45696,-0.02281) (0.51408,-0.02889)
(0.57120,-0.03569) (0.62832,-0.04323) (0.68544,-0.05150) (0.74256,-0.06051)
(0.79968,-0.07027) (0.85680,-0.08077) (0.91392,-0.09203) (0.97104,-0.10405)
(1.02816,-0.11684) (1.08528,-0.13041) (1.14240,-0.14477) (1.19952,-0.15992)
(1.25664,-0.17587) (1.31376,-0.19263) (1.37088,-0.21023) (1.42800,-0.22865)
(1.48512,-0.24793) (1.54224,-0.26807) (1.59936,-0.28908) (1.65648,-0.31099)
(1.71360,-0.33380) (1.77072,-0.35753) (1.82784,-0.38221) (1.88496,-0.40785)
(1.94208,-0.43447) (1.99920,-0.46209) (2.05632,-0.49074) (2.11344,-0.52045)
(2.17055,-0.55123) (2.22767,-0.58312) (2.28479,-0.61615) (2.34191,-0.65035)
(2.39903,-0.68576) (2.45615,-0.72241) (2.51327,-0.76035) (2.57039,-0.79962)
(2.62751,-0.84027) (2.68463,-0.88235) (2.74175,-0.92592) (2.79887,-0.97104)
(2.85599,-1.01777) (2.91311,-1.06619) (2.97023,-1.11638) (3.02735,-1.16842)
(3.08447,-1.22241) (3.14159,-1.27846) (3.19871,-1.22241) (3.25583,-1.16842)
(3.31295,-1.11638) (3.37007,-1.06619) (3.42719,-1.01777) (3.48431,-0.97104)
(3.54143,-0.92592) (3.59855,-0.88235) (3.65567,-0.84027) (3.71279,-0.79962)
(3.76991,-0.76035) (3.82703,-0.72241) (3.88415,-0.68576) (3.94127,-0.65035)
(3.99839,-0.61615) (4.05551,-0.58312) (4.11263,-0.55123) (4.16975,-0.52045)
(4.22687,-0.49074) (4.28399,-0.46209) (4.34111,-0.43447) (4.39823,-0.40785)
(4.45535,-0.38221) (4.51247,-0.35753) (4.56959,-0.33380) (4.62671,-0.31099)
(4.68383,-0.28908) (4.74095,-0.26807) (4.79807,-0.24793) (4.85519,-0.22865)
(4.91231,-0.21023) (4.96943,-0.19263) (5.02655,-0.17587) (5.08367,-0.15992)
(5.14079,-0.14477) (5.19791,-0.13041) (5.25503,-0.11684) (5.31215,-0.10405)
(5.36927,-0.09203) (5.42639,-0.08077) (5.48351,-0.07027) (5.54063,-0.06051)
(5.59775,-0.05150) (5.65487,-0.04323) (5.71199,-0.03569) (5.76911,-0.02889)
(5.82623,-0.02281) (5.88335,-0.01745) (5.94047,-0.01281) (5.99759,-0.00889)
(6.05471,-0.00569) (6.11183,-0.00320) (6.16895,-0.00142) (6.22607,-0.00036)
(6.28319,0.00000)
 };
 \foreach \a/\b in {-6.28319/{-2\pi},-3.14159/{-\pi},3.14159/{\pi},6.28319/{2\pi}}{
    \node[above,inner sep=2pt] at (\a,0){$\b$};}
 \foreach \a in {-6.28319,0,6.28319}
    \fill[point] (\a,0) circle (1.6pt);
 \foreach \a in {-3.14159,3.14159}
    \fill[point] (\a,-1.278465) circle (1.6pt);
 \node[below,fill=white,inner sep=2pt] at (0,-1.278465) {$\log\kappa$};
 \end{scope}
\end{tikzpicture}
\caption{The Szeg\H{o} curve in the $z$-plane (left) and two periods
of $\Gamma$ with height plotted horizontally (right). Under
$z=-\kappa e^{-\xi}$, the top points on the right go to
$-\kappa$ and the two corners go to $1$. The lines show the
limiting loci, with different scales on the two axes at right.}
\label{fig:curve}
\end{figure}

\subsection{Spacing at a typical neighbour}

We give the local statement with a fixed number of neighbours.
For $j\ge1$ an integer and $0<\eps<1$, say that a multiset of
points in $\C$ agrees with the lattice to precision $(j,\eps)$
if each open disk of radius $\eps$ about $2\pi i k$, $|k|\le j$,
contains one point counted with multiplicity, and the closed disk
of radius $(2j+1)\pi$ about zero contains no other points.

\begin{thm}\label{thm:spacing}
Use the same centre and put
\begin{equation}\label{eq:localpoints}
 \cL_{\rho'}=\{L(a(\xi')-1)(\rho''-\rho'):\zeta_X(\rho'')=0\}.
\end{equation}
For any compact set $K\subset\C$ and fixed $j,\eps$ as above,
the number of $\rho'$ with $\xi'\in K$ for which
$\cL_{\rho'}$ fails to agree with the lattice to precision
$(j,\eps)$, divided by $V$, tends to zero in probability.
We count $a(\xi')=1$ as a failure.
\end{thm}

Thus the regular spacing describes almost all the neighbours,
and those neighbours are simple. The exceptional set could
include the chosen centre. The difference is important because
the centre was selected from a very small fraction of all the
zeros. A deterministic result in Section~\ref{sec:clock} will
give the spacing even in the presence of an uncontrolled but
sparse set of zeros of an auxiliary function.

\section{Points of prescribed value}\label{sec:values}

The mechanism producing a zero changes if we ask the sum to
take a large prescribed value instead. There is a range in
between where the product alone determines the spacing, even
at the chosen centre.

\subsection{Counting in a strip}

Fix $\alpha>0$ and let $d_\alpha(n)$ be the coefficients of
$\zeta^\alpha$. At a prime $p$ they are given by
$d_\alpha(p^k)=\prod_{j=1}^k(1+(\alpha-1)/j)$.
Write
\[
                     P_X(z)=\sum_{n\le X}d_\alpha(n)n^{-z}.
\]
For a fixed $b>0$ let $n_X(w;s,b;U,Y)$ count the solutions of
\begin{equation}\label{eq:points}
 P_X(z)=w,\qquad s\le\Re z\le s+b,\quad U<\Im z\le U+Y.
\end{equation}
We continue to assume $1/2<s<1$ and use \eqref{eq:scales}.
The prescribed value may vary with $X$. We require
\begin{equation}\label{eq:target}
              x_X=\frac{\log|w|}{V}\ \longrightarrow\
              x\in[-\infty,\infty),\qquad \log 0=-\infty .
\end{equation}
There is no restriction on the argument of $w$.

The rate function for the primes will be
\begin{align}
 \Lambda(h)&=\int_0^\infty\log I_0(h\alpha y^{-s})\,\dd y
                         =C_s(\alpha h)^{1/s} \quad(h\ge0),\label{eq:mgf}\\
 I(q)&=\sup_{h\ge0}\{hq-\Lambda(h)\}
       =(1-s)(s/C_s)^{s/(1-s)}(q/\alpha)^{1/(1-s)}
                                     \quad(q\ge0).\label{eq:rate}
\end{align}
For $q>0$ the supremum is attained at $h=I'(q)$, and
$\Lambda'(h)=q$. To pass from the primes to the sum use
\begin{equation}\label{eq:H}
 H(x)=
 \begin{cases}
 \kappa & -\infty\le x\le-\kappa,\\
 |x| & -\kappa\le x\le1,\\
 e^{x-1} & x\ge1 .
 \end{cases}
\end{equation}
The two outer branches of $H$ come from truncation.

We use the explicit $d_s$ from \eqref{eq:length}. A more
precise pair of coefficients $\lambda_s,\chi_s$ and a
function $R_s$ will be
defined in \eqref{eq:ratio} and \eqref{eq:chi} below.
For the first reading it suffices to know that $0<\chi_s<d_s$,
$R_s(0)=1$ and $0<R_s(u)\le1$ for $u\ge0$.

\begin{thm}\label{thm:allcount}
Suppose \eqref{eq:target} holds, $q=H(x)$ and
$\liminf(\log Y)/B\ge c>0$.
If $c\ge\chi_s I(q)$, in particular if $c\ge d_s I(q)$,
then uniformly in $U$,
\begin{equation}\label{eq:allcount}
 \frac1Y n_X(w;s,b;U,Y)=\exp\big(-(I(q)+o(1))N\big).
\end{equation}
For all $c>0$ we have the upper bound in \eqref{eq:allcount}
with $I(q)$ replaced by
\begin{equation}\label{eq:shorter}
 J_c(q)=\inf_{u\ge0}\{2uc+R_s(u) I(q)\}.
\end{equation}
The lower bound in \eqref{eq:allcount} holds as soon as
$c>\lambda_s I(q)$, with $0<\lambda_s<\chi_s$.
\end{thm}

The two coefficients are optimal for two problems on a
product of circles. One asks for a polynomial majorant of
an event. The other asks for a polynomial weight concentrated
on that event. We specify the allowed polynomials in
Section~\ref{sec:obstacle} and prove the optimality statements
in Theorems~\ref{thm:optimal} and~\ref{thm:affinity}. We know
of no matching obstruction for the actual count. In fact
Section~\ref{sec:radicals} shows conditionally on the
rational $abc$ inequality how to pass below $\chi_s I(q)$
by combining two tests. This is the only conditional section.

In particular, taking $\alpha=1$ and $w=0$ gives
Theorem~\ref{thm:count}. Indeed for all $\alpha$ one can take
$b$ large enough that $\zeta(s+b)^\alpha<2$. The constant
term then dominates farther to the right. At $x=0$ the formula
gives only $\exp(o(N))$ per unit height. At the end of
the paper we determine the limiting number per unit height
for fixed targets and give the logarithmic asymptotic on a
different scale when $|\log|w||$ tends to infinity more slowly
than $V$. Those results require less height.

\subsection{The three possible contributions}

For $x\ne0$ assume $c\ge\chi_s I(q)$ and take $\rho$ uniformly among
the points in \eqref{eq:points}. Form \eqref{eq:cloud} with
$\rho'$ now running over \emph{all} $w$-points of $P_X$.
To describe the answer, consider first $x<1$ and set
\begin{equation}\label{eq:generalmap}
 \gamma=\begin{cases}-\kappa&x\le-\kappa,\\
                      x&-\kappa<x<1,\ x\ne0,\end{cases}
 \quad
 a_\gamma(\xi)=\gamma e^{-\xi},\quad
 u_\gamma=\Re a_\gamma,\quad
 h_q(\xi)=1+\log q-\Re\xi .
\end{equation}
Here $|\gamma|=q$. The function $u_\gamma$ comes from the
product of Euler factors and $h_q$ from the edge of the sum.
Write
\begin{equation}\label{eq:sectionpotential}
 U_\gamma(\xi)=
  \begin{cases}
    h_q(\xi)&\Re\xi\le\log q,\\
    \max(h_q(\xi),u_\gamma(\xi))&\Re\xi>\log q .
  \end{cases}
\end{equation}
The third contribution is the level of the prescribed value.
The resulting potential is
\begin{equation}\label{eq:targetpotential}
 W_x(\xi)=
 \begin{cases}
       \max(U_\gamma(\xi),x)& x<1,\ x\ne0,\\
       x+(-\Re\xi)_+ & x\ge1 .
 \end{cases}
\end{equation}

\begin{thm}\label{thm:allcloud}
Under the assumptions just given, $R(\Re\rho-s)\to0$ in probability
and
\begin{equation}\label{eq:allcloud}
   \cZ_\rho\ \longrightarrow\ \frac1{2\pi}\Delta W_x
                    \quad\text{vaguely in probability}.
\end{equation}
Here $\Delta=\partial_1^2+\partial_2^2$ in the sense of
distributions. The limiting measure has mass one per period.
For $x\le-\kappa$ it is the measure in \eqref{eq:limitcloud}.
For $x\ge1$ it is length on the imaginary axis divided by $2\pi$.
\end{thm}

To read the measure directly for $x<1$, take the arcs on which two
of the active functions in \eqref{eq:sectionpotential}
and \eqref{eq:targetpotential} exchange dominance. Away from the
intersections and corners the density with respect to arc length is
$|A(\xi)|/(2\pi)$, with
\begin{equation}\label{eq:factors}
\begin{array}{c|ccc}
\text{functions exchanging dominance}
  &h_q,\ u_\gamma & u_\gamma,\ x & h_q,\ x\\ \hline
 A(\xi)&a_\gamma(\xi)-1&-a_\gamma(\xi)&-1.
\end{array}
\end{equation}
For the last column to the left of $\log q$ one ignores
$u_\gamma$. For $x\ge1$ take $A=-1$.

\begin{thm}\label{thm:allspacing}
In the setting of Theorem~\ref{thm:allcloud}, take a compact
rectangle meeting just one regular arc of the limiting measure,
with boundary of limiting mass zero. Extend the corresponding
formula for $A$ to the rectangle. Then Theorem~\ref{thm:spacing}
holds there with
\[
             \{L A(\xi')(\rho''-\rho'):P_X(\rho'')=w\}
\]
in place of \eqref{eq:localpoints}. Moreover, if $-\kappa<x<1$
and $x\ne0$, then at the centre itself,
\begin{equation}\label{eq:atcentre}
       P_X(\rho+v/L)/w\ \longrightarrow\ e^{-xv}
               \quad\text{locally uniformly in probability}.
\end{equation}
\end{thm}

In \eqref{eq:atcentre}, local uniformity means convergence of the
supremum of the error on each fixed compact set of $v$ to zero
in probability. In particular the $w$-points in coordinates
$L(\rho''-\rho)$ are then close to the simple lattice
$(2\pi i/x)\Z$ in every fixed disk whose boundary misses the lattice.

\subsection{The phases at a rare zero}

For $w=0$ the phases at primes of size comparable to $B$
favour the negative real axis. For certain nonzero prescribed
values we can also describe the change of direction of this
bias. Write $\T=\{z:|z|=1\}$.
\begin{thm}\label{thm:phases}
Take the centre $\rho$ in Theorem~\ref{thm:allcloud} with
$x<1$, $x\ne0$ and $c>\chi_s I(q)$. Set $h_*=I'(q)$ and $\sigma=\gamma/q$,
so $\sigma=-1$ for $w=0$. For any continuous function $g$
of compact support on $(0,\infty)\times\T$,
\begin{multline}\label{eq:phases}
 \frac1N\sum_p g(p/B,p^{-\ii\Im\rho})\\
 \longrightarrow
 \int_0^\infty\int_{-\pi}^\pi
 g(y,e^{\ii\theta})
 \frac{\exp(\sigma h_*\alpha y^{-s}\cos\theta)}{I_0(h_*\alpha y^{-s})}
          \frac{\dd\theta}{2\pi}\,\dd y
             \quad\text{in probability}.
\end{multline}
\end{thm}
All sums indexed by $p$ are over primes. The theorem concerns
averages over many primes. It gives no assertion of independence
at a fixed list of primes. At $c=\chi_s I(q)$ there is
a version in which any finite list of averages concentrates
near a compact family of vectors. The same parameter must
describe the entire list, as made precise in
Theorem~\ref{thm:phasefamily}.

\section{Earlier results and the two scales in the proof}\label{sec:history}

\subsection{Counting and support}

For $X=o(Y)$ and $1/2\le s\le1$ an upper bound for
$n_X(s;0,Y)$ is
\[
                 O\big(Y\min(X,Y/X)^{1-2s}\log^5 Y\big).
\]
See Roy and Vatwani \cite[Theorems~1.3 and 2.2]{RoyPartial}
for the result of Gonek and Ledoan and an extension to
Dedekind zeta functions. The definition in \cite[(7)]{RoyPartial}
uses $\Re z>s$. For $s>1/2$ apply the uniform bound just to
the left of $s$ and pass to the limit. One can approach $Y$
from above to include the endpoint in height. At $s=1/2$
use the total count. This covers heights much shorter
than in Theorem~\ref{thm:count}, as well as lines much closer
to $1/2$. For fixed $s$ and $\log Y\asymp B$, the saving over
$Y$ here is exponential in $L$, whereas \eqref{eq:count} gives
the leading term of the logarithm on the larger scale $N$.
The starting height in \eqref{eq:count} is arbitrary.

For fixed $X$, the vertical mean belongs to the theory of
almost periodic functions of Jessen and Tornehave \cite{JesTor}.
Dubon \cite[Theorems~2.2 and 2.4]{Dubon} proves concentration of
the normalized vertical zero density by a criterion using prime
coordinates which occur only once. For $\zeta_X$, writing $J_X(s)$
for the vertical mean of $\log|\zeta_X(s+\ii t)|$, he obtains
local uniform convergence of $J_X(s)/\log X$ to $(1/2-s)_+$.
The second derivatives converge weakly to a unit mass at $1/2$.
The quantity in \eqref{eq:count} describes mass that vanishes in
this weak limit. In Section~\ref{sec:vertical} we give a direct
formula connecting local densities on the phase torus to vertical
means. There we take the limit in height first.

At a fixed integer cutoff $n\ge2$, Mora and Sepulcre
\cite[Remark~1 and Theorem~2]{MoraSep} give the exact count
$\lfloor T\log n/(2\pi)\rfloor$ up to height $T$ for infinitely
many choices of $T$, counting across the full strip of zeros.
A separate question is which real parts can be approached
by zeros. See \cite[Theorem~26]{DubonEt}, with the opposite
sign of the variable. For all sufficiently large fixed $n$ the
real parts are dense between their two extremes
\cite[(7)]{Mora2013}. This leaves open how often a given
interval of real parts is visited.

At the extreme right edge Montgomery \cite{MontZeros}
found zeros beyond $1+c\log\log X/\log X$ for fixed
$0<c<4/\pi-1$ and large $X$. For more general coefficients see
Roy and Vatwani \cite[discussion after (5) and Theorem~1.1]{RoyVat},
who also recall Montgomery's result. In our results the
line $s$ stays strictly between $1/2$ and 1. No conclusion at the
extreme edge follows by varying $s$ in the formulas.

\subsection{Large deviations of the product}

The integral in \eqref{eq:bessel} already occurs, after a change
of variable, in estimates for large deviations of values of
$\zeta$ and of random Euler products. See Hattori and Matsumoto
\cite{HatMat} for the Bohr--Jessen law, and Lamzouri
\cite[Theorems~1.1 and 1.9 and Remarks 1, 4 and 5]{Lam}. In
the notation of \cite[(1.5)]{Lam}, for a uniform phase with
real part $Z$,
\[
     G_Z(s)=\int_0^\infty\frac{\log I_0(t)}{t^{1+1/s}}\dd t
            =s C_s.
\]
With $\tau=qV/\alpha$ for fixed $q>0$, the exponent
$A_Z(s)\tau^{1/(1-s)}(\log\tau)^{s/(1-s)}$ is asymptotic
to $N I(q)$. Indeed $\log\tau\sim(1-s)R$. For the random
product one can take the cutoff much larger than $B$. For
$\zeta$ itself in an interval $[Y,2Y]$, when $\log Y\asymp B$
the error term $r(\log Y,\tau)$ in \cite[(1.6)]{Lam} is of
constant order, even for levels in the range of that estimate.
Our problem concerns the finite sum. On $-\kappa<x<1$ it has
the same rate at $|x|$ as the random product. The two outer
branches of \eqref{eq:H} quantify
the effect of cutting the Dirichlet series at $X$.

For the untruncated zeta function, the study of nonzero values
and their preimages includes the work of Borchsenius and Jessen
\cite{BorJes} and of Lamzouri, Lester and Radziwi\l\l{}
\cite[(1.2) and Theorem~1.3]{LamLR}.
Sections~\ref{sec:local}--\ref{sec:product} also give a local
comparison of the random sum with the infinite random product.
The positive densities near zero for the random sums in
\cite[Theorems~2.1 and 4.1]{PoulyPowers} on the right of $1/2$
concern displacements of at most a constant times
$\log\log X/\log X$. Here the displacement is fixed. Although
the infinite product is almost surely nonzero, the density of
the finite sum at zero remains positive, at the cost in
\eqref{eq:count} for $\alpha=1$.

\subsection{Why a section of the exponential occurs}

The number of primes of size $B$ is of order $N$, but at most
$(1+o(1))V$ factors of this size, counted with multiplicity, can
occur in one term of $P_X$. A configuration in which
\begin{equation}\label{eq:sumtilt}
          \alpha\sum_{l B\le p\le m B} p^{-s-\ii t}
                     \simeq -\tau V,\qquad 0<l<m<\infty ,
\end{equation}
has a useful feature. Here $\simeq$ describes the model, with the
estimates made precise below. Moving the argument by $\xi/R$
multiplies this prime sum by $e^{-\xi}$ up to $o(V)$ on compact
sets. Thus its contribution to the product resembles
$\exp(-\tau V e^{-\xi})$.

To see what a cutoff might do, replace $V$ by an integer $n$,
write $z=-\tau e^{-\xi}$, and examine
\begin{equation}\label{eq:taylor}
                E_n(z)=\sum_{j=0}^n\frac{(nz)^j}{j!}.
\end{equation}
The logarithms of the moduli of $e^{nz}$ and of the last term,
divided by $n$, are $\Re z$ and $1+\log|z|+o(1)$ for $z\ne0$.
On the negative real axis they agree to first order at
$z=-\kappa$. The curve of equality inside the closed unit disk
is precisely the limiting zero curve of Szeg\H{o}
\cite{SzExp}. See also \cite[pp.~2--4]{KKMM} for the classical
result and asymptotic analysis, and \cite{Fernandez} for a
broader treatment of sections of power series.

In the Dirichlet sum the factor sizes are unequal, and even the
terms with the same number of prime factors from the interval
in \eqref{eq:sumtilt} enter at different cutoffs. The argument
does not approximate the individual coefficients in
\eqref{eq:taylor}. We use the two upper bounds obtainable by
moving a line of integration in opposite directions. A tangency
forces the corresponding lower bounds in the sense of logarithmic
potentials. This proves the curve law. The spacing requires
more information about the effect of a sparse set of zeros,
supplied by a maximal Cauchy transform in
Section~\ref{sec:clock}.

There is a separate length constraint in producing the
configuration \eqref{eq:sumtilt}. To use a power $k$ of a sum
over these primes in a mean square on an interval of length $Y$,
one needs control of a polynomial of length
$\exp(k(R+O(1)))$. The power that detects an excursion to $q$
at cost $I(q)$ has $k/N$ close to $qI'(q)/2$. Here we first
let the powers of the individual phases have either sign.
We group the monomials by their total degrees of both signs
and distribute the available degree among blocks of primes.
A variational problem for the Poisson kernel tells us how
far this can go for majorants by sums of squares. For $s=3/4$
the resulting sufficient bound on $(\log Y)/B$ is less than
$0.60\,I(q)$, compared with $2I(q)$ for the single power.
The lower bound on the count uses a projection of the square
root of a probability density and requires even less degree.

Two earlier uses of polynomials help to distinguish our
optimizations. When only some moments are available one
can minimize the expectation of a polynomial majorant.
For an example concerning bits with limited independence
see \cite[(2.5) and (3.2)]{PYY}. Here the degree bounds
act on Fourier frequencies in many variables. For the lower
estimate, using a square to favour certain values is an idea
of the resonance method. See Soundararajan \cite[(1)]{SoundRes}
for a quotient of quadratic forms, Xu and Yang
\cite[Theorem~1.1]{XuDir} for maxima under multiplicative
twists, and Yang and Zhao \cite[Theorem~1.1]{YangZhao} for
maxima of zeta sections on the line $\Re z=1$. For counting
we must recover the probability cost of the values we favour.
This requires control of the size of the weight itself.

Sections~\ref{sec:obstacle}--\ref{sec:price} develop this
polynomial problem on products of circles. The reader interested
first in the geometry of the zeros can use just
Lemmas~\ref{lem:bandupper} and~\ref{lem:bandlower} and the
comparison \eqref{eq:strict} from those estimates, then
continue with the primes outside the band in
Section~\ref{sec:bands}.

\section{A product with a sharp cutoff}\label{sec:model}

We first give two analytic arguments used in both the counting
and the density problem. The first turns a bound for a product
on a displaced line into separate bounds for the sum and the
remainder. The second recovers the limiting distribution of
zeros from the side on which each bound holds.

\subsection{Two kernels}

Let $Q(z)=\sum_{n\ge1}c_n n^{-z}$ and denote its section at
$X$ by $F(z)$. Put $G=Q-F$ where the series converges, and
$L'=\log(\lfloor X\rfloor+1/2)$.

\begin{lem}\label{lem:kernel}
Suppose $\lambda$ is real, in a compact set disjoint from zero,
and that the series for $Q$ converges absolutely at $z$
and $z+\lambda/R$. Write $D_\lambda=F$ for $\lambda>0$
and $D_\lambda=G$ for $\lambda<0$. There is a kernel such that
\begin{equation}\label{eq:kernel}
 D_\lambda(z)=e^{\lambda L'/R}
   \int_\R Q(z+\lambda/R+\ii t)\,K_\lambda(t)\,\dd t,
 \qquad |K_\lambda(t)|\ll\min(R,1/|t|,X/t^2).
\end{equation}
In particular $\|K_\lambda\|_1\ll L$ and the prefactor is
$\exp(\lambda V+o(1))$.
\end{lem}

\begin{proof}
Take a smooth function $\chi$ on $\R$ equal to zero up to $-1$
and to one from 1 on. Put $\delta=1/(10X)$. Use Fourier inversion
on
\[
      e^{-\lambda v/R}\chi((\operatorname{sgn}\lambda)v/\delta)
\]
at $v=L'-\log n$. No such $v$ lies in the transition interval.
If the transform in the inversion with exponential $e^{\ii tv}$
is $\widehat k(t)$, including the constant of inversion, take
$K_\lambda(t)=e^{\ii t L'}\widehat k(t)$. The function and its
first two derivatives have $L^1$ norms $O(R),O(1),O(X)$,
respectively. These three bounds justify the inversion and
summation and give \eqref{eq:kernel}.
\end{proof}

Here is a convenient uniform version for random coefficients.
Assume the same absolute convergence at the arguments used
below, almost surely. If $p\ge1$ and
\begin{equation}\label{eq:normline}
   \sup_{v\in\R}\|Q(s+u/R+\ii v)\|_p
                         \le\exp\big((\tau e^{-u}+o(1))V\big)
\end{equation}
for some fixed $\tau>0$ and $u=\log\tau$, then, for
$z=s+\xi/R$,
\begin{align}
 \log\|F(z)\|_p&\le (h_\tau(\xi)+o(1))V
                          &&(\Re\xi<\log\tau),\label{eq:lineF}\\
 \log\|G(z)\|_p&\le (h_\tau(\xi)+o(1))V
                          &&(\Re\xi>\log\tau).\label{eq:lineG}
\end{align}
Apply Minkowski with $\lambda=u-\Re\xi$ and use $\tau e^{-u}=1$.
All such upper bounds on open sets are locally uniform. They
allow a fixed imaginary translation in $z$, possibly random if
included in the norm in \eqref{eq:normline}. They also hold
when the norm is taken after the supremum of the modulus on a
compact set, with the maximum of $h_\tau$ there. Indeed, first
multiply the functions by $\exp(V(\xi-1-\log\tau))$, then apply
Cauchy's formula on slightly larger disks and Minkowski again.
A finite covering suffices. We use this observation also when
\eqref{eq:normline} holds with a different constant on the right,
and for families holomorphic in $\xi$ through their coefficients.

\subsection{Logarithms of holomorphic functions}

We recall the compactness argument we will use. Area measure on
$\C$ is denoted by $d^2 z$.
\begin{lem}\label{lem:logs}
Let $f_j$ be holomorphic on a connected open set, $m_j\to\infty$
positive, and $v_j=m_j^{-1}\log|f_j|$ bounded above locally
uniformly. If $v_j(z_j)$ is bounded below for some sequence in
a compact subset, then every subsequence has an $L^1_{\rm loc}$
convergent subsequence, with subharmonic limit $v$. Along such
a subsequence
\[
 \limsup v_j(w_j)\le v(w)\quad\text{if }w_j\to w,\qquad
 \frac1{m_j}\sum_{f_j(a)=0}\delta_a\longrightarrow
                              \frac1{2\pi}\Delta v
\]
vaguely, with multiplicities. The assertion is local and applies
also to functions eventually defined on every compact subset.
\end{lem}

\begin{proof}
We include details to specify how lower bounds at moving points
are used. After extraction $z_j\to z$. On a disk with a fixed
margin around $z$ the mean inequality on disks centred at $z_j$
and the upper bound give a uniform local $L^1$ bound. This
propagates along a chain of overlapping disks. In the overlap
one can choose new centres with a lower bound, since the integral
of the negative part is bounded and the overlap contains a fixed
smaller disk. More explicitly, along any compact path use a
radius $r$ for which disks of radius $5r$ about the path remain
in the domain. Starting within $r/2$ of a path point, use
the mean on the disk of radius $3r$ there. This bounds the
negative part on the disk of radius $2r$ about the path point.
Take the next point within $r$ and the next centre within $r/2$
of it. Finite coverings give local bounds throughout the domain.

The identity $\Delta\log|f_j|=2\pi\sum\delta_a$ follows by
factoring at each zero. Testing with a smooth cutoff gives
locally bounded normalized zero masses. In a disk with closure
in the domain subtract the potentials
$\int\log|w-a|\,d\nu_j(a)$ of the normalized zeros in its
closure. They are precompact in $L^1$ on that disk. Indeed
the logarithms truncated below at $-M$ are continuous kernels
and the $L^1$ cost of truncation tends to zero uniformly in $a$.
Take weakly convergent subsequences of the finite measures.
The harmonic remainders are precompact locally uniformly by
the interior estimates and the $L^1$ bound. This gives the
claim on a countable exhaustion, using the subharmonic
representative of the limit. The upper bound at $w_j$ follows
by averaging on disks of fixed small radius there and then
letting the radius decrease. The Laplacian identity passes to
the limit against smooth tests. The local mass bounds extend it
to continuous tests of compact support.
\end{proof}

In particular a local upper bound for a limit by a continuous
function, valid almost everywhere, holds everywhere by averaging.
When the upper bound is harmonic, equality at one interior
point forces equality on the entire connected domain.

\section{From two upper bounds to the curve}\label{sec:limits}

The loss of a lower bound when two terms nearly cancel is
especially troublesome near the zero set. We use the following
consequence of the mean inequality to avoid a pointwise
estimate of that cancellation.

\begin{lem}\label{lem:touch}
Suppose $w$ is subharmonic near $0$, $w(0)=0$,
$w\le0$ on the left half-disk, and $w(z)\le C|z|^2$
on the right half-disk. Then $w$ vanishes on the left
half-disk. The same holds with left and right exchanged.
\end{lem}

\begin{proof}
Otherwise $w<0$ in the open left half-disk. Take a disk of
radius $r$ centred at $-r$ which lies in that half-disk except
for its point of tangency. On the annulus with radii $r/2,r$
about $-r$ compare $w$ to the radial harmonic function with
outer value zero and inner value a strictly negative upper
bound for $w$ on the inner circle. Hence $w\le-c\delta$
on the arc $|z|=\delta$, $\Re z<-\delta/2$, for all sufficiently
small $\delta>0$ and some $c>0$. The mean on the whole circle
is strictly negative, a contradiction.
\end{proof}

\begin{prop}\label{prop:curve}
Fix $\gamma\in\C\setminus\{0\}$ and put $q=|\gamma|$,
$d=\log q$. Use $a_\gamma,u_\gamma,h_q,U_\gamma$ as in
\eqref{eq:generalmap}--\eqref{eq:sectionpotential}, allowing
this general $\gamma$. Let $Q,F,G$ be sequences of holomorphic
functions of $\xi$, eventually defined on every compact subset
of $\C$, with $F+G=Q$. Suppose that, locally uniformly,
\begin{align}
 V^{-1}\log|Q|&=u_\gamma+o(1),\label{eq:Qhyp}\\
 V^{-1}\log|F|&\le h_q+o(1) &&(\Re\xi<d),\label{eq:Fhyp}\\
 V^{-1}\log|G|&\le h_q+o(1) &&(\Re\xi>d),\label{eq:Ghyp}
\end{align}
and the last two normalized logarithms are bounded above
locally uniformly on the whole plane. Then
\begin{align}
 V^{-1}\log|F|&\longrightarrow U_\gamma
                                     &&\text{on }\C,\label{eq:Flim}\\
 V^{-1}\log|G|&\longrightarrow h_q
                                     &&\text{on }\Re\xi>d,\label{eq:Glim}\\
 V^{-1}\log|F-w|&\longrightarrow\max(U_\gamma,x)
                                     &&\text{on }\C\label{eq:targetlim}
\end{align}
in $L^1_{\rm loc}$, for any $w$ as in \eqref{eq:target}.
\end{prop}

\begin{proof}
Choose $\xi_*=d+\ii\theta$ with $\gamma e^{-\ii\theta}=q$.
On the horizontal line through this point,
\[
    u_\gamma(\xi_*+t)=e^{-t},\qquad h_q(\xi_*+t)=1-t .
\]
The first is strictly larger for $t\ne0$. In a neighbourhood
of each such point on the right, $Q$ dominates $G$ by an
exponential factor. Thus the normalized logarithm of $F$
converges there to $u_\gamma$. On the left the same applies
to $G$ because $Q$ dominates $F$. Lemma~\ref{lem:logs} now
applies to both sequences throughout the plane.

Every limit of either normalized logarithm is at most
$\max(u_\gamma,h_q)$, by the three bounds off the separating
line and the mean inequality. At $\xi_*$ it is equal to $h_q$,
by upper semicontinuity from the points just considered.
As $u_\gamma-h_q=O(|\xi-\xi_*|^2)$ there, subtracting $h_q$
and applying Lemma~\ref{lem:touch} forces the limit for $F$
to be $h_q$ throughout the left half-plane. The same argument
for $G$ forces \eqref{eq:Glim} throughout the right half-plane.

On the right, extract a subsequence with almost everywhere
convergence of the normalized logarithms of $F$ and $G$.
Where $h_q\ne u_\gamma$ the larger exponential determines the
logarithm of $Q-G$. This proves \eqref{eq:Flim}, as the equality
set has area zero. The same reasoning applies to $F-w$ because
$U_\gamma$ has level sets of area zero. More explicitly, every
subsequence has a further subsequence on which the normalized
logarithm of $F-w$ converges almost everywhere to the stated
answer. This supplies an interior lower bound for
Lemma~\ref{lem:logs} and identifies every $L^1_{\rm loc}$ limit.
\end{proof}

\begin{cor}\label{cor:exists}
If $q>H(x)$ then the measure
$(2\pi)^{-1}\Delta\max(U_\gamma,x)$ gives positive mass to
some open disk with closure in $\Re\xi>0$. In particular under
the hypotheses of Proposition~\ref{prop:curve}, for all large
$X$ there is a solution of $F=w$ in a fixed such disk.
\end{cor}

\begin{proof}
We may translate vertically so that $\gamma=-q$. Then
$h_q=1+\log r$ and $u_\gamma=-r\cos(\Im\xi)$ where
$r=q e^{-\Re\xi}$. We list a point where the maximum is
not harmonic, specifying $r$ and the ordinate.
\[
\begin{array}{@{}lll@{}}
\toprule
 \text{level}&r&\Im\xi\\
\midrule
 x\le-\kappa&\kappa&0\\
 -\kappa<x<0&-x&0\\
 x=0&\text{any }0<r<\min(e^{-1},q)&\pi/2\\
 0<x<1&x&\pi\\
 x\ge1&e^{x-1}&0\\
\bottomrule
\end{array}
\]
Every entry has $r<q$. In the first row the two slopes along
the horizontal line are $-1$ and $\kappa$, even if $x=-\kappa$.
In the middle three rows the product dominates the affine
function and crosses the level with nonzero gradient. In the
last row the affine function crosses the level, also for
$x=1$ since $u_\gamma=-1$ at the indicated point.
Subharmonicity and the convergence of zero measures finish
the proof.
\end{proof}

\section{The price of a prime sum}\label{sec:phases}

Let $f(p)$ be independent uniform points of $\T$ indexed by the
primes and put $f(n)=\prod_{p^j\Vert n}f(p)^j$. Use $\PP,\EE$
for this probability and expectation. The notation $\PP_Y,\EE_Y$
refers to a uniform $t$ in $[U,U+Y]$. For a Dirichlet polynomial
$D(t)=\sum_{n\le M}c_n n^{-\ii t}$ write $D(f)=\sum c_n f(n)$.
We use the term band for $p/B\in J$, with $J$ a fixed bounded
interval of positive length and positive lower endpoint.
Subinterval endpoints can be included or excluded. Write
\begin{equation}\label{eq:Z}
 Z_J(t)=\frac{\alpha}{V}\sum_{p/B\in J}p^{-s-\ii t},
 \qquad
 \Lambda_J(h)=\int_J\log I_0(\alpha h y^{-s})\,\dd y.
\end{equation}
In particular $|Z_J|$ is bounded by a constant depending on
$J$. The prime number theorem gives
\begin{equation}\label{eq:pnt}
 \frac1N\sum_{p/B\in J}g(p/B)\longrightarrow\int_J g(y)\,\dd y
\end{equation}
for any continuous $g$ on the closure of $J$. All the limits for
a fixed band are taken with its endpoints held fixed.

\subsection{Mean squares on a long interval}

For lengths $M$ with $\log M=O(B)$ and $M\le Y e^{-\eta B}$
for some fixed $\eta>0$,
\begin{equation}\label{eq:mean}
 \EE_Y|D(t)|^2=(1+O(e^{-\eta B/2}))\EE|D(f)|^2.
\end{equation}
Indeed the latter expectation is $\sum|c_n|^2$ by orthogonality.
Off the diagonal the integral of the phase, divided by $Y$,
has modulus at most $2M/(Y|n-m|)$. Sum first at fixed difference
by Cauchy--Schwarz. This also gives the bilinear bound with
error $O(e^{-\eta B/2})$ times the product of the two norms.
In particular extra factors of length $X^{O(1)}$ can be included
if a fixed positive margin in the exponent of the length is
available.

The band sum is short, but we shall have to take powers of order
$N$ in \eqref{eq:mean}. Each power costs $R+O_J(1)$ in the
logarithm of the length. Since $NR=B$, this explains the use of
$B$ both to locate the primes and to measure $\log Y$.

\subsection{Two transform estimates}

For any fixed complex $a$,
\begin{equation}\label{eq:bandmgf}
 \frac1N\log\EE\exp\{N\Re(\overline a Z_J(f))\}
                      \longrightarrow\Lambda_J(|a|).
\end{equation}
In fact each factor is $I_0(|a|\alpha (B/p)^s)$.
The convergence is uniform on compact sets of $a$, also for
the first two derivatives in the real coordinates. This follows
from \eqref{eq:pnt} applied to the continuous integrands and
their derivatives. For $h>0$,
\begin{equation}\label{eq:absmgf}
 \log\EE e^{Nh|Z_J(f)|}\le N\big(\Lambda_J(h)+o(1)\big).
\end{equation}
Use a net of $O(N)$ angles with mesh $O(1/N)$ and take the
largest of the real parts in those directions. Replacing the
maximum of the exponentials by their sum costs $o(N)$ in
the logarithm.

We shall also use Euler products over arbitrary subsets
$\cA$ of the primes up to $X$. For $\beta>0$ define
\[
  Q_{\cA,\beta}(z)=\prod_{p\in\cA}(1-f(p)p^{-z})^{-\beta}.
\]
We take powers and logarithms by the logarithmic series.
If $u$ is fixed and $k/B^s\to h>0$, then for all $v\in\R$
\begin{equation}\label{eq:productmgf}
 \frac1N\log\EE |Q_{\cA,\beta}(s+u/R+\ii v)|^{\pm k}
      \le \int_{\cD}\log I_0(h\beta e^{-u}y^{-s})\,\dd y+o(1),
\end{equation}
where $\cD=(0,\infty)$, or $\cD=(0,\infty)\setminus J$ if
$\cA$ excludes the band $J$. Equality up to $o(1)$ holds
when all primes up to $X$ allowed by $\cD$ are present.
The estimates are uniform for $u,h,\beta$ in compact subsets
of their domains, with $k/B^s-h=o(1)$.

To see this, the terms past the first harmonic of the logarithm
at all primes cost $O(k\sum_p p^{-2s-2u/R})=O(k)=o(N)$.
On any fixed band,
$p^{-u/R}=e^{-u}(1+o(1))$. The remaining sums of $\log I_0$
have nonnegative terms. The part below $lB$ for $0<l<1$
costs $O(l^{1-s}N)$ in the limit superior, by the linear bound
in \eqref{eq:bessel} and partial summation. Above $mB$, $m>1$,
the quadratic bound similarly gives
$O(m^{-(2s-1)/2}N)$ for large $X$. These bounds justify the
passage from \eqref{eq:pnt} to \eqref{eq:productmgf} and show
that the upper bound in \eqref{eq:productmgf} can be made
arbitrarily small by excluding a sufficiently wide band.

\subsection{Transferring a polynomial in phases and conjugates}

For a Laurent polynomial in phases $f(p)$, write each monomial
as $f(a)\overline{f(b)}$ and put $f(p)=p^{-\ii t}$ on the
interval. Suppose the sum of the absolute coefficients is
$\exp(O(N))$, and each of $a,b$ is at most $\exp((d+o(1))B)$.
Here and below a bound on both integers separately suffices.
For $\liminf(\log Y)/B>d$, we have for some $\eta>0$
\begin{equation}\label{eq:laurent}
              \EE_Y W(t)=\EE W(f)+O(e^{-\eta B}).
\end{equation}
Indeed for $a\ne b$ the integral of the phase divided by $Y$
is bounded by $2/(Y|\log(a/b)|)$ and
$|\log(a/b)|\ge1/\max(a,b)$. The other terms agree by unique
factorization. We used $N=o(B)$ to absorb the coefficients.

We call $d$ a bound on the length in units of $B$, always
measuring the logarithm of the integers. These bounds add
under multiplication. For instance, a polynomial of degree
at most $dN$ in $|Z_J|^2$ has length at most $d$ in this
sense. If the sum of the absolute coefficients before the
substitution is at most $e^{O(N)}$, it remains so because
the corresponding sum for $Z_J$ is bounded. This observation
will allow a polynomial of both signs in its coefficients,
as long as its values are nonnegative.

\section{How much degree does a large deviation cost?}\label{sec:obstacle}

The transfer \eqref{eq:laurent} suggests a question on a
product of circles. How small can the integral of a positive
polynomial be if it is at least one on an event of interest?
We shall solve the problem to exponential accuracy for sums
of squares with a specified bound on their frequencies. There
will be a second, strictly smaller, cost for putting mass on
the same event.

\subsection{The class of tests}

Write $\omega(y)=\alpha y^{-s}$, so that on the band
\[
             Z_J=\frac1N\sum_{p/B\in J}\omega(p/B)z_p,
                      \qquad z_p\in\T .
\]
For a Laurent monomial $z^k$ denote its positive and negative
degrees by $k^+=\sum_p(k_p)_+$ and $k^-=\sum_p(-k_p)_+$.
Consider finite sums
\begin{equation}\label{eq:squares}
 W=\sum_j |A_j|^2,\qquad
             k^++k^-\le dN\quad\text{on the support of each }
                              \widehat A_j .
\end{equation}
The $A_j$ are Laurent polynomials. The degree bound applies
\emph{before} squaring. One can translate the frequencies of
each $A_j$ by a monomial without changing $W$.

For transfer with length $d$ we use the more restrictive class
in which, for each $j$, there are $r_j,h_j\ge0$ with
\begin{equation}\label{eq:split}
   k^+\le r_j,\qquad k^-\le h_j,\qquad r_j+h_j\le dN
   \quad\text{on the support of }\widehat A_j .
\end{equation}
Indeed each sign after squaring then has degree at most $dN$.
Every monomial consequently gives two integers with logarithms
at most $dN(R+O_J(1))$. We will obtain matching bounds for the
two classes. The constructions for \eqref{eq:split} will also
satisfy the coefficient bound in \eqref{eq:laurent}.

As a first example, $(z_1+\cdots+z_n)^r$ in a square
requires $r$ degrees, all of the same sign. For a product of
polynomials in individual phases one may want both signs.
We shall separate the terms with the same pair $(k^+,k^-)$
before squaring. This allows us to use the full freedom of
\eqref{eq:squares} at a cost of only a polynomial number of
choices in a group of $n$ variables.

\subsection{A price for the frequencies of one circle}

Charge $2u$ per degree in the logarithm of a squared norm,
where $u>0$. For $t\ge0$ let $\phi_t(z)=e^{t\Re z/2}$ on $\T$.
Define the penalty $L_u(t)$ by
\begin{equation}\label{eq:obstacle}
 e^{L_u(t)}=\min_{g\ge\phi_t}
          \sum_{k\in\Z} e^{2u|k|}|\widehat g(k)|^2 .
\end{equation}
Here $g$ is real and continuous, with finite displayed norm,
and Fourier coefficients use Haar probability. At $u=0$ take
\[
  L_0(t)=l(t)=\log I_0(t),\qquad m(t)=l'(t)
\]
as given by Parseval. The pointwise inequality in
\eqref{eq:obstacle} will supply large values on the event.
The minimum will also supply a measure with which to prove
a converse.

For a finite positive measure $\nu$ on the circle put
\begin{align}
 P_u(z,w)&=\sum_{k\in\Z} e^{-2u|k|}(z\overline w)^k
      =\frac{\sinh(2u)}{\cosh(2u)-\Re(z\overline w)},\label{eq:poisson}\\
 E_u(\nu)&=\iint P_u(z,w)\,\dd\nu(z)\,\dd\nu(w).
\end{align}

\begin{lem}\label{lem:obstacle}
At $u>0$ there is a unique positive measure $\nu_{u,t}$ of
least energy subject to $\int\phi_t\,\dd\nu=1$, and
\begin{equation}\label{eq:dual}
      e^{-L_u(t)}=E_u(\nu_{u,t}).
\end{equation}
For any positive measures $\nu_i$ on finitely many circles and
any vector $A$ of Laurent polynomials on their product,
\begin{equation}\label{eq:vector}
 \left(\int\|A\|_2\,\dd\bigotimes_i\nu_i\right)^2
 \le \left(\sum_{j,k} e^{2u(k^++k^-)}|\widehat A_j(k)|^2\right)
                              \prod_i E_u(\nu_i).
\end{equation}
Here $\|A(z)\|_2$ is the Euclidean norm of the vector at $z$.
\end{lem}

\begin{proof}
The constraint defines a weakly compact set since $\phi_t$ is
bounded below by a positive constant. Energy is continuous
and strictly convex, the latter by the strictly positive
Fourier coefficients and uniqueness of Fourier series of
measures. For the minimizer $\nu$ vary towards
$\delta_z/\phi_t(z)$. The first variation gives
\[
           \int P_u(z,w)\,\dd\nu(w)\ge E_u(\nu)\phi_t(z).
\]
Dividing the left side by $E_u(\nu)$ gives an admissible
$g$ of squared norm $1/E_u(\nu)$. For every competitor,
$\int g\,\dd\nu\ge1$, and Cauchy--Schwarz on the Fourier
coefficients gives the reverse bound.

For \eqref{eq:vector} multiply the product measure by the
vector $A/\|A\|_2$, taken to be zero at zeros of $A$. Pair
this vector measure with $A$ and apply Cauchy--Schwarz on
the frequencies with the indicated weights. The other
squared norm is the integral of $\prod_i P_u(z_i,w_i)$
against two copies of the product measure, with the extra
factor given by the inner product of the two vectors.
Its modulus is at most $\prod_i E_u(\nu_i)$ because the
kernel is pointwise positive.
\end{proof}

Thus the minimum squared norm for the product obstacle
$\prod_i\phi_{t_i}$ is exactly $\exp(\sum_i L_u(t_i))$, even
if one allows the norm of a vector of functions to majorize
the obstacle. Use \eqref{eq:vector} for the lower bound and
multiply the individual minimizers for the upper bound.
The inequality extends to functions of finite weighted norm
by absolute convergence. This argument is the reason one
circle suffices for the converse in many variables.

\subsection{Two explicit tests}

Write
\[
 I_k(x)=\int_{-\pi}^{\pi} e^{x\cos\theta-\ii k\theta}
                            \frac{\dd\theta}{2\pi},\qquad k\in\Z.
\]
These real numbers satisfy $I_{-k}=I_k$ and for $k\ge0$
\begin{equation}\label{eq:Ik}
 I_k(x)=\sum_{j\ge0}\frac{(x/2)^{2j+k}}{j!(j+k)!}
\end{equation}
by expansion of the two exponentials. In particular for fixed
$t$ the test $g=\phi_t$ has finite weighted norm at every $u$.
The constant $e^{t/2}$ is another test, so
\begin{equation}\label{eq:easyL}
 l(t)\le L_u(t)\le
       \min\{t,\log Z(t,u)\},\qquad
 Z(t,u)=\sum_{k\in\Z}e^{2u|k|} I_k(t/2)^2 .
\end{equation}
On compact sets of $t$, for $u$ sufficiently close to zero,
$L_u(t)=\log Z(t,u)$. Indeed the function
$\sum_k e^{2u|k|}I_k(t/2)z^k$ converges uniformly to the
strictly positive $\phi_t$ as $u\downarrow0$ by \eqref{eq:Ik}.
Use this function divided by $Z(t,u)$ as the density of
$\nu$ in \eqref{eq:dual}. Its potential is $\phi_t/Z(t,u)$
and its energy is $1/Z(t,u)$.

For large $t$ the test $\phi_t$ becomes expensive. In this
range take a multiple of the Poisson kernel itself. Since
\[
 2\log\frac{P_u(1,1)}{P_u(z,1)}
     \le\frac{1-\Re z}{\sinh^2u},
\]
$e^{t/2}P_u(z,1)/P_u(1,1)$ is admissible for $t\ge\sinh^{-2}u$.
The measure $e^{-t/2}\delta_1$ gives equality, so
\begin{equation}\label{eq:largeL}
        L_u(t)=t-\log\coth u\qquad(t\ge\sinh^{-2}u).
\end{equation}
In the intermediate range \eqref{eq:dual} still describes
the minimizer. Unless $g=\phi_t$, the minimizing measure has
finite support. Indeed it is supported on the contact set,
and both functions are real analytic on the circle.

For $u>0$ the maximizing formula
\[
 L_u(t)=\max_{\nu(\T)=1,\ \nu\ge0}
         \left(2\log\int\phi_t\,\dd\nu-\log E_u(\nu)\right)
\]
gives joint continuity, convexity in $t$ and, using the
normalization in Lemma~\ref{lem:obstacle},
\begin{equation}\label{eq:Lt}
 \partial_t L_u(t)=\int\Re z\,\phi_t(z)\,\dd\nu_{u,t}(z).
\end{equation}
For the derivative, bound a difference quotient using the
maximizers at its two arguments. They converge weakly to
the same measure by compactness and uniqueness. These facts
extend to $u=0$ by the local formula for $Z$, with density
$\phi_t/I_0(t)$ in \eqref{eq:Lt}. In particular $L_u$ is
1-Lipschitz in $t$, with derivative zero at zero. Uniformly
on bounded intervals of $u$, we have $L_u(t)\ll\min(t,t^2)$
by \eqref{eq:easyL} and \eqref{eq:Ik}.

\section{The best exponent for a majorant}\label{sec:optimum}

For a band $J$, a number $d>0$ and
$0<q<\int_J\omega(y)\,\dd y$, let $M_{X,J}(d,q)$ be the
infimum of $\EE W$ over \eqref{eq:squares} subject to
\[
                 W\ge1\quad\text{wherever }\Re Z_J\ge q .
\]
For $u\ge0$ put
\begin{equation}\label{eq:bandcost}
 \Psi_J(u,h)=\int_J L_u(h\omega(y))\,\dd y,\qquad
 I_{J,u}(q)=\max_{h\ge0}\{hq-\Psi_J(u,h)\}.
\end{equation}
The maxima may be taken on a common bounded interval of $h$,
even for all $u\ge0$ and $q$ near a given admissible level.
Indeed $L_u\ge l$ and $l(t)/t\to1$ by the integral formula.
It follows that $I_{J,u}(q)$ is continuous in $(u,q)$.

\begin{thm}\label{thm:optimal}
For $J,d,q$ as above, in either \eqref{eq:squares} or
\eqref{eq:split},
\begin{equation}\label{eq:optimal}
 \lim_{X\to\infty}-\frac1N\log M_{X,J}(d,q)
                    =\min_{u\ge0}\{2ud+I_{J,u}(q)\}.
\end{equation}
The same limit holds for $|Z_J|\ge q$. In the construction
one may require the absolute coefficient sum of $W$ to be
bounded by $e^{O(N)}$ at any fixed accuracy in the exponent.
\end{thm}

The theorem describes an obstruction to this particular
way of bounding the probability. Its converse requires a
majorant throughout the product of circles. It gives no
lower bound on the length of an actual interval of ordinates.

\subsection{A measure testing every majorant}

\begin{proof}[Converse in Theorem~\ref{thm:optimal}]
Fix $u>0$ and $q<\tau<\int_J\omega(y)\,\dd y$. Take $h$
maximizing \eqref{eq:bandcost} at $\tau$. Then $h>0$ and
$\partial_h\Psi_J(u,h)=\tau$ by \eqref{eq:Lt}. Write
$t_p=h\omega(p/B)$ and take the measures $\nu_p=\nu_{u,t_p}$
from Lemma~\ref{lem:obstacle}. Under the product of the
probabilities $\phi_{t_p}\,\dd\nu_p$ the real part of $Z_J$
has mean $\tau+o(1)$ by \eqref{eq:Lt} and \eqref{eq:pnt}.
The variance is $O_J(1/N)$. Thus for $0<\eps<\tau-q$ the
measure $\bigotimes_p\nu_p$ assigns mass at least
\[
                 (1-o(1))\exp(-Nh(\tau+\eps)/2)
\]
to $\{\Re Z_J\ge q\}$. Indeed use the set where
$|\Re Z_J-\tau|<\eps$ and remove the factors $\phi_{t_p}$.

On this set $\|A\|_2=\sqrt W\ge1$. In \eqref{eq:vector}
the weighted norm squared is at most $e^{2udN}\EE W$ by
Parseval. The product of energies is
$\exp(-N(\Psi_J(u,h)+o(1)))$ by \eqref{eq:dual}. We obtain
\[
       -\frac1N\log\EE W
             \le 2ud+h(\tau+\eps)-\Psi_J(u,h)+o(1).
\]
Let $\eps\downarrow0$ and then $\tau\downarrow q$.
Taking the infimum over $u>0$ includes the value at zero by
continuity. The minimum is attained since $d>0$.
\end{proof}

\subsection{Building a majorant from tests on one circle}

We give the construction for more general events, to use it
again when prescribing the distribution of the phases. For
a function $g$ on the circle write $\|g\|_u^2$ for the sum in
\eqref{eq:obstacle}.

\begin{lem}\label{lem:allocate}
Let $b,d>0$ be fixed, and let $E_X$ be events on the torus of
the band. Suppose that for each $0\le u\le b/(2d)$ there is
a continuous real function $F_u(y,z)$ on $\overline J\times\T$
such that
\begin{equation}\label{eq:allocate}
 2ud+\frac1N\sum_{p/B\in J} F_u(p/B,z_p)\ge b-o(1)
                                      \quad(z\in E_X).
\end{equation}
The error may depend on $u$. Suppose that for each such $u,y$
there exists a continuous $g$ with
\begin{equation}\label{eq:localtest}
          \|g\|_u\le1,\qquad |g(z)|^2\ge e^{F_u(y,z)}.
\end{equation}
Then for every $\eps>0$ and all large $X$ there is a majorant
of $\mathbf1_{E_X}$ in \eqref{eq:split} with mean at most
$\exp((-b+\eps)N)$ and absolute coefficient sum $e^{O(N)}$
or less.
\end{lem}

\begin{proof}
Fix a small tolerance $\delta>0$. At each $u$ approximate the
tests in \eqref{eq:localtest} by Laurent polynomials. At $u=0$
one can use Fej\'er means, and for $u>0$ Fourier truncation
converges uniformly. The norm does not increase and the
positive lower bound on the modulus allows an error below
$\delta$ in the logarithm of its square. By continuity and
compactness we can use a finite partition of $J$, a single
polynomial per cell, with error at most $2\delta$. If the
price parameter changes to $v$ close to $u$, each of these
finitely many polynomials has $\log\|g\|_v^2\le\delta$.
Shrink the neighbourhood also to ensure $2|u-v|d\le\delta$.

Cover the price interval by finitely many such neighbourhoods.
Use a common refinement of the corresponding partitions, with
each endpoint assigned to just one cell. All choices to this
point are independent of $X$. Split the primes of each cell
into blocks of $n=\lfloor\sqrt N\rfloor$, discarding fewer
than $n$ primes per cell. The total loss in \eqref{eq:allocate}
from discarded primes is $o(1)$, since we now use only the
finitely many functions at the centres of the neighbourhoods.

For a block and one of its polynomials form
\[
           \prod_{i=1}^n g(z_i)=\sum_{r,h} T_{r,h}(z)
\]
by grouping the monomials with $k^+=r,k^-=h$. There are
$O(n^2)$ pairs and $r+h=O(n)$. Include, for each nonzero
part, the option
\[
       W_{r,h}=\frac{|T_{r,h}|^2}{\EE|T_{r,h}|^2},
                 \qquad \text{degree charged } r+h.
\]
Include the constant one of degree zero as well. Each option
has mean one and sum of absolute coefficients at most $e^{O(n)}$.
Indeed by Cauchy--Schwarz the latter sum is bounded by the number
of monomials of $T_{r,h}$ before squaring.

Fix a configuration $z\in E_X$. Write $G=\log W_{r,h}(z)$
and $D=r+h$ for an option, omitting those which vanish at
the configuration. In each block take
$\Phi(v)=\max(G-2vD)$ over its options from \emph{all} the
polynomials and the constant. If $v$ belongs to the neighbourhood
of $u$, then
\begin{equation}\label{eq:option}
 \Phi(v)\ge \sum_{p\ \mathrm{in\ the\ block}}F_u(p/B,z_p)
                            -3n\delta-O(\log n).
\end{equation}
In fact the square of the modulus of the product of the
corresponding $g$'s is at most $O(n^2)\sum |T_{r,h}|^2$,
while
\[
 \sum_{r,h} e^{2v(r+h)}\EE|T_{r,h}|^2=\|g\|_v^{2n}
\]
by Parseval. This proves \eqref{eq:option}.

It remains to meet the degree bound at this configuration.
By \eqref{eq:allocate} and \eqref{eq:option},
\begin{equation}\label{eq:piecewise}
 \min_{v\ge0}\left\{2vdN+\sum_{\rm blocks}\Phi(v)\right\}
                              \ge (b-O_J(\delta)-o(1))N .
\end{equation}
For $v>b/(2d)$ the constant alone suffices. At a minimizing
$v>0$, the left and right derivatives of this piecewise affine
function show that the largest and smallest total degrees from
active options bracket $dN$. Here active means attaining the
maximum in the block. Start with the smallest active degrees.
Switch to the largest ones a block at a time, stopping if the
next switch would exceed the budget. Interpolating in just
this last block would attain the budget and the value in
\eqref{eq:piecewise}. Rounding down costs $O(n)$ in total
gain, since every active $G$ lies between zero and $O(n)$.
At a minimum at $v=0$ take the smallest active degrees,
which respect the budget by the right derivative.

We have found a product with log value at least the right
side of \eqref{eq:piecewise} minus $O(n)$. The set of all
products allowed by the budget has size at most
$\exp(O((N/n)\log n))=\exp(o(N))$, independently of the
configuration. Each is a square satisfying \eqref{eq:split}
and has mean one by independence. Sum all these products
and multiply by $\exp((-b+\eps/2)N)$, choosing $\delta$
small enough first. This proves the lemma.
\end{proof}

\begin{proof}[Construction in Theorem~\ref{thm:optimal}]
Use $b$ equal to the right side of \eqref{eq:optimal}.
It is positive, since the minimum is attained and $I_{J,0}(q)>0$.
At each $u$ choose a maximizing $h$ in \eqref{eq:bandcost}
and put
\begin{equation}\label{eq:chooseF}
        F_u(y,z)=h\omega(y)\Re z-L_u(h\omega(y)).
\end{equation}
Use \eqref{eq:obstacle} and normalize to obtain
\eqref{eq:localtest}. The hypothesis \eqref{eq:allocate}
follows by \eqref{eq:pnt}. For the modulus use a finite net
of directions with a slightly lower threshold. Add the
majorants and let the threshold increase to $q$, using
continuity of the minimum on the right of \eqref{eq:optimal}.
The converse for the modulus follows by inclusion.
\end{proof}

\section{Majorants for a distribution of phases}\label{sec:profiles}

Two configurations can give the same large prime sum with
different patterns of alignment. To tell them apart, we
can ask for a majorant on a set of empirical measures. The
answer involves an entropy problem with the same prescribed
law in both coordinates. The single large sum in
Theorem~\ref{thm:optimal} will still be enough for the count.
We use the more general tests to describe the phases and to
identify a limitation at the threshold length.

\subsection{A general obstacle}

For a real continuous $f$ on $\T$ let $\cL_u[f]$ be the
logarithm of the least squared norm $\|g\|_u^2$ among real
$g\ge e^{f/2}$. Thus $\cL_u[t\Re z]=L_u(t)$ and
$\cL_0[f]=\log\int_\T e^f$ with Haar probability understood.
The proof of Lemma~\ref{lem:obstacle} gives
\begin{equation}\label{eq:generaldual}
 \cL_u[f]=\max_{\nu(\T)=1,\ \nu\ge0}
       \left(2\log\int e^{f/2}\dd\nu-\log E_u(\nu)\right)
                                                \qquad (u>0).
\end{equation}
The maximizing probability is unique. Denote by $\mu_u[f]$
the probability proportional to $e^{f/2}\dd\nu$ for this
maximizer. At zero set $\mu_0[f]$ equal to Haar probability
tilted by $e^f$ and normalized.

By H\"older's inequality in \eqref{eq:generaldual}, $\cL_u$
is convex in $f$. It is also 1-Lipschitz in the uniform norm
and nondecreasing in $u$ by the definition of the norm.
It is jointly continuous for $u\ge0$. For $u>0$ this follows from compactness
in \eqref{eq:generaldual}. At zero approximate $e^{f/2}$
uniformly from above by a real Laurent polynomial, then take
$u\downarrow0$ in its norm. For a second real continuous
function $g$,
\begin{equation}\label{eq:profilederiv}
 \left.\frac{\dd}{\dd a}\cL_u[f+ag]\right|_{a=0}
                  =\int g\,\dd\mu_u[f] .
\end{equation}
Indeed use the maximizers at both arguments as for
\eqref{eq:Lt}, and differentiate the integral at $u=0$.
The right side is continuous in $(u,f,g)$, including at zero.
Bound the derivative by the two difference quotients at a
fixed distance on either side of zero using convexity, then
let this distance decrease to zero.

\subsection{The price of a probability on one circle}

For a probability $\mu$ on $\T$ define
\[
        D_u(\mu)=\sup_f\left(\int f\dd\mu-\cL_u[f]\right).
\]
For $u>0$ this lies between 0 and $\log\coth u$ by taking
$f=0$ for the first bound and an atom at a maximum of $f$ in
\eqref{eq:generaldual} for the second. We need the formula
\begin{equation}\label{eq:scaleP}
 D_u(\mu)=-2\int\log a\,\dd\mu,\qquad
 a(z)\int P_u(z,w)a(w)\,\dd\mu(w)=1 ,
\end{equation}
where $a$ is positive and continuous.

This scaling equation is the symmetric case of the
Schr\"odinger system. See \cite[Definition~2.2 and (2.11)]{Leonard}
on the static problem, and \cite[Definition~1 and Proposition~3]{Feydy}
for the energy formula for the Sinkhorn negentropy.
Indeed with cost $\log(\coth u/P_u(z,w))$ and regularization
parameter 1, $D_u(\mu)$ is twice that negentropy plus
$\log\coth u$. We give the short proof we need, including
for laws supported on only part of the circle.

First suppose $\mu$ has finite support. Minimize
\[
             \half E_u(e^b\mu)-\int b\,\dd\mu
\]
over the values of $b$ there. This is strictly convex by
positivity and the diagonal terms. It tends to infinity
if the maximum of $b$ tends to infinity by those same terms,
or if the minimum tends to minus infinity with the maximum
bounded above. At the minimum the derivatives vanish, giving
\eqref{eq:scaleP} on the support with $a=e^b$. Define $a$
everywhere by the reciprocal of the potential. The energy
$E_u(a\mu)$ is 1, so the positive minimum and finite maximum
of $P_u$ bound the mass of $a\mu$ above and away from zero.
Thus $a$ has the same two bounds with changed constants,
and these functions are equicontinuous for fixed $u$.
Weak approximation by finite laws and uniform convergence on
a subsequence give a solution for any $\mu$.

By \eqref{eq:generaldual}, testing with $a\mu$ after
normalization and using Jensen's inequality gives
$\cL_u[f]\ge\int f\dd\mu+2\int\log a\dd\mu$. Equality holds
for $f=-2\log a$, since the potential of $a\mu$ equals
$e^{f/2}$ and has squared norm 1. This proves \eqref{eq:scaleP}.
For Haar probability one can take $a=1$ and the price is zero.
For a point mass at $z$ one has $a(z)^2=1/P_u(z,z)$ so
the price is $\log\coth u$.

Equivalently, among couplings $\pi$ of $\mu$ with itself,
\[
 D_u(\mu)=\max_\pi
 \left\{\int\log P_u\,\dd\pi-
          \mathrm{KL}(\pi\,\|\,\mu\otimes\mu)\right\}.
\]
Here $\mathrm{KL}$ is the integral of the logarithm of the
density against the first measure, infinite in the absence of
absolute continuity. The expression in braces equals
$-2\int\log a\,\dd\mu$ minus the relative entropy with respect
to the coupling of density $a(z)P_u(z,w)a(w)$ against the
product. This gives the formula and the maximizer.

\subsection{An exponent for sets of measures}

Fix a closed band $J$ and put
\[
           \eta_X=\frac1N\sum_{p/B\in J}\delta_{(p/B,z_p)}.
\]
Use the weak topology on finite positive measures on
$J\times\T$. For a set $\cE$ of such measures denote by
$M_X(\cE)$ the infimum of $\EE W$ for majorants of the event
$\eta_X\in\cE$ with degree budget $dN$ as in
Theorem~\ref{thm:optimal}. Fix $d>0$. If $\eta$ has first
marginal Lebesgue measure on $J$, put
\begin{align}
 C_u(\eta)&=\sup_{f\in C(J\times\T,\R)}
  \left\{\int f\,\dd\eta-\int_J\cL_u[f(y,\cdot)]\dd y\right\},
                                                \label{eq:fullCu}\\
 \cI_d(\eta)&=\min_{u\ge0}\{2ud+C_u(\eta)\}.\label{eq:fullId}
\end{align}
Otherwise take $\cI_d(\eta)=+\infty$.
This is a lower semicontinuous function. Indeed $C_u(\eta)$
is jointly lower semicontinuous as a supremum of continuous
functions. Also $0\le C_u(\eta)\le |J|\log\coth u$ for $u>0$
by the bound using an atom in \eqref{eq:generaldual}.
Comparing with $u=1$ restricts the minimum to a fixed compact
interval. The marginal constraint is closed.

\begin{thm}\label{thm:profiles}
For each of the classes \eqref{eq:squares} and \eqref{eq:split}
we have, with $-\log 0=+\infty$,
\begin{align*}
 \liminf_X -N^{-1}\log M_X(\cE)&\ge\inf_{\eta\in\cE}\cI_d(\eta)
                                      &&(\cE\ \text{closed}),\\
 \limsup_X -N^{-1}\log M_X(\cE)&\le\inf_{\eta\in\cE}\cI_d(\eta)
                                      &&(\cE\ \text{open}).
\end{align*}
The first bound can be realized with coefficient sum in
absolute value at most $e^{O(N)}$ at any fixed accuracy.
\end{thm}

\begin{proof}
For the closed set fix $0<b<\inf_{\cE}\cI_d$ when this is
possible. At each $\eta\in\cE$ with the prescribed marginal,
for each $0\le u\le b/(2d)$ choose $f$ giving strictly more
than $b$ in \eqref{eq:fullCu} after adding $2ud$.
This persists for nearby measures and prices, using the same
$f$ and the corresponding penalty at the new price. A finite
cover of the price interval therefore works throughout a
neighbourhood of $\eta$. Use Lemma~\ref{lem:allocate} on the
event that $\eta_X$ belongs to this neighbourhood. At each
price $u$ take the relevant $f$ and
\[
            F_u(y,z)=f(y,z)-\cL_u[f(y,\cdot)].
\]
The two hypotheses hold by \eqref{eq:pnt} and by normalization
of the minimizing function. Finitely many such neighbourhoods
cover the part of $\cE$ with the prescribed marginal. They
cover all possible $\eta_X\in\cE$ for large $X$, since
the total masses are bounded and all limits have this marginal
by \eqref{eq:pnt}. Sum the majorants. The same reasoning with
an empty cover applies if there are no such measures. For
infimum zero use the constant one.

For the open set fix $\eta\in\cE$ with the prescribed
marginal and $u>0$. Partition $J$ into intervals $J_i$ of
positive length and let $\mu_i$ be the projection on $\T$
of the restriction of $\eta$ to $J_i\times\T$ divided by
$|J_i|$. Then
\[
                  \sum_i |J_i|D_u(\mu_i)\le C_u(\eta).
\]
Indeed the optimizing functions from \eqref{eq:scaleP}, one
per cell, can be interpolated continuously in $y$ across
arbitrarily short intervals at the boundaries. Their uniform
bound is preserved and both integrals in \eqref{eq:fullCu}
converge to those for the piecewise choice.

Assign to each prime with $p/B\in J_i$ the law $\mu_i$,
independently. The empirical measure converges in probability
to $\sum_i\mathbf1_{J_i}(y)\dd y\,\dd\mu_i(z)$ by
\eqref{eq:pnt} and the variance bound for each continuous
test. This limit belongs to $\cE$ for a sufficiently fine
fixed partition, since as the mesh tends to zero it converges
weakly to $\eta$. With $a_i$ from \eqref{eq:scaleP},
\[
 \frac1N\sum_i\sum_{p/B\in J_i}\log a_i(z_p)
       \longrightarrow -\half\sum_i |J_i|D_u(\mu_i)
                              \quad\text{in probability}.
\]
Thus under the product of the measures $a_i\mu_i$, the event
has mass at least $\exp(-N(C_u(\eta)+o(1))/2)$. Each measure
has energy one. By \eqref{eq:vector}, every majorant in
\eqref{eq:squares} satisfies
$\EE W\ge\exp(-N(2ud+C_u(\eta)+o(1)))$.
Taking the infimum of the costs over $u>0$ also covers zero
since $C_u(\eta)\le C_0(\eta)$. This proves the second bound.
\end{proof}

\section{The degree needed to concentrate mass}\label{sec:affinity}

A lower bound calls for a different use of a square.
We want its mass to lie where the event occurs, and its
size there to allow us to return to the original probability.
We first compute the cost of doing this on a fixed band.

\subsection{The spectrum of a square root}

For a circle under the tilt of parameter $t$ in the positive
real direction, write the density as $\psi_t^2$, where
\[
       \psi_t(z)=e^{(t\Re z-l(t))/2}.
\]
By Parseval the squared Fourier coefficients of $\psi_t$
form a probability distribution on $\Z$,
\begin{equation}\label{eq:pi}
  \pi_t(k)=\frac{I_k(t/2)^2}{I_0(t)},\qquad
  D(t)=\sum_k|k|\pi_t(k)
        =\frac{t I_0(t/2)I_1(t/2)}{2 I_0(t)} .
\end{equation}
For the last identity use
$k I_k(x)=x(I_{k-1}(x)-I_{k+1}(x))/2$ from integration by
parts. The sum over $k\ge1$ then telescopes. Also
\begin{equation}\label{eq:spectralmoment}
 \sum_k 4k^2\pi_t(k)=t m(t)=:\mu(t).
\end{equation}
Indeed by Parseval the left side is the tilted expectation
of $t^2\sin^2\theta$, equal to $t m(t)$ by integrating the
derivative of $\sin\theta\,e^{t\cos\theta}$. In particular
$D(t)\ll\min(t^2,\sqrt t)$ by \eqref{eq:Ik} and
Cauchy--Schwarz.

Keep $J,q$ as in Theorem~\ref{thm:optimal}. There is a unique
$h>0$ with $\Lambda'_J(h)=q$. In fact $m'(t)$ is the positive
variance of the real part under the tilt, and $m$ increases
from zero to one by concentration of this tilted law at 1.
Put
\begin{align}
 t_p&=h\omega(p/B),\qquad
 \Psi(z)=\prod_{p/B\in J}\psi_{t_p}(z_p),\notag\\
 I_J(q)&=I_{J,0}(q)=hq-\Lambda_J(h),\qquad
 \lambda_J(q)=\int_J D(h\omega(y))\,\dd y .\label{eq:bandlambda}
\end{align}

\begin{thm}\label{thm:affinity}
For $d>0$ let $A_{X,J}(d,q)$ be the supremum of the squared
Hellinger affinity $(\EE\sqrt W\Psi)^2$ over $\EE W=1$
in \eqref{eq:squares} or \eqref{eq:split}. In both cases
\begin{equation}\label{eq:affinity}
 \lim_{X\to\infty}\frac1N\log A_{X,J}(d,q)=
 \min_{u\ge0}\left\{2ud+\int_J
     \log\left(\sum_k e^{-2u|k|}\pi_{h\omega(y)}(k)\right)\dd y
   \right\}.
\end{equation}
For $d>\lambda_J(q)$ the supremum is $1-O(e^{-\eta N})$
for some $\eta>0$. For $d<\lambda_J(q)$, every such $W$ and
any sequence $\eps_X\downarrow0$,
\begin{align}
 E_X&=\{\Re Z_J\ge q-\eps_X,\quad
                  W\le e^{N(I_J(q)+\eps_X)}\},\notag\\
 \EE(W\mathbf1_{E_X})&\le e^{-\eta N}\label{eq:masscost}
\end{align}
for some $\eta>0$ and all sufficiently large $X$.
For $d>\lambda_J(q)$ there are $W$ as above and
$\eps_X\downarrow0$ for which this mass tends to one.
\end{thm}

\begin{proof}
Take measures of densities $\psi_{t_p}$ in \eqref{eq:vector}.
Their energies are exactly the sums in \eqref{eq:affinity}
with $h\omega(y)=t_p$. This and \eqref{eq:pnt} give the
upper bound at every $u>0$, and the bound at zero is
Cauchy--Schwarz. The derivative of the function minimized
at $u=0$ is $2(d-\lambda_J(q))$. In particular for
$d<\lambda_J(q)$ the exponent is strictly negative.
On $E_X$ we have $\sqrt W\le e^{o(N)}\Psi$ by
\eqref{eq:pnt} and \eqref{eq:bandlambda}. Thus
$\EE(W\mathbf1_{E_X})\le e^{o(N)}\EE(\sqrt W\Psi)$, proving
\eqref{eq:masscost}.

For the lower bound project $\Psi$ onto frequencies with
$k^+,k^-\le dN/2$. Normalize this projection in $L^2$ to
obtain $A$ and take $W=|A|^2$. Since
$\EE(|A|\Psi)\ge|\EE(\overline A\Psi)|$, the squared
affinity is at least the squared norm of the projection.
This is the probability of the two degree conditions for
independent integers of laws $\pi_{t_p}$. Each degree divided
by $N$ has mean tending to $\lambda_J(q)/2$ by symmetry.
All fixed exponential moments of the individual variables
are bounded uniformly by \eqref{eq:Ik}. If $d>\lambda_J(q)$
the two conditions therefore hold except with probability
$O(e^{-\eta N})$ by an exponential moment bound at a small
fixed parameter. In this case $\|\sqrt W-\Psi\|_2=o(1)$, so
$\EE|W-\Psi^2|=o(1)$ and the $W$-mass where $\sqrt W>2\Psi$
is $o(1)$ as well. Under $\Psi^2$ we have
$\Re Z_J\to q$ in probability by the mean and variance, and
$N^{-1}\log\Psi^2\to I_J(q)$. This proves the last assertion
for $\eps_X$ tending to zero sufficiently slowly.

Finally take $0<d'<d\le\lambda_J(q)$. At the minimizing
price for $d'$ in \eqref{eq:affinity}, multiply each law
by $e^{-2u|k|}$ and normalize. The limiting mean of
$(k^++k^-)/N$ under this change is $d'$. Indeed this mean
decreases continuously from $\lambda_J(q)$ to zero by
differentiation and the strictly positive variance of $|k|$.
The individual parameters stay on a compact set and the
series and their first two derivatives converge uniformly
on compact intervals of $u$. Each degree divided by $N$
now concentrates at $d'/2$. On arbitrarily small fixed
neighbourhoods of these two values remove the tilt. This
gives for the logarithm of the projection probability
divided by $N$ a limit inferior at least the right side of
\eqref{eq:affinity} at $d'$. Let $d'\uparrow d$, using
continuity since the minimizers stay bounded locally for
$d>0$ by the term $k=0$.
\end{proof}

The condition on the size of $W$ in \eqref{eq:masscost}
is what permits a lower bound with the right probability
cost. Transferring a bound for the mass with this condition
requires more than the mean of $W$. In
Section~\ref{sec:weights} we will take products on blocks so
that the logarithm of the weight is a sum of local functions.

\section{Two thresholds for the height}\label{sec:price}

Let the band increase to $(0,\infty)$. Both costs of degree
become multiples of the probability cost $I(q)$. The
multipliers are different at every $s$ in the range of the
theorem.

\subsection{From one band to all the primes}

Set $\beta=1/s-1\in(0,1)$ and
\begin{align}
 K_s(u)&=\int_0^\infty L_u(y^{-s})\,\dd y,\label{eq:Ku}\\
 R_s(u)&=(C_s/K_s(u))^{1/\beta},\label{eq:ratio}\\
 \chi_s&=\sup_{u>0}\frac{1-R_s(u)}{2u},\qquad
 \lambda_s=\frac1{\beta C_s}\int_0^\infty D(y^{-s})\,\dd y .
                                                     \label{eq:chi}
\end{align}
By \eqref{eq:easyL} the integral $K_s$ is finite and continuous
in $u$, with $K_s(0)=C_s$ and $0<R_s(u)\le1$. For $q>0$
write $H_u$ for the maximizing parameter in
\begin{equation}\label{eq:Hopt}
 \max_{h\ge0}\{hq-K_s(u)(\alpha h)^{1/s}\}=R_s(u)I(q).
\end{equation}
We have $H_u=R_s(u)I'(q)$ by differentiation. This notation
refers to a specified $q$, whereas $H(x)$ in \eqref{eq:H}
denotes a level.

In Theorem~\ref{thm:optimal}, $\Psi_J(u,h)$ tends locally
uniformly to $K_s(u)(\alpha h)^{1/s}$ by domination and a
change of variable. The maxima in $h$ remain on a bounded
interval by keeping a fixed subinterval of $J$ on which
the integral of $\omega$ exceeds $q$. The minimizers in $u$
also stay bounded since $d>0$. Thus the exponent on the right
of \eqref{eq:optimal} tends to $J_d(q)$ of \eqref{eq:shorter}.
It is at least $J_d(q)$ for each band, by positivity of $L_u$.
The function $J_c(q)$ is continuous for $c>0$, $q\ge0$, and
strictly increasing in $q$. To see strictness, evaluate at
a minimizer for the larger level and use $R_s(u)>0$. Hence
\begin{equation}\label{eq:strict}
 J_c(q)=I(q)\ \Longleftrightarrow\ c\ge\chi_s I(q),
 \qquad J_c(q')>I(q)\quad(q'>q,\ c\ge\chi_s I(q)).
\end{equation}

In \eqref{eq:bandlambda}, $h\to I'(q)=H_0$ by convergence
of the derivatives of the transforms and strict increase.
For $t=H_0\omega(y)$ we have
\begin{align}
 \int_0^\infty \omega(y)m(t)\,\dd y&=q,\qquad
 \int_0^\infty (t m(t)-l(t))\,\dd y=I(q),\label{eq:meanprice}\\
 \lim_{J\uparrow(0,\infty)}\lambda_J(q)
        =\int_0^\infty D(t)\,\dd y&=\lambda_s I(q).
                                                    \label{eq:fatou}
\end{align}
The first line follows from \eqref{eq:mgf} by differentiation
and duality. For the second use the bounds after
\eqref{eq:spectralmoment} and $I(q)=\beta C_s(\alpha H_0)^{1/s}$.
Thus the two optimality statements concern exactly the same
degree bound. One asks for a small integral while covering the
event, the other for a large mass at controlled density.

\begin{thm}\label{thm:prices}
The supremum in \eqref{eq:chi} is attained at a finite
positive $u$. With $d_s$ as in \eqref{eq:length},
\begin{equation}\label{eq:prices}
 0<\lambda_s=\lim_{u\downarrow0}\frac{1-R_s(u)}{2u}
                         <\chi_s<d_s .
\end{equation}
\end{thm}

We prove the separation here. Appendix~\ref{sec:fourier}
gives the bounds $\chi_s<\delta_s$ and
$0.584<\lambda_{3/4}<0.586$. In particular the two optimal
coefficients at $s=3/4$ lie in $(0.584,0.600)$.
They both attain their suprema over the range of abscissae
in the limit as $s$ increases to 1. The two limits are
distinct and lie in $(0.7004,0.71)$, by
Proposition~\ref{prop:uniform}. A second construction,
depending only on the moduli of averages of phases, gives
the bound $1/(2B_s)$ in Appendix~\ref{sec:constant}. That
construction also permits a separate calculation of its
limiting cost as $s$ increases to 1.

\subsection{Expanding the penalty}

Write $b(t)=2D(t)$, $v(t)=\mu(t)-b(t)^2$. For this subsection
abbreviate $\int_0^\infty f(y^{-s})\,\dd y$ by $\langle f\rangle$.
We claim that
\begin{equation}\label{eq:Kexp}
 K_s(u)=C_s+u\langle b\rangle+\tfrac12u^2\langle v\rangle
                                                   +o(u^2).
\end{equation}
At fixed $t$ this is the expansion of $\log Z(t,u)$ from
\eqref{eq:easyL}, using \eqref{eq:pi} and
\eqref{eq:spectralmoment}. For a lower bound valid for all $t$
use the density $\phi_t/I_0(t)$ in \eqref{eq:dual}, to get
\begin{equation}\label{eq:negative}
 L_u(t)-l(t)\ge-\log\sum_k\pi_t(k)e^{-2u|k|}
                       \ge u b(t)-u^2\mu(t)/2 .
\end{equation}
Use $-\log x\ge1-x$ and $e^{-x}\le1-x+x^2/2$ for $x\ge0$
where defined.

For an upper bound we need some cancellation among the
frequencies. The two identities for $kI_k$ and
$2I_k'=I_{k-1}+I_{k+1}$ imply
\begin{equation}\label{eq:characteristic}
  (\partial_u-t\tanh u\,\partial_t)Z(t,u)=b(t)I_0(t).
\end{equation}
Indeed with $J_k=I_k(t/2)$, $\partial_t Z$ is
$2\cosh u\sum_{k\ge0}J_kJ_{k+1}e^{(2k+1)u}$.
In $\partial_u Z$ the multiplier $2\cosh u$ becomes
$2t\sinh u$ and the boundary term is $t J_0J_1$.
Integrate with $w=t\cosh u$ fixed to obtain
\begin{equation}\label{eq:Zexact}
 Z(t,u)=I_0(w)+\int_0^u b(w/\cosh r)I_0(w/\cosh r)\,\dd r.
\end{equation}
Both $m(t)/t$ and $b(t)/t^2$ decrease on $t>0$.
By \eqref{eq:Ik} they are averages of
\begin{equation}\label{eq:seriesweights}
           \frac1{2(j+1)},\qquad
           \frac{\binom{2j+1}{j}}{4^{j+1}(j+1)}
\end{equation}
respectively, with weights proportional to $(t/2)^{2j}/(j!)^2$.
For the second multiply the series for $J_0,J_1$ and use
the binomial convolution. Each sequence decreases, and
increasing $t$ shifts the weights towards larger $j$, as is
also seen by differentiating the averages.

Consequently $l(w)-l(t)\le\mu(t)\sinh^2u/2$ and the integral
in \eqref{eq:Zexact} divided by $I_0(w)$ is at most
$b(t)\cosh^2u\int_0^u\sech^2 r\,\dd r=b(t)\sinh(2u)/2$.
By \eqref{eq:easyL}, for $0<u<1/2$,
\[
                L_u(t)-l(t)\le u b(t)+O(u^2(\mu(t)+b(t))).
\]
Together with \eqref{eq:negative} this proves \eqref{eq:Kexp}
by dominated convergence.

\subsection{A strict variance inequality}

Let $A z^k=2|k|z^k$ on the circle. Use $(\,\cdot\,,\,\cdot\,)$
for the $L^2$ inner product. By \eqref{eq:pi} and
\eqref{eq:spectralmoment}, $b(t)=(\psi_t,A\psi_t)$ and
$\|(A-b(t))\psi_t\|_2^2=v(t)$. For $t>0$ we have
\begin{equation}\label{eq:strictvariance}
 b'(t)=\big((\Re z-m(t))\psi_t,(A-b(t))\psi_t\big),
                   \qquad b'(t)^2<m'(t)v(t).
\end{equation}
Indeed differentiate $\psi_t$ and use Cauchy--Schwarz.
Equality would make $2k$ an affine function of
\[
 \frac{I_{k-1}(x)+I_{k+1}(x)}{2I_k(x)}
                 =\frac{k}{x}+\frac{I_{k+1}(x)}{I_k(x)}
              \quad(k\ge0,\ x=t/2).
\]
The last ratio is positive and tends to zero, since it is
at most $x/(2(k+1))$ by \eqref{eq:Ik}. This rules out
an affine relation.

Changing variable to $t=y^{-s}$ and integrating by parts,
\[
 \langle t m\rangle=(1+\beta)C_s,\quad
 \langle t^2m'\rangle=\beta(1+\beta)C_s,\quad
 \langle t b'\rangle=(1+\beta)\langle b\rangle .
\]
Boundary terms vanish by the preceding bounds at zero and
infinity. The last integral is absolutely convergent by the
second identity and \eqref{eq:strictvariance}. Applying
Cauchy--Schwarz once more gives
\[
       (1+\beta)^2\langle b\rangle^2
                    <\beta(1+\beta)C_s\langle v\rangle .
\]
It follows from \eqref{eq:Kexp} that
\[
 R_s(u)=1-2\lambda_s u-\frac{u^2}{2\beta C_s}
   \left(\langle v\rangle-
           \frac{1+\beta}{\beta C_s}\langle b\rangle^2\right)
       +o(u^2).
\]
The bracket is strictly positive. Thus the quotient in
\eqref{eq:chi} has values strictly above its limit at zero.
Since it tends to zero at infinity, it has an interior
maximum. This proves all but the final bound in
\eqref{eq:prices}.

\section{Large prime sums on a finite interval}\label{sec:weights}

We now return to vertical translates. For the upper bound we
can choose the polynomial after fixing an event. For the lower
bound we must retain control of many nearby translates under
one and the same weight.

\begin{lem}\label{lem:bandupper}
Let $\liminf(\log Y)/B\ge c>0$. For any fixed band $J$, $q>0$
and fixed $C>0$,
\begin{equation}\label{eq:bandupper}
 \PP_Y\left(\sup_{|v|\le X^C}|Z_J(t+v)|\ge q\right)
                   \le \exp((-J_c(q)+o(1))N).
\end{equation}
The same holds for thresholds tending to $q$.
\end{lem}

\begin{proof}
For a fixed shift and a fixed direction, use
Lemma~\ref{lem:allocate} with $0<d<c$ and $b=J_d(q)$.
Rotate the phases by the direction and take $h=H_u$ in
\eqref{eq:chooseF}. Then \eqref{eq:allocate} holds by
\eqref{eq:Hopt}, \eqref{eq:pnt} and positivity of $L_u$
outside $J$, even if $q$ exceeds the largest attainable real
part on the band. The majorant transfers by \eqref{eq:laurent}
with negligible error. A finite net of directions with a
slightly lower threshold treats the modulus. Since
$|Z_J'|\ll_J R$ in the ordinate, a grid of shifts with mesh
$X^{-1}$ costs $O_C(L)=o(N)$ in the logarithm. Use continuity
as the threshold tends to $q$ and $d\uparrow c$.
\end{proof}

\begin{lem}\label{lem:bandlower}
Suppose $\tau>0$, $C>0$ and
$\liminf(\log Y)/B>\lambda_s I(\tau)$. For every $\eps>0$
and every sufficiently wide fixed band $J=[l,m]$,
\begin{multline}\label{eq:bandlower}
 \liminf\frac1N\log\PP_Y\big\{|Z_J(t)+\tau|<\eps,\quad
           \sup_{|v|\le X^C}|Z_J(t+v)|\le\tau+\eps\big\}\\
                                                \ge-I(\tau).
\end{multline}
Here sufficiently wide means that $l$ is sufficiently small
and $m$ sufficiently large. The bound is uniform in $U$.
\end{lem}

\subsection{A positive weight in a fixed number of variables}

For $t_0>0$, on $n$ circles take
$G=\prod_{i=1}^n\psi_{t_0}(-z_i)$. The sign gives the bias
towards the negative real axis. Project $G$ onto the
frequencies with both degrees at most $n(D(t_0)+\delta)/2$,
for fixed $\delta>0$, obtaining $A$. By the argument of
Theorem~\ref{thm:affinity}, $\|A-G\|_2=o(1)$ as $n\to\infty$.
Use the strictly positive polynomial
\begin{equation}\label{eq:blockweight}
         W_0=\frac{|A|^2+e^{-n}}{\EE|A|^2+e^{-n}} .
\end{equation}
It has mean one, and each sign has degree at most
$n(D(t_0)+\delta)$. We have $\EE|W_0-G^2|=o(1)$, hence
uniformly in $i$,
\begin{equation}\label{eq:blockcost}
 \EE W_0 z_i=-m(t_0)+o(1),\qquad
 \frac1n\EE W_0\log W_0=t_0m(t_0)-l(t_0)+o(1).
\end{equation}
For the second assertion both densities are at most
$e^{O_{t_0}(n)}$, by the absolute coefficient sum of $G$
using \eqref{eq:Ik}. Up to this bound the positive part of
$x\log x$ is Lipschitz with constant $O_{t_0}(n+1)$ and the
negative part is bounded by $1/e$. This proves the assertion
by comparison with the product density. The added constant in
\eqref{eq:blockweight} will allow us to approximate $\log W_0$
without singularities.

\subsection{Transferring the weight and the envelope}

\begin{proof}[Proof of Lemma~\ref{lem:bandlower}]
Write $H_0=I'(\tau)$ and choose
$\lambda_s I(\tau)<d<\liminf(\log Y)/B$. Fix a band wide
enough that
\[
 0\le\tau-\int_J\omega(y)m(H_0\omega(y))\,\dd y<\eps/8
\]
by \eqref{eq:meanprice}. Given any $\eta>0$, partition $J$
into small intervals, choose $\omega_i$ equal to $\omega$
at one point of each, and use $t_0=H_0\omega_i$ in that
interval. Group its primes into blocks of size $n$, ignoring
the fewer than $n$ remaining primes. Let $W$ be the product
of all the weights \eqref{eq:blockweight}.

For each fixed accuracy, first choose the partition, then a
small $\delta$, then a large $n$, all fixed before $X$ tends
to infinity. The sum of the degree bounds is at most $dN$
for large $X$ by \eqref{eq:fatou} and \eqref{eq:pnt}.
By independence on the torus, \eqref{eq:blockcost} and
\eqref{eq:meanprice}, we can also ensure that
\begin{align}
 |\EE W Z_J+\tau|&<\eps/4,\qquad
 \frac1N\EE W\log W<I(\tau)+\eta,\label{eq:tilttransfer}\\
 |\EE W Z_\theta|&\le\tau+\eps/4,\qquad
 Z_\theta=\frac1N\sum_{p/B\in J}\omega(p/B)\theta_p z_p,
                           \quad |\theta_p|=1.\label{eq:allrotations}
\end{align}
Indeed the entropy integrand in \eqref{eq:meanprice} is
nonnegative, so the omitted part of the integral cannot
increase the required upper bound. For \eqref{eq:allrotations}
take absolute values of the expectations of the phases
individually. All the errors are bounded by the errors of
Riemann sums, the errors in \eqref{eq:blockcost} times fixed
constants depending on $J$ and an $o(1)$ for the incomplete
blocks and \eqref{eq:pnt}.

Under $W$ on the torus, the variances of $Z_J$ and
$N^{-1}\log W$ are $O_{n,J,\delta}(1/N)$ by independence of
the blocks, with the partition fixed. The mean, second moment
and total mass transfer to the interval, each with error $o(1)$.
For $Z_J$ this is immediate from \eqref{eq:laurent}.
For $N^{-1}\log W$ approximate each of the finite list of
continuous functions $\log W_0$ uniformly by a Laurent
polynomial, to arbitrary fixed accuracy. After summation
and division by $N$ the error remains bounded by a fixed
multiple of that accuracy. This holds also after squaring,
since the normalized logarithm is bounded for fixed blocks.
Each term of the square involves at most two blocks. The extra
degree is therefore $O(1)$, with the approximation fixed,
and the absolute coefficient sum after multiplication by
$W$ is $e^{O(N)}$ or less. Apply \eqref{eq:laurent}, then
let the approximation error tend to zero. Consequently,
except on a set of $W$-mass $o(1)$ on the interval,
\begin{equation}\label{eq:remove}
      |Z_J(t)+\tau|<\eps,\qquad \log W(t)\le N(I(\tau)+2\eta).
\end{equation}

For the envelope we need an exponentially small exceptional
mass. On the torus under $W$, uniformly in the rotations in
\eqref{eq:allrotations},
\[
 \EE W\mathbf1_{\{|Z_\theta|>\tau+\eps/2\}}
                                        \le e^{-\eta_1 N}
\]
for some $\eta_1>0$. Indeed apply the bounded differences
estimate for sums of independent blocks to both coordinates.
Each block contributes $O_J(n/N)$ and there are $O_J(N/n)$
blocks, with $n$ fixed. Equivalently, for each centred real
contribution of absolute value at most $a$, use
$\EE e^{vX}\le\cosh(va)\le e^{v^2a^2/2}$ by convexity.

As $|Z_\theta|\ll_J1$, for a sufficiently small fixed
$\gamma_1>0$ we have
\[
 \EE W\left(\frac{|Z_\theta|}{\tau+3\eps/4}\right)^{
                       2\lfloor\gamma_1 N\rfloor}
                                         \le e^{-\eta_2 N}
\]
with some $\eta_2>0$, by splitting at $\tau+\eps/2$.
Choose also $d+\gamma_1<\liminf(\log Y)/B$. The last test
transfers by \eqref{eq:laurent}, since the coefficient sum
of $Z_\theta$ in absolute value is bounded independently of
the rotations. Take $\theta_p=p^{-\ii v}$ on the grid in
Lemma~\ref{lem:bandupper}. By Markov's inequality and the
grid size the envelope holds with $W$-mass $1-o(1)$ on the
interval. Removing the weight by \eqref{eq:remove} gives
the lower bound with $I(\tau)+2\eta$. Let $\eta\downarrow0$
on the same band.
\end{proof}

\section{Primes outside the band}\label{sec:bands}

A zero depends on all primes up to $X$. To show that a prime
sum on one band is forced to be large, we must exclude substantial
cancellation coming entirely from other primes. A mean square
alone would leave exceptional sets many orders of magnitude
too large for this purpose.

For $J=[l,m]$ let $\cB=\{p:p/B\in J\}$. Use the polynomials
\begin{equation}\label{eq:outside}
 A_\pm(z)=\sum_{\substack{n\le X\\p\mid n\Rightarrow p\notin\cB}}
                          d_{\pm\alpha}(n)n^{-z}.
\end{equation}
For negative parameter use the coefficients from the binomial
series, so $|d_{-\alpha}(n)|\le d_\alpha(n)$.

\begin{lem}\label{lem:outside}
Suppose $\liminf(\log Y)/B>0$. Fix $M,C,A,\eps>0$.
For $l$ sufficiently small and $m$ sufficiently large, outside
a set of $\PP_Y$-probability at most $e^{-AN}$,
\begin{equation}\label{eq:outsidegood}
      e^{-\eps V}\le |A_+(s'+u/R+\ii(t+v))|\le e^{\eps V}
\end{equation}
simultaneously for $s\le s'\le s+b$, $|u|\le M$ and
$|v|\le X^C$, with $s',u,v$ real.
\end{lem}

\begin{proof}
We will bound both $|A_\pm|$ by $e^{\eps V/2}$ and
$|A_+ A_--1|$ by $1/2$. The product minus one has coefficients
supported on $X<n\le X^2$ and bounded in modulus by
$d_{2\alpha}(n)$. Indeed convolution cancels the coefficients
up to $X$, and all three polynomials exclude the band.

Let $0<c<\liminf(\log Y)/B$. Consider one of the polynomials,
or a part of it on $a\le(\log n)/L\le d$ with $0\le a<d\le2$.
Write $D$ for this part evaluated at the argument in
\eqref{eq:outsidegood}. For $h>0$ with $hd/2<c$, choose
$2k\sim hB^s$ with $k$ integral. The length of the $k$th
power is at most $\exp((hd/2+o(1))B)$, so \eqref{eq:mean}
applies. For any fixed $\lambda\ge0$ and $\cD=(0,\infty)
\setminus[l,m]$, we get
\begin{equation}\label{eq:outsidecost}
  \frac1N\log\EE_Y |D|^{2k}
     \le -h\lambda a+
   \int_{\cD}\log I_0(2h\alpha e^{M+\lambda}y^{-s})\,\dd y+o(1).
\end{equation}
Indeed each coefficient is majorized by
$e^{-\lambda a V}d_{2\alpha}(n)n^{-s+(M+\lambda)/R}$.
After expanding the $k$th power and summing squares we can
take absolute values and extend the latter coefficients to all
integers with prime factors at most $X$ outside $\cB$.
This proves \eqref{eq:outsidecost} by \eqref{eq:productmgf}.

First choose $h$ so large that $h\eps/3>A+3$. Use it on the
initial parts of $A_\pm$, with $a=0,\lambda=0$ and $d=\delta$
small enough that $h\delta/2<c$. Use threshold $e^{\eps V/3}$.
Next choose a different $h<c/2$ on the remaining parts and
on the whole defect $A_+ A_--1$. In these cases $a\ge\delta$
and we can take $\lambda$ so large that $h\lambda\delta>A+3$.
Use threshold $1/8$ for all three. Finally choose the band
so wide that both integrals in \eqref{eq:outsidecost} are
smaller than 1. Markov's inequality now gives more than the
required saving at any one argument.

The values and first derivatives of the polynomials in question
are bounded by $X^{O(1)}$ throughout the indicated range, from
the absolute sums and the polynomial bound on $d_{2\alpha}(n)$.
For the latter one can majorize by an integer divisor function
of fixed order. A grid of step $X^{-K}$ with $K$ sufficiently
large increases the thresholds by $o(1)$ and uses only
$\exp(O(L))$ tests. This proves the stated simultaneous event.
\end{proof}

\subsection{Putting the band back}

With a fixed band define
\begin{equation}\label{eq:aux}
  A(z)=\prod_{p\in\cB}(1-p^{-z})^{-\alpha},\qquad
  Q(z)=A(z)A_+(z),\qquad G(z)=Q(z)-P_X(z).
\end{equation}
The section of $Q$ at $X$ is exactly $P_X$, by writing
each integer uniquely as a product of its part from $\cB$
and its part from outside. This identity applies to the
coefficients of the full series, including repeated prime factors.

On a fixed compact set of $\xi$ we have
\begin{equation}\label{eq:detA}
 \frac1V\Log A(s+\ii(t+v)+\xi/R)=e^{-\xi}Z_J(t+v)+o(1)
\end{equation}
uniformly in $t,v\in\R$. Here $\Log$ denotes the logarithm
defined by the series. Indeed $(\log p)/R=1+O_J(1/R)$ in the
band, the absolute sum of the first harmonics is $O_J(V)$
and the subsequent harmonics cost $O_J(B^{1-2s})$.
If we replace $s$ in the argument of $A$ by $s'=s+r/R$,
$0\le r\le bR$, the main term on the right is multiplied by
$e^{-r}$, still with an additive $o(1)$ uniform in $r$.
For bounded $r$ use the first assertion. For $r\to\infty$
use the absolute sum and $(\log p)/R\ge1/2$.

Suppose \eqref{eq:outsidegood} holds and that
\begin{equation}\label{eq:envelope}
                 \sup_{|v|\le X^C}|Z_J(t+v)|\le q'
\end{equation}
for some $q'>0$. Then, for $|u|\le M$ and $|v|\le X^C$,
\begin{equation}\label{eq:Qbound}
  V^{-1}\big|\log|Q(s'+u/R+\ii(t+v))|\big|
               \le q'e^{-r-u}+\eps+o(1).
\end{equation}
For $z=s'+\ii t+\xi/R$, the two kernels therefore give
\begin{equation}\label{eq:moving}
 \frac1V\log|D_\lambda(z)|
   \le \lambda+q'e^{-r-\Re\xi-\lambda}+\eps+o(1)
\end{equation}
for $\lambda$ bounded away from zero and $|\Re\xi+\lambda|\le M$,
with $\xi$ in a fixed compact set. Here $D_\lambda=P_X$ if
$\lambda>0$ and $D_\lambda=G$ if $\lambda<0$.
We choose $C$ sufficiently large in terms of $s,\alpha,b,M$.
In fact the part of the integral in \eqref{eq:kernel} with
frequency larger than $X^C/2$ in modulus uses $|A|\le e^{O_J(V)}$
and $|A_+|\le X^{O(1)}$, the latter bound independent of the
band. The decay $X/t^2$ of the kernel makes this part smaller
than $e^{-D V}$ for every fixed $D$, since $V=o(L)$. Thus $C$
can be chosen before the band. All estimates remain valid on
sequences where $q'$ tends to a positive limit.

\section{Counting exceptional ordinates}\label{sec:upper}

For $v>0$ put
\begin{equation}\label{eq:M}
 \cM(v)=
 \begin{cases}v&v\le1,\\1+\log v&v\ge1.\end{cases}
\end{equation}
The minimum of $\lambda+v e^{-\lambda}$ over $\lambda\ge0$
is $\cM(v)$. The minimum over $\lambda\le0$ is $1+\log v$
when $v\le1$. When the minimum is at zero we use a small
nonzero $\lambda$ of the required sign.

\subsection{Why a large prime sum is necessary}

Take $x\ne0$, $q=H(x)$, and $0<q'<q$. Suppose
\eqref{eq:outsidegood} and \eqref{eq:envelope} hold, with $M,C$
sufficiently large and $\eps$ sufficiently small depending on
$q',x$. Then for all large $X$ there is no solution of
\eqref{eq:points} at ordinate $t$.

For $x>0$ minimize \eqref{eq:moving} with $\xi=0$, $r$ replaced
by its lower bound zero, and $\lambda>0$. The upper bound on
the normalized logarithm of the sum is at most
$\cM(q')+2\eps<x$. For $x<0$ we have $q'<\kappa$ and use
\eqref{eq:moving} with $\lambda=\log q'<0$ instead. At any
point $s'+\ii t$ the bounds give
\[
 \frac1V\log|G|\le 1+\log q'+\eps+o(1),\qquad
 \frac1V\log|Q|\ge -q'-\eps-o(1).
\]
The strict inequality $1+\log q'<-q'$ makes the remainder
exponentially smaller than the product. Hence
$V^{-1}\log|P_X|\ge -q'-2\eps>x$ for large $X$, including
when $x=-\infty$.

\subsection{From a bound for measure to a bound for number}

We record the details because we also use this passage with
conditions on a neighbourhood of a point.

\begin{lem}\label{lem:cover}
For $|w|\le e^{A_1 V}$ with fixed $A_1$, any interval of
ordinates of length 1 contains $O(L)$ solutions of $P_X=w$
with $s\le\Re z\le s+b$. Suppose that each ordinate of a
family of such solutions in \eqref{eq:points} is within
an interval of length $X^{-K}$ contained in a measurable set
$E\subset[U-1,U+Y+1]$, with $K>0$ fixed. Their number is
$O(L X^K |E|)$.
\end{lem}

\begin{proof}
Choose a fixed large abscissa $s_1>s+b$. The values at that
abscissa and at two heights separated by $\pi/\log 2$ satisfy
\[
 \left|P_X(s_1+\ii t)-P_X(s_1+\ii t+\ii\pi/\log 2)\right|
                 \ge \alpha 2^{-s_1}.
\]
Indeed twice the absolute sum for $n\ge3$ can be made smaller
than $\alpha 2^{-s_1}$. Take $t$ at the bottom of the unit
interval. At least one value is separated from $w$ by a fixed
positive amount. Apply Jensen's formula there with two fixed
radii, the smaller disk covering the required rectangle. The
maximum on the larger disk is $X^{O(1)}$, proving the first
assertion. The intervals inside $E$ have overlap at most $O(L)$
by this bound, which proves the second.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:allcount}]
The case $x=0$ follows from Lemma~\ref{lem:cover}. For $x\ne0$
fix $q'<q$ and the parameters above. Choose $A>I(q)+1$ in
Lemma~\ref{lem:outside}. At the ordinate of a solution at least
one of the estimates used there fails, or \eqref{eq:envelope}
fails. Enlarge the exceptional sets by relaxing their defining
inequalities by $o(1)$ so that each such ordinate lies in
an interval as in Lemma~\ref{lem:cover}. More precisely,
use the upper tests on $A_\pm$ and $A_+A_--1$ in the proof of
Lemma~\ref{lem:outside}, and the test on $|Z_J|$. A violation
at one point still gives a violation with thresholds reduced
by $X^{-1}$ within distance $X^{-K}$, for a sufficiently large
fixed $K$, by the polynomial derivative bounds. The probability
estimates for these tests include this margin. We may use the
enlarged interval of ordinates. The loss $O(L X^K)$ contributes
$o(N)$ to the logarithm. Lemma~\ref{lem:bandupper} and then
$q'\uparrow q$ give the result.
\end{proof}

For later use note a consequence of the same argument. Suppose
$q>0$ and $c\ge\chi_s I(q)$ and assume the lower bound in
\eqref{eq:allcount}, to be proved next. With probability
tending to one at a uniformly sampled solution, we can
impose \eqref{eq:outsidegood} and \eqref{eq:envelope} with
$q'=q+\delta$ for any fixed $\delta>0$, any prescribed
$M,C,\eps$ and a sufficiently wide fixed band.
This follows by \eqref{eq:strict}, with $A>I(q)$.
One can impose any finite list of these requirements at once.

\section{Producing points at finite height}\label{sec:lower}

It is important that the point produced lie strictly inside
the strip. We pay for a slightly larger bias than the minimum
one. This moves a part of the limiting curve to the right
of the line on which we impose the bias.

\begin{proof}[Lower bound in Theorem~\ref{thm:allcount}]
Suppose $c>\lambda_s I(q)$, with $q=H(x)$ possibly zero.
Choose $\tau>q$ so close that $c>\lambda_s I(\tau)$. Use the
interval of ordinates with one unit removed at each end,
which still satisfies the same lower bound on the limit
inferior. Fix $A>I(\tau)+1$.

For a small fixed $\delta>0$ consider the three requirements
\begin{equation}\label{eq:produce}
 |Z_J(t)+\tau|<\delta,\qquad
 \sup_{|v|\le X^C}|Z_J(t+v)|\le\tau+\delta,\qquad
 \eqref{eq:outsidegood}\text{ with }\eps=\delta .
\end{equation}
Here $M,C$ are as large as needed for \eqref{eq:moving}.
For every sufficiently wide fixed band, the first two events hold together with probability at least
$\exp(-(I(\tau)+o(1))N)$ by Lemma~\ref{lem:bandlower}.
The last fails with probability at most $e^{-AN}$ by
Lemma~\ref{lem:outside}. Subtracting leaves the same lower
bound on the exponential scale.

We use these estimates along a diagonal sequence. At step $j$
use $\delta=1/j$, with $M,C$ large enough to treat
$|\xi|\le j$, $1/j\le|\lambda|\le j$. Choose the band last.
Increase the threshold for $X$ so that the joint probability
is at least $\exp(-(I(\tau)+1/j)N)$, and the deterministic
errors in \eqref{eq:detA} and \eqref{eq:moving} on these ranges
are at most $1/j$. Use step $j$ up to the next threshold.
There is no assertion of uniformity for all varying bands.

On every resulting sequence of ordinates the functions
$F=P_X$, $G=Q-P_X$ and $Q$ evaluated at $s+\ii t+\xi/R$
satisfy the hypotheses of Proposition~\ref{prop:curve} with
$\gamma=-\tau$. Indeed \eqref{eq:detA} and \eqref{eq:outsidegood}
give \eqref{eq:Qhyp}, and $\lambda=\log\tau-\Re\xi$ gives
\eqref{eq:Fhyp} and \eqref{eq:Ghyp} by \eqref{eq:moving}.
Use $\lambda=\pm1$ for local upper bounds across the line.
Fix a disk from Corollary~\ref{cor:exists}. Every retained
ordinate produces a $w$-point there for large $X$, since
otherwise a sequence of exceptions would contradict that
corollary. The point lies in \eqref{eq:points}. Each such
point can serve a set of ordinates of length only $O(1/R)$.
The resulting lower bound for $N^{-1}\log(n_X/Y)$ in the
limit is $-I(\tau)$. Let $\tau\downarrow q$.
\end{proof}

\section{What a point in the strip forces}\label{sec:centre}

Throughout this section $x\ne0$, $q=H(x)$ and
$\liminf(\log Y)/B\ge\chi_s I(q)$. Write the random point of
\eqref{eq:points} as $\rho=s+r/R+\ii t$, so $0\le r\le bR$. Denote the function $Q$ of \eqref{eq:aux}
in the original variable by $Q_J$. In local coordinates use
\[
 F(\xi)=P_X(\rho+\xi/R),\qquad Q(\xi)=Q_J(\rho+\xi/R),\qquad
 G(\xi)=Q(\xi)-F(\xi),
\]
where we suppress the choice of band in $Q$ and $G$.

\subsection{The displacement of the centre}

Fix $\eta>0$. Take $q'>q$ so close to $q$ that
$q'e^{-\eta}<q$. In \eqref{eq:Qbound} and \eqref{eq:moving},
at $\xi=0$ and $r\ge\eta$, we could replace $q'e^{-r}$ by
$q'e^{-\eta}$. The exclusion argument of Section~\ref{sec:upper}
then rules out $F(0)=w$ for sufficiently small $\eps$ and large
$M,C$. By the last observation of that section, the estimates
used in the exclusion hold with probability tending to one.
Consequently $r\to0$ in probability.

Here and below we use a deterministic formulation on sets of
centres of probability tending to one. At step $j$ impose
$r\le1/j$, \eqref{eq:outsidegood} with $\eps=1/j$ and
\eqref{eq:envelope} with $q'=q+1/j$. Take $M,C$ sufficient for
$|\xi|\le j$, $1/j\le|\lambda|\le j$, and take a sufficiently
wide fixed band $J_j$. Choose successive thresholds for $X$
such that the exceptional proportion at step $j$ is at most
$1/j$ and the deterministic errors in \eqref{eq:detA} and
\eqref{eq:moving} on those ranges are at most $1/j$.
Use step $j$ between consecutive thresholds. We may widen each
band as much as needed before choosing the thresholds. All
limits below hold along arbitrary sequences of the retained
centres, with subsequences specified when needed.

Pass to a subsequence for which $Z_{J_j}(t)\to z_*$,
$|z_*|\le q$. Then locally uniformly,
\begin{equation}\label{eq:localproduct}
              V^{-1}\log|Q(\xi)|=\Re(z_* e^{-\xi})+o(1).
\end{equation}
For $F,G$ we have \eqref{eq:Fhyp}, \eqref{eq:Ghyp} by
\eqref{eq:moving} with $\lambda=\log q-\Re\xi$, and local
upper bounds on the whole plane by using $\lambda=\pm1$.
In particular
\begin{equation}\label{eq:Fmajor}
 \limsup V^{-1}\log|F(\xi)|\le \cM(qe^{-\Re\xi})
\end{equation}
by minimizing over fixed positive $\lambda$.

\subsection{When the product is visible at the centre}

For $x<1$ we have $q<1$, so \eqref{eq:Ghyp} holds at zero.
If $x\le-\kappa$, then $1+\log q=-\kappa$ and $Q(0)=G(0)+w$
forces $\Re z_*\le-\kappa$. Thus $z_*=-\kappa$. For
$-\kappa<x<1$, $x\ne0$, the strict inequality $1+\log q<x$
shows that $Q(0)/w\to1$ exponentially fast in $V$.
It follows that $\Re z_*=x$, hence $z_*=x$. We have proved
\begin{equation}\label{eq:phaseforced}
                   Z_{J_j}(t)\longrightarrow\gamma
\end{equation}
without any extraction. Apply Proposition~\ref{prop:curve}
with this $\gamma$. In particular
\begin{equation}\label{eq:localW}
        V^{-1}\log|F-w|\longrightarrow W_x
                       \quad\text{in }L^1_{\rm loc}(\C).
\end{equation}

In the strict range $-\kappa<x<1$, $x\ne0$, there is a small
fixed disk about zero where $u_\gamma>h_q$ and $\Re\xi>\log q$.
On a smaller disk $F/Q\to1$ uniformly. Take the analytic
logarithm of $F/w$ with value zero at zero and divide it by $V$.
Its real part tends locally uniformly to $u_\gamma-x$. Thus
the logarithm so normalized converges with its derivatives to
$x(e^{-\xi}-1)$, by interior estimates for harmonic functions
and the Cauchy--Riemann equations. Taylor expansion at $\xi=v/V$
proves \eqref{eq:atcentre}, since $RV=L$.

\subsection{Large prescribed values}

For $x\ge1$ we have $\log q=x-1$. The argument is different
because \eqref{eq:phaseforced} is no longer available. Write
$h=x-\Re\xi$ and let $v$ be any subsequential $L^1_{\rm loc}$
limit of $V^{-1}\log|F|$. Compactness follows from
Lemma~\ref{lem:logs} since $F(0)=w$. By \eqref{eq:Fmajor}
and the value at zero, $v(0)=x$. For $x>1$ we have $v\le h$
throughout $\Re\xi<\log q$. Thus $v=h$ in this half-plane.
When $x=1$, the same upper bound holds to the left of zero
and $v-h\le e^{-\Re\xi}-1+\Re\xi=O(|\xi|^2)$ to the right
near zero. Lemma~\ref{lem:touch} gives $v=h$ again on the left.
In both cases \eqref{eq:Fmajor} is strictly below $x$ for
$\Re\xi>0$. On the two open half-planes these estimates identify
the logarithm of $F-w$ almost everywhere after extraction,
as in the proof of Proposition~\ref{prop:curve}. This proves
\eqref{eq:localW} also for $x\ge1$.

We record one detail for the spacings. For $x=1$ at any
$\xi_0$ on the imaginary axis with $\Re(z_*e^{-\xi_0})<1$,
\eqref{eq:localproduct} and \eqref{eq:Ghyp} imply $v\le h$
on the right near $\xi_0$. Hence $v\le h$ on a whole disk
about $\xi_0$ by averaging. As equality holds on the left,
$v=h$ throughout this disk. There is at most one excluded
point per period. For $x>1$ there are no exclusions.

\subsection{The mass on each arc}

Taking Laplacians in \eqref{eq:localW} gives \eqref{eq:allcloud}.
For $x\ge1$ the jump in normal derivative is 1 along the
imaginary axis. For $x<1$, write $r_0=|a_\gamma(\xi)|$.
At $r_0=1$ we have $u_\gamma\le1=h_q$, with equality only
at $a_\gamma=1$. Thus $U_\gamma$ is continuous and locally
Lipschitz across this line. In $r_0<1$ the two contributions
agree where $|a_\gamma e^{1-a_\gamma}|=1$. For fixed argument
$\theta$ of $a_\gamma$, the difference
$1+\log r_0-r_0\cos\theta$ is strictly increasing up to $r_0=1$.
Its zero is in $[\kappa,1]$. It is at $\kappa$ only for
$\theta=\pi$ and at $1$ only for $\theta=0$ modulo $2\pi$.
Near $a_\gamma=1$ the analytic function
$1+\Log a_\gamma-a_\gamma$ has a double zero, so the two
arcs there have distinct tangents. The smallest possible
$U_\gamma$ is $-\kappa$. Indeed for $r_0\ge\kappa$ use $h_q$,
and for $r_0<\kappa$ use $u_\gamma\ge-r_0$.

For $x<1$ the additional level $x$, if finite, can meet the
first curve only at $r_0=e^{x-1}$, in finitely many points
per period. Elsewhere the nontrivial boundaries are smooth
arcs across which two harmonic functions exchange dominance.
Green's formula gives arc density equal to the magnitude of
the gradient of their difference divided by $2\pi$, yielding
\eqref{eq:factors}. There is no mass at the exceptional points.
Indeed the distributional Laplacian of the locally Lipschitz
potential gives mass $O(\delta)$ on a disk of radius $\delta$
there, by a smooth cutoff and integration by parts once.
For $\gamma=-\kappa$ and $x\le-\kappa$ we recover precisely
\eqref{eq:limitcloud} and the geometry in \eqref{eq:amap}.

On the cylinder modulo $2\pi\ii$, integrate the Laplacian
between two vertical lines far to either side. The horizontal
derivative is $-1$ on the left and has mean zero on the right,
where $W_x$ is either constant or $u_\gamma$. The flux gives
mass one after division by $2\pi$. This proves
Theorems~\ref{thm:allcloud} and~\ref{thm:cloud}.

\section{Prime phases seen from the centre}\label{sec:empirical}

The proof of the count allowed equality in the condition
$c\ge\chi_s I(q)$. We now ask what else the primes can do
at precisely this length. There will be a compact family of
possible distributions. We prove a concentration statement
for the whole family and show why the majorants alone cannot
select between its members.

\subsection{The family of distributions}

Let $q>0$, $\sigma=\pm1$ and $c\ge\chi_s I(q)$. Write
\begin{align}
 \cU_c(q)&=\{u\ge0:2uc+R_s(u)I(q)=I(q)\},\label{eq:priceset}\\
 \mu_{u,y}&=\mu_u[H_u\omega(y)\sigma\Re z],\qquad
 m_u(g)=\int_0^\infty\int_\T g(y,z)\,\dd\mu_{u,y}(z)\,\dd y .
                                                   \label{eq:profilemean}
\end{align}
Here $H_u=R_s(u)I'(q)$, the probability in \eqref{eq:profilemean}
was defined after \eqref{eq:generaldual}, and $g$ is continuous
of compact support in $(0,\infty)\times\T$. The map $u\mapsto
m_u(g)$ is continuous by \eqref{eq:profilederiv}.
At $u=0$ the integral is the right side of \eqref{eq:phases}.
For $u>0$ and $H_u\omega(y)\ge\sinh^{-2}u$ the law
$\mu_{u,y}$ is a unit mass at $\sigma$ by \eqref{eq:largeL}.
The compact set $\cU_c(q)$ consists just of zero if
$c>\chi_s I(q)$. At equality it contains zero and a nonempty
compact set of positive numbers bounded away from zero by
Theorem~\ref{thm:prices}.

For any fixed list $\mathbf g=(g_1,\ldots,g_k)$ of such real
functions define
\[
 \mathbf T=\frac1N\sum_p\mathbf g(p/B,z_p),\qquad
 \cM_c=\{\mathbf m_u=(m_u(g_i))_{i=1}^k:u\in\cU_c(q)\}.
\]
At an ordinate $t$ put $z_p=p^{-\ii t}$ and write $\mathbf T(t)$.
Use the maximum norm for distances in $\R^k$.

\begin{thm}\label{thm:phasefamily}
In Theorem~\ref{thm:allcloud} suppose $x<1$, $x\ne0$ and
take $\sigma=\gamma/q$. Then
\begin{equation}\label{eq:phasefamily}
          \dist(\mathbf T(\Im\rho),\cM_c)\longrightarrow0
                              \quad\text{in probability}.
\end{equation}
\end{thm}

In particular one parameter must account for all the tests
simultaneously. For $c>\chi_s I(q)$ this is
Theorem~\ref{thm:phases}, using real and imaginary parts.

\subsection{A strict gain outside the family}

For each $\delta>0$ there are $\eta,\eta'>0$ such that,
for every fixed band $J$ containing the supports in $y$ in
its interior, for all sufficiently large $X$ depending on $J$,
\begin{equation}\label{eq:jointbad}
 \PP_Y\{\sigma\Re Z_J(t)\ge q-\eta,\quad
          \dist(\mathbf T(t),\cM_c)\ge\delta\}
                              \le e^{-(I(q)+\eta')N}.
\end{equation}
Here we require $\liminf(\log Y)/B\ge c$. In particular the
two margins may be kept when widening the band.

To prove this, the vectors $\mathbf T$ to be excluded lie
in a fixed compact set at distance at least $\delta$ from
$\cM_c$, by \eqref{eq:pnt}. Fix a vector $\mathbf v$ there.
For $0\le u\le 2 I(q)/c$ write $f_u(y,z)=H_u\omega(y)\sigma\Re z$.
We may perturb this function by $a g(y,z)$, where $g$ is
a signed member of the list and $a\ge0$. The penalty for
this change, integrated over $J$, is
\[
 Q_u(a,g)=\int_0^\infty\big(\cL_u[f_u(y,\cdot)+a g(y,\cdot)]
                         -\cL_u[f_u(y,\cdot)]\big)\dd y .
\]
Only the compact support in $y$ matters. The expression is
continuous in $u$ and by \eqref{eq:profilederiv} its derivative
in $a$ at zero is $m_u(g)$, using the uniform norm bound
for the difference quotient.

If $u\in\cU_c(q)$, some signed coordinate $v_g$ of
$\mathbf v$ exceeds $m_u(g)$ by at least $\delta$.
Take $a>0$ small enough to get
\[
                 2uc+R_s(u)I(q)+a v_g-Q_u(a,g)>I(q).
\]
For all other $u$ this holds with $a=0$. A finite covering
of the compact set of pairs $(u,\mathbf v)$ gives a uniform
strict margin with finitely many perturbations. More explicitly,
for each $\mathbf v$ first cover the price interval, using a
common neighbourhood of $\mathbf v$, then take finitely
many such neighbourhoods of vectors. We can decrease $c$ to
some $d>c/2$ in the expression and subtract $H_0\eta$ for
some $\eta>0$, retaining a bound $b>I(q)$ with $b<2 I(q)$.
Here $H_0=I'(q)\ge H_u$.

Apply Lemma~\ref{lem:allocate} on each neighbourhood of
vectors, using at each price
\[
 F_u(y,z)=f_u(y,z)+a g(y,z)-
                   \cL_u[f_u(y,\cdot)+a g(y,\cdot)].
\]
The hypotheses follow from the definition of the norm,
\eqref{eq:pnt}, \eqref{eq:Hopt}, and nonnegativity of the
unperturbed penalty outside $J$. The chosen interval of
prices contains $[0,b/(2d)]$. Transferring the majorants by
\eqref{eq:laurent} proves \eqref{eq:jointbad}.

To finish the proof of Theorem~\ref{thm:phasefamily}, apply
Lemma~\ref{lem:cover} with slightly relaxed thresholds.
Indeed on moving the ordinate by at most $X^{-1}$,
$\mathbf T$ and $Z_J$ change by $o(1)$ by uniform continuity,
\eqref{eq:pnt} and the bound $O_J(R)$ on the angular speeds.
Use \eqref{eq:jointbad} first with $\delta/2$. In the diagonal
choice of Section~\ref{sec:centre} we may include these
estimates for each successive band. By \eqref{eq:phaseforced},
$\sigma\Re Z_J$ at the retained centres exceeds $q-\eta/2$
eventually. By \eqref{eq:allcount} the remaining exceptional
proportion for the vector tends to zero, proving
\eqref{eq:phasefamily}.

\subsection{Sharpness for majorants}

Take any $u\in\cU_c(q)$ and any neighbourhood $O$ of
$\mathbf m_u$. Impose both conditions
\[
                  \sigma\Re Z_J\ge q,\qquad \mathbf T\in O .
\]
Let $M^*$ be the least mean, interpreted as an infimum,
for a majorant by \eqref{eq:squares} or \eqref{eq:split}
with degree bound $cN$. Then
\begin{equation}\label{eq:profilesharp}
 \lim_{J\uparrow(0,\infty)}\liminf_{X\to\infty}
               \frac{-\log M^*}N
 =\lim_{J\uparrow(0,\infty)}\limsup_{X\to\infty}
               \frac{-\log M^*}N=I(q).
\end{equation}
Indeed a majorant for the first event alone gives at least
this exponent by Theorem~\ref{thm:optimal} and \eqref{eq:strict}.

For the converse take $\tau>q$ sufficiently close to $q$
and then $J$ sufficiently wide. Use the proof of the converse
in Theorem~\ref{thm:optimal} at this $u$, rotating by $\sigma$.
With $h$ maximizing \eqref{eq:bandcost} at $\tau$, the
probabilities used there are precisely
$\mu_u[h\omega(p/B)\sigma\Re z]$. Under their product
$\mathbf T$ concentrates at the vector of integrals in
\eqref{eq:profilemean} with $H_u$ replaced by $h$.
These integrals lie in the interior of $O$ for the choices
just made. In fact as the band expands $h\to R_s(u)I'(\tau)$
by convergence of the transforms and uniqueness in
\eqref{eq:Hopt}. Now use \eqref{eq:profilederiv} and
continuity in $\tau$. Thus the extra restriction on the
configurations does not change the proof. At $u=0$ simply
use the same change of probability from Haar measure and
the bound by the probability of the event. We get an upper
bound on the exponent, after expanding $J$, of
$2uc+R_s(u)I(\tau)$. Let $\tau\downarrow q$.

At equality in the length condition, the positive prices
therefore give a genuine obstruction to a stronger selection
argument using only these majorants. For example take
$g(y,z)=h(y)(1-\sigma\Re z)$ with $h$ nonnegative, continuous,
nonzero and supported in a sufficiently small closed interval
in $(0,\infty)$ near zero. All the positive prices in
$\cU_c(q)$ give $m_u(g)=0$, while $m_0(g)>0$. This does not
show that the extra distributions are attained at actual
points of the Dirichlet polynomial.

\section{A spacing lemma for holomorphic functions}\label{sec:clock}

A limit for the logarithm in $L^1$ determines the number of
zeros in fixed boxes. The boxes needed for spacing shrink to
points. The following lemma bridges these scales without a rate
of convergence for the logarithm.

\begin{thm}\label{thm:clock}
Let $m$ tend to infinity through positive real values, and let
$H_m$ be holomorphic on a fixed open rectangle containing a closed
rectangle $\cR=[-a,a]+\ii[b_1,b_2]$, $a>0$, $b_1<b_2$.
Suppose on the open rectangle
\begin{equation}\label{eq:clockhyp}
              m^{-1}\log|H_m(z)|\longrightarrow\Re z
                            \quad\text{in }L^1_{\rm loc}.
\end{equation}
There are $m(b_2-b_1)/(2\pi)+o(m)$ solutions of $H_m=1$
in $\cR$, with multiplicity. Fix $j,\eps$ as in
Theorem~\ref{thm:spacing}. Except for $o(m)$ of these solutions
$z_0$, the solutions in the open rectangle, in coordinates
$m(z-z_0)$, agree with the lattice to precision $(j,\eps)$.
\end{thm}

For example, if $H_m$ were zero-free in a fixed neighbourhood
and \eqref{eq:clockhyp} held there, harmonic estimates would
give $H_m'/(m H_m)\to1$ near $\cR$. In general $H_m$ can
have $o(m)$ zeros there, even close to the required solutions.
We first construct a curve consisting mostly of points where
$|H_m|=1$ and where these zeros have a small effect on the
logarithmic derivative.

\subsection{The Cauchy transform on a varying graph}

For a finite positive measure $\nu$ in the plane put
\[
 M\nu(z)=\sup_{r>0}\frac{\nu(D(z,r))}{r},\qquad
 T_*\nu(z)=\sup_{r>0}
     \left|\int_{|z-w|>r}\frac{\dd\nu(w)}{z-w}\right|,
\]
where $D(z,r)$ is an open disk. For a graph
$\beta(y)=x(y)+\ii y$ on an interval with $\Lip(x)\le1$,
we use
\begin{equation}\label{eq:graph}
 \left|\{y:(M\nu+T_*\nu)(\beta(y))>\lambda\}\right|
                              \ll \|\nu\|/\lambda,\qquad \lambda>0.
\end{equation}
The constant is independent of the graph and $\|\nu\|$ is
the total mass. For $M$ project the measure onto the imaginary
axis and use the weak maximal inequality on the line. For
$T_*$ extend the graph to the full line with the same bound
on its slope. By the theorem of Coifman, McIntosh and Meyer
\cite{CMM}, in the formulation of \cite[(1)--(2)]{Verdera},
the Cauchy integral on this graph is bounded on $L^2$ of arc
length with uniform norm. Rotating the graph and replacing
the complex line element by arc length only costs factors of
modulus one. Restrict the receiving measure to the given
interval and divide it by $2\sqrt2$, so the mass in a disk
of radius $r$ is at most $r$. The $L^2$ bound persists by
extension by zero and restriction. Divide $1/(z-w)$ by an absolute
constant to normalize both the size and first difference
bounds of a one-dimensional Calder\'on--Zygmund kernel.
Indeed changing $z$ by $h$ with $2|h|\le|z-w|$ changes the
kernel before division by at most $2|h|/|z-w|^2$, and
likewise in $w$. Theorem~3 of \cite{NTV} now gives
\eqref{eq:graph}, since arc length dominates $\dd y$.
It is important here that the theorem allows the input measure
$\nu$ to live anywhere in the plane.

\subsection{Finding the curve}

\begin{proof}[Proof of Theorem~\ref{thm:clock}]
The mean inequality and \eqref{eq:clockhyp} give locally uniform
upper bounds on the normalized logarithms. As in
Proposition~\ref{prop:curve}, by extracting subsequences with
almost everywhere convergence and using Lemma~\ref{lem:logs},
\[
            m^{-1}\log|H_m-1|\longrightarrow(\Re z)_+
                         \quad\text{in }L^1_{\rm loc}.
\]
The Laplacian gives the asserted total count because the
boundary of $\cR$ has zero limiting mass.

In a slightly larger closed rectangle inside the domain take
$\nu$ to be $1/m$ times the counting measure of the zeros of
$H_m$, with multiplicities. By \eqref{eq:clockhyp},
$\|\nu\|=o(1)$. In its interior write
\[
 \frac1m\log|H_m(z)|=\Re z+b(z)+p(z),\qquad
 p(z)=\int\log|z-w|\,\dd\nu(w).
\]
The potential goes to zero in $L^1$ by local integrability of
the logarithm, uniformly under bounded translations. Thus the
harmonic function $b$ tends to zero with its first derivatives
near $\cR$. Take $\lambda\to0$ slowly enough that
$\|\nu\|/\lambda\to0$ and let
\[
       E=\{z\in\cR:M\nu(z)+T_*\nu(z)\le\lambda\}.
\]
This set is nonempty by \eqref{eq:graph} on the imaginary axis.

On $E$ we have
\begin{equation}\label{eq:goodpotential}
 \sup_E |p|\ll\|\nu\|+\lambda,\qquad \Lip(p|_E)\ll\lambda.
\end{equation}
For the first bound integrate $\nu(D(z,r))\,\dd r/r$ from
0 to 1 to control the negative part. For the second let
$z,z'\in E$ have distance $d>0$. In $|z-w|\le4d$ subtract
$\log d$ from both logarithms. The positive parts are bounded
by $\log5$ and the integrated negative parts are bounded by
$\int_0^d\lambda r\,\dd r/r$. Outside this disk expand the
difference to first order. The linear term costs at most
$d T_*\nu(z)$ after integration. For the rest we have
\[
          d^2\int_{|z-w|>4d}|z-w|^{-2}\,\dd\nu(w)
                        \ll\lambda d
\]
by dyadic summation. Using the absolute value inside the
integral in the linear term would cost a logarithm in the
number of scales.

Extend $p|_E$ to $\cR$ with Lipschitz constant $K=\Lip(p|_E)$
by taking the infimum over $z'\in E$ of $p(z')+K|z-z'|$.
Clip this extension to the range $[\inf_E p,\sup_E p]$
and call it $\wt p$. For each $y\in[b_1,b_2]$ solve
\[
         x(y)=-b(x(y)+\ii y)-\wt p(x(y)+\ii y).
\]
The right side gives a contraction of $[-a,a]$ for large $m$,
by \eqref{eq:goodpotential}. The solution has sup norm and
Lipschitz constant $o(1)$, the latter by comparing the two
fixed point equations at different ordinates. We can now
apply \eqref{eq:graph} to this particular graph. For all but
a set of ordinates of length $o(1)$,
\begin{equation}\label{eq:unitcur}
       z_y=x(y)+\ii y\in E,\qquad |H_m(z_y)|=1.
\end{equation}

\subsection*{Counting on the scale of the spacing}

Fix $K_1>0$. For such a good $y$ every atom of $\nu$ is at
distance at least $1/(m\lambda)$ from $z_y$, since its mass
is at least $1/m$. The Cauchy integral of $\nu$ at $z_y$ is
bounded in modulus by $\lambda$ by letting the truncation radius
decrease to zero. For $|z-z_y|\le K_1/m$ the change in this
integral is at most
\[
  \frac{2K_1}m\int_{|z_y-w|\ge1/(m\lambda)}
         \frac{\dd\nu(w)}{|z_y-w|^2}\ll K_1\lambda^2
\]
by the same dyadic estimate. Applying $\partial_x-\ii\partial_y$
to the decomposition of the normalized logarithm of the
modulus therefore gives
$H_m'/(m H_m)=1+o(1)$ uniformly on these disks. Integration
shows
\begin{equation}\label{eq:micro}
       H_m(z_y+v/m)=H_m(z_y)\exp(v+o(1)),\qquad |v|\le K_1 .
\end{equation}
The phase in \eqref{eq:unitcur} is unrestricted. Taking a
convergent subsequence of any sequence of phases and applying
Rouch\'e's theorem to \eqref{eq:micro} gives simple roots
within $o(1)$ in $v$ of the corresponding translate of
$2\pi\ii\Z$, with no others on smaller disks away from their
boundaries. In particular each such root with a margin of
$(2j+2)\pi$ inside the disk of radius $K_1$ has the required
property when recentered there. The subsequence argument
makes this assertion uniform in the good ordinates.

Partition $[b_1,b_2]$ into intervals of length $2K_0/m$ up
to a remainder, with $K_0>2$ fixed. All but $o(m)$ full
intervals have a good ordinate in the middle subinterval of
length $1/m$. At each such ordinate use
$K_1=K_0+(2j+4)\pi$ and take the predicted roots whose
ordinates lie at least $1/m$ inside the interval. There are
at least $K_0/\pi-O(1)$, and the actual roots provided by
\eqref{eq:micro} lie in $\cR$ and are distinct between intervals.
This accounts for at least
\[
     \frac{m(b_2-b_1)}{2\pi}-O(m/K_0)-o(m)
\]
solutions with the spacing property. Compare with the total
count and let $K_0$ increase to infinity.
\end{proof}

\section{Spacing on the three types of arc}\label{sec:neighbours}

We finish the proof of Theorems~\ref{thm:spacing} and
\ref{thm:allspacing}. Use the deterministic sequences of
Section~\ref{sec:centre}, extracting a limit $z_*$ there as
necessary. On a regular arc we seek a holomorphic function
whose value 1 marks exactly the $w$-points, and a local
coordinate $\psi$ in which \eqref{eq:clockhyp} holds with
$m=V$. The derivative $\psi'$ will be the factor $A$.

For $x<1$ take a small neighbourhood of an arc away from the
corners, the triple equalities and the contacts with the level
$x$. For arcs involving the level, we exclude only contacts
with the third function. The choices are
\begin{equation}\label{eq:chart}
\begin{array}{@{}lll@{}}
\toprule
  \text{active pair}&H_V&\psi(\xi)\\
\midrule
  h_q,\ u_\gamma&G/(Q-w)&1+\log q-\xi-a_\gamma(\xi)\\
  u_\gamma,\ x&F/w&a_\gamma(\xi)-x\\
  h_q,\ x&F/w&1+\log q-\xi-x\\
\bottomrule
\end{array}
\end{equation}
In the first row $u_\gamma>x$ throughout a smaller neighbourhood
and $\Re\xi>\log q$. By \eqref{eq:localproduct}, $Q-w$ has
no zeros there for large $X$. Equation~\eqref{eq:Glim} gives
\[
          V^{-1}\log|H_V|\longrightarrow\Re\psi
                       \quad\text{in }L^1_{\rm loc}.
\]
In the other two rows $w\ne0$ for large $X$ and the same
conclusion follows from \eqref{eq:Flim}. In each case
$H_V-1$ and $F-w$ have the same zeros with the same multiplicities.
For $x\ge1$ take $H_V=F/w$ and $\psi=-\xi$. The conclusion
for the logarithm follows from Section~\ref{sec:centre} in
a neighbourhood of every point on the axis except possibly
one per period when $x=1$.

The coordinate $\psi$ maps the arc locally to the imaginary
axis and has nonzero derivative $A$ there. In a sufficiently
small chart, apply Theorem~\ref{thm:clock} to
$H_V\circ\psi^{-1}$ on a closed rectangle with a fixed margin
inside the image. The change of variables preserves local
$L^1$ convergence. For $\xi'$ over this rectangle and
$|\xi''-\xi'|\ll 1/V$ we have
\[
 V(\psi(\xi'')-\psi(\xi'))=
         L A(\xi')(\rho''-\rho')+O(1/V).
\]
Conversely a bounded value in either system of local coordinates
implies $|\xi''-\xi'|=O(1/V)$ inside the chart. All points with
bounded linear coordinate are inside the chart for large $X$.
Use a smaller tolerance and one more neighbour on each side
in Theorem~\ref{thm:clock} to absorb the error, also at the
outer boundary of the disk in the definition of agreement.

On a compact set there are only finitely many excluded points
of the support. Cover them by small closed disks of arbitrarily
small total limiting mass, with the points in their interiors.
The remaining compact part of the support is covered by the
interiors of finitely many of the rectangles just used, pulled
back to the $\xi$-plane. By \eqref{eq:allcloud} the part outside
this cover and the open disks has $o(V)$ points. The disks cost
an arbitrarily small proportion on division by $V$, by the
upper bound for compact sets under vague convergence. This also
handles a compact set meeting a corner in Theorem~\ref{thm:spacing}.
The resulting assertion holds on every extracted sequence.
Since the limits do not depend on $z_*$, the convergence in
probability follows for the original centres.

\section{The density at a specified value}\label{sec:local}

We now return to independent uniform phases. An upper bound
on a rare event for the value at $s$ can be obtained directly
from moments. The lower bound presents a different question.
A zero somewhere in a small neighbourhood of $s$ need not give
positive density of the value zero at $s$ itself. We move
phases in a way that turns the existence of a zero into an
exact hit at the fixed argument.

\subsection{The local law}

Write
\begin{equation}\label{eq:random}
    S_X(z)=\sum_{n\le X} d_\alpha(n) f(n)n^{-z},\qquad
    Q_X(z)=\prod_{p\le X}(1-f(p)p^{-z})^{-\alpha}.
\end{equation}
Let $g_X(w)$ be the continuous density of $S_X(s)$ with respect
to plane Lebesgue measure, shown below to exist for large $X$.

\begin{thm}\label{thm:local}
For every fixed $A>0$, $g_X$ is positive on $|w|\le e^{AV}$
for all sufficiently large $X$ and
\begin{equation}\label{eq:local}
   \sup_{|w|\le e^{AV}}
   \left|\frac1N\log g_X(w)+I\left(H\left(\frac{\log|w|}V\right)\right)
   \right|\longrightarrow0 .
\end{equation}
In particular $-\log g_X(0)\sim I(\kappa)N$. Uniformly for
$0<r\le1$,
\begin{equation}\label{eq:disks}
 \PP(|S_X(s)|\le r)=
 \pi r^2\exp\left\{-N I\left(\min\left(\kappa,
                           \frac{|\log r|}V\right)\right)+o(N)\right\}.
\end{equation}
For all sufficiently large $X$ and $a>0$,
$\EE|S_X(s)|^{-a}<\infty$ if and only if $a<2$.
\end{thm}

The factor $r^2$ is retained in \eqref{eq:disks} even at
radii much smaller than $e^{-N}$. To deduce this formula
integrate \eqref{eq:local}, using just $r/2\le|w|\le r$
for the lower bound. The change in the argument of $I$ there
is $O(1/V)$. The assertion on moments follows by integration
near zero.

\subsection{Bounds on the sum and on its remainder}

In the next two lemmas we allow the omission of any bounded
number of primes in $(X/2,X]$. Omit their factors in $Q_X$
and all terms divisible by them in $S_X$. Denote these
modified functions by $Q^0$ and $S^0$.

\begin{lem}\label{lem:tail}
For $k=h B^s$, $h>0$, at the point $s$,
\begin{align}
 \frac1N\log\EE|Q^0|^{-k}
              &\le\Lambda(h)+o(1),\label{eq:negmom}\\
 \frac1N\log\EE|S^0|^k
              &\le h\lambda+\Lambda(he^{-\lambda})+o(1)
                         &&(\lambda>0),\label{eq:summom}\\
 \frac1N\log\EE|(Q^0-S^0)^{(j)}|^k
              &\le h\lambda+\Lambda(he^{-\lambda})+o(1)
                         &&(\lambda<0)\label{eq:remmom}
\end{align}
for any fixed integer $j\ge0$, uniformly for $h,\lambda$
in compact subsets of the indicated ranges.
\end{lem}

\begin{proof}
Use \eqref{eq:productmgf} at $u=0$ for the first bound,
and at $u=\lambda$ with Lemma~\ref{lem:kernel} and Minkowski
for the others. The kernel norm costs $O(k\log L)=o(N)$ in
the logarithm of a moment. For derivatives take the Cauchy
integral on $|z-s|=1/L$ first, using the same displacement
$\lambda/R$ from each $z$. The change in $u$ is $O(1/V)$
and the extra factor $j!L^j$ again costs $o(N)$. This proof
also bounds the moments of the positive majorants obtained by
integrating absolute values in the Cauchy and kernel integrals.
\end{proof}

\begin{lem}\label{lem:tiny}
For any fixed $c_0>0$, under \eqref{eq:target},
\begin{equation}\label{eq:tiny}
 \frac1N\log\PP\big(|S^0(s)-w|<c_0 X^{-s}\big)
                      \longrightarrow-I(H(x)).
\end{equation}
\end{lem}

\begin{proof}[Upper bound]
For $x>0$ the event requires $|S^0|\ge\exp((x+o(1))V)$.
For $0<\lambda<x$ apply \eqref{eq:summom} and optimize in
$h>0$. The cost in units of $N$ is at least
$I((x-\lambda)e^\lambda)+o(1)$. The supremum in $\lambda$
gives $I(H(x))$. If $x=0$ the upper bound is immediate.

For $x<0$, put $q=H(x)$. The event implies, for every small
fixed $\eta>0$ and large $X$, that either
\[
     |Q^0|\le e^{(-q+\eta)V}
       \qquad\text{or}\qquad
     |Q^0-S^0|\ge e^{-\kappa V}.
\]
Indeed $x\le-q$, $q\le\kappa$ and $L/V\to\infty$.
By \eqref{eq:negmom} the first costs at least $I(q-\eta)+o(1)$.
For the second use \eqref{eq:remmom} with
$\lambda=\log\kappa=-1-\kappa$. Optimizing gives
$I((-\kappa-\lambda)e^\lambda)=I(\kappa)$.
Let $\eta\downarrow0$.
\end{proof}

\subsection{Forcing a change in winding number}

\begin{proof}[Lower bound in Lemma~\ref{lem:tiny}]
Fix $\tau>H(x)$ and choose a sufficiently wide band $J$.
There is a unique $h>0$ with $\Lambda'_J(h)=\tau$.
Indeed the derivative increases strictly from zero to
$\int_J\alpha y^{-s}\,\dd y$, which can be made arbitrarily
large. This follows from the positive variance of the tilted
real part of a uniform phase and its convergence to 1 as the
tilt tends to infinity. Change the law on the band by
\[
 \frac{\dd\PP_h}{\dd\PP}=
      \frac{\exp(-Nh\Re Z_J(f))}{\EE\exp(-Nh\Re Z_J(f))}.
\]
The phases remain independent. By \eqref{eq:bandmgf} and its
first two derivatives, in $\PP_h$-probability
\begin{equation}\label{eq:tilttiny}
 Z_J(f)\to-\tau,\qquad
 \frac1N\log\frac{\dd\PP_h}{\dd\PP}\to K_J=h\tau-\Lambda_J(h).
\end{equation}
As the band expands, $h\to I'(\tau)$ and $K_J\to I(\tau)$
by convergence of the transforms and their derivatives.

Multiply every phase on the band by the same complex number
$z$. Denote the resulting section at $s$ by $F_0(z)$.
It is a polynomial since each term receives a power of $z$
equal to its number of prime factors from the band, counted
with multiplicity. We claim that with $\PP_h$-probability
tending to one, $F_0(z)-w$ has a zero in $|z|<1$.

To prove the claim put $z=e^{-\xi}$ and use
Proposition~\ref{prop:curve} with $\gamma=-\tau$,
$F(\xi)=F_0(e^{-\xi})$ and $Q(\xi)$ the correspondingly
modified $Q^0(s)$. For $X$ large these functions are
holomorphic on a neighbourhood of any given compact set of
$\xi$. Indeed on each such set and for bounded $\lambda$,
$|e^{-\xi}|p^{-s-\lambda/R}<1$ uniformly on the band for
large $X$. Thus the Dirichlet series of the finite product
converges absolutely at $s$ and on the displaced lines
used below. The normalized
logarithm of $|Q|$ converges locally uniformly in probability
to $u_{-\tau}$ by \eqref{eq:tilttiny}. The logarithm outside
the band is bounded in probability by square summability of
the linear terms and absolute summability of the others.

For fixed $\lambda\in\R$ the same modified product evaluated
at $s+\lambda/R+\ii t$ satisfies
\[
      \EE_h |Q^0(s+\lambda/R+\ii t\,;\,e^{-\xi})|
                \le \exp\{(\tau e^{-\Re\xi-\lambda}+o(1))V\}
\]
uniformly in $t$, locally uniformly in $\xi$. Here the last
argument denotes the multiplier. Expand the mean modulus of
each factor to first order. The errors in the logarithm sum
to $O(1)$ by square summability. The linear contributions
outside the band vanish, and on the band
$\EE_h f(p)$ is real and negative. Thus their sum is at most
\[
            \alpha e^{-\Re\xi}
                 \sum_{p/B\in J}p^{-s-\lambda/R}|\EE_h f(p)|
         =(\tau e^{-\Re\xi-\lambda}+o(1))V .
\]
Use Lemma~\ref{lem:kernel} with
$\lambda=\log\tau-\Re\xi$ off the separating line.
The resulting bounds on the mean moduli have exponent
$V(h_\tau(\xi)+o(1))$ for $F$ to the left and $Q-F$ to the
right. Cauchy's formula in $\xi$ after removing this affine
exponent, as after \eqref{eq:lineG}, and Markov's inequality
give \eqref{eq:Fhyp} and \eqref{eq:Ghyp} in probability.
The fixed choices $\lambda=\pm1$ give upper bounds across
the line. By extraction on an increasing sequence of compact
sets, Corollary~\ref{cor:exists} gives the claim, since its
disk lies in $\Re\xi>0$.

For each prime in the band take an additional independent
angle $\theta_p$ uniform on $[-\pi,\pi]$. For $0\le v\le1$ let
$F_v(z)$ be the polynomial obtained by replacing $f(p)$ in
the band by $f(p)e^{\ii v\theta_p}$ before introducing $z$.
At $v=1$ all phases are uniform and independent. In this law
\begin{equation}\label{eq:constterm}
       \max_{|z|\le1}|F_1(z)-F_1(0)|\longrightarrow0
                                  \quad\text{in probability}.
\end{equation}
Indeed for $F_1(z)=\sum A_j z^j$, orthogonality gives
$\sum_{j\ge1}4^j\EE_h|A_j|^2\ll\sum_{p/B\in J}p^{-2s}=o(1)$,
where the expectation includes the auxiliary angles. Extend
the squared coefficients to the Euler product with the weight
$4$ per prime factor in the band and keep only terms with
at least one such factor. Cauchy--Schwarz proves
\eqref{eq:constterm}.

The constant term converges in law to
$\sum_{n\ge1}d_\alpha(n) f(n)n^{-s}$ with uniform phases.
One can couple using a single family of phases and obtain
$L^2$ convergence by square summability, since every fixed
integer is eventually retained. The limit is nonconstant,
as the coefficient at 2 is nonzero. It gives positive mass
to two disks with disjoint closures. Thus $|F_1(0)-w|$ exceeds
a fixed positive constant with probability bounded below,
uniformly in $w$. Consequently the following events occur
together with probability bounded below, for any $\eta>0$.
The polynomial $F_1-w$ has no zeros in the closed disk,
$F_0-w$ has a zero in the open disk, and the likelihood ratio
in \eqref{eq:tilttiny} is at most $\exp((K_J+\eta)N)$.

On that event there exist $v,t$ with $F_v(e^{\ii t})=w$.
Otherwise the winding number on the unit circle would be
constant along the path, contradicting the argument principle.
The derivatives in $v,t$ are bounded by $X^{O(1)}$ by the
absolute sum, since the number of prime factors in each term
is $O(L)$. The proportion of
$[0,1]\times[0,2\pi]$ where
$|F_v(e^{\ii t})-w|<c_0 X^{-s}$ is therefore at least
$e^{-O(L)}$, including for solutions at an endpoint.

Change back to the uniform law of the initial phases, keeping
the auxiliary angles. For each fixed $v,t$ the transformation
of these phases preserves their uniform law, even conditionally
on the auxiliary angles. Integrating the last proportion and
using Fubini gives
\[
    \PP(|S^0(s)-w|<c_0 X^{-s})
          \gg \exp\{-(K_J+\eta)N-O(L)\}.
\]
Now expand the band after taking the limit inferior in $X$,
let $\eta\downarrow0$ and take $\tau\downarrow H(x)$.
\end{proof}

\subsection{A fixed number of primes for smoothing}

A prime $X/2<p\le X$ occurs only in the term with $n=p$.
This isolation is also used for the Jessen function in
\cite[Theorem~2.2]{Dubon}. Here we use several groups of
such primes to obtain a joint density for the value and
derivatives. For a function $Z$ write
\[
     \cJ_r Z=(Z,Z',\ldots,Z^{(r)})(s),\qquad
     \cJ_r^L Z=((\partial_s+L)^j Z(s))_{0\le j\le r},
\]
where $L$ is held constant. The second vector is obtained from
the first by a triangular map of determinant one.

\begin{lem}\label{lem:smoothing}
Fix $r\ge0$ and put $a_X=\alpha X^{-s}$. One can choose a set
$\cP$ of a bounded number of primes in $(X/2,X]$ such that
the contributions of these primes to each of
\[
           a_X^{-1}\cJ_r^L S_X,\qquad
           a_X^{-1}\cJ_r^L\Log Q_X
\]
have continuous, uniformly bounded densities supported in a
fixed ball in $\C^{r+1}$, for large $X$. The densities are
uniformly bounded below by a positive constant in a smaller
ball about zero. For $S_X$ the conclusions hold locally
uniformly for real $s$, and the densities are continuous
also in $s$.
\end{lem}

\begin{proof}
Take $r+1$ distinct numbers $t_i\in(1/2,1)$ and for each take
$6(r+1)$ distinct primes with $p/X\to t_i$, using the prime
number theorem. The groups are disjoint. Each such prime in
the sum occurs only as $n=p$. Its normalized contribution is
\[
        f(p)(X/p)^s\big((\log(X/p))^j\big)_{j=0}^r .
\]
In the logarithm of the product this is perturbed by
$O_r(X^{-s}(1+L)^r)$ in $C^2$ as a function of the angle,
by summing the higher harmonics. The vectors multiplying the
phases tend groupwise to a basis of $\C^{r+1}$ by the
Vandermonde determinant. The support bound follows immediately.

For every real Fourier variable $\xi\in\R^{2(r+1)}$ there
is a group in which each unperturbed scalar product with
$\xi$ is a sinusoid of amplitude at least $c|\xi|$. Indeed
a real linear functional is the real part of a complex linear
form, and the limiting basis has bounded inverse. For that
group each characteristic function is
$O((1+|\xi|)^{-1/2})$, also after the perturbation. To see
this for $|\xi|\ge1$, divide the phase by $|\xi|$ and split
the circle into a bounded number of arcs where either its
first derivative is bounded away from zero, or its second
derivative is. These bounds persist under the $C^2$ perturbation.
In the first case integrate by parts. In the second remove the
interval where the first derivative is at most $|\xi|^{-1/2}$
in modulus, of length $O(|\xi|^{-1/2})$, and integrate by
parts on each remaining interval using monotonicity of the
derivative. The other groups have characteristic functions
bounded by one. The product is
$O((1+|\xi|)^{-3(r+1)})$, integrable in the required dimension.

Fourier inversion gives the assertions on continuity and
upper bounds, and uniform convergence to the limiting density.
In the limit each coordinate in the indicated basis is a sum
of $6(r+1)$ independent uniform phases. Three phases have
a density bounded below near zero. With the third angle fixed,
the first two can complete an equilateral triangle, and the
Jacobian in their angles is nonzero there. Rotation and the
inverse function theorem give a uniform lower bound on a disk.
Convolution in triples and the invertible change of basis
give the lower bound in the limit and hence for large $X$.
For the sum, all arguments on a compact interval of real $s$
use uniform bounds, with continuity by dominated inversion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Use Lemma~\ref{lem:smoothing} at $r=0$ and condition on all
the other phases. The selected phases contribute independently
of $S^0$. Their scaled density gives
\[
 c a_X^{-2}\PP(|S^0(s)-w|<c a_X)
     \le g_X(w)\le C a_X^{-2}\PP(|S^0(s)-w|<C a_X)
\]
for fixed $c,C>0$. This proves \eqref{eq:local} by
Lemma~\ref{lem:tiny}, since $L=o(N)$. Indeed every sequence
in the indicated range has a subsequence on which
\eqref{eq:target} holds, and $I\circ H$ is continuous even
at $-\infty$ under the convention made there. The remaining
assertions were deduced above.
\end{proof}

\section{A density for the real parts}\label{sec:vertical}

There is a second local law in which one weights by the
squared derivative. This weight is essential for returning to
the Dirichlet polynomial without random coefficients.

Write $p_{X,r}(u,v)$ for the joint density of $\cJ_r S_X$,
with $u\in\C$ the value and $v\in\C^r$ the successive derivatives.
For sufficiently large $X$ it is continuous, including in
$s\in\R$, by Lemma~\ref{lem:smoothing}, conditioning on the
remaining phases. Its support for fixed $X$ is bounded locally
uniformly in $s$. Set
\begin{equation}\label{eq:rice}
         D_X(s,w)=\int_{\C}|v|^2 p_{X,1}(w,v)\,\dd^2v .
\end{equation}

\begin{thm}\label{thm:vertical}
For fixed sufficiently large $X$, $w\in\C$ and any bounded
interval $J_0$ of real abscissae, with either endpoint convention,
\begin{equation}\label{eq:vert}
 \lim_{Y\to\infty}\frac1Y
 \#\{\rho:P_X(\rho)=w,\ \Re\rho\in J_0,\ U<\Im\rho\le U+Y\}
                =\int_{J_0}D_X(s,w)\,\dd s
\end{equation}
uniformly in $U$. At fixed $1/2<s<1$ and $A>0$,
\begin{equation}\label{eq:vertld}
 \sup_{|w|\le e^{AV}}
 \left|\frac1N\log D_X(s,w)
       +I\left(H\left(\frac{\log|w|}V\right)\right)\right|
                       \longrightarrow0.
\end{equation}
\end{thm}

\begin{proof}
First keep $X$ fixed. On each compact subset of the plane
the number of solutions of $S_X(z)=u$ is bounded uniformly in
the phases and in $u$. Indeed only a bounded range of $u$ is
relevant. A sequence violating the bound would have a subsequence
converging to a nonconstant polynomial in the exponentials,
as the coefficient at 2 stays nonzero. Apply Rouch\'e's theorem
on a circle enclosing the compact set and avoiding zeros of the
limit minus the limiting value. The same reasoning on individual
disks about the zeros gives continuity in the phases of the
integral of a compactly supported continuous test against the
counting measure of the solutions.

For $h=S_X-w$ the measures with densities
\[
  \frac{\delta^2 |h'|^2}{\pi(|h|^2+\delta^2)^2}
                =\frac1{4\pi}\Delta\log(|h|^2+\delta^2)
\]
tend to the zero counting measure as $\delta\downarrow0$.
This follows by local integrability of $\log|h|$ and the
Laplacian identity. Their masses on compact sets are bounded
uniformly in the phases by the change of variables under $h$
with multiplicity, the preceding count and the unit integral
of the planar kernel. We can therefore average the limit.
The law is invariant under imaginary translation. Integrating
against the joint density first and using the approximate
identity in the value coordinate shows that the expected
counting measure has area density $D_X(s,w)$ at $s+\ii t$.

For \eqref{eq:vert}, take a continuous test of compact support
in the real coordinate times a continuous nonnegative test of
compact support and integral one in the imaginary coordinate.
Average the resulting count for $P_X(\cdot+\ii t)$ over
$U<t\le U+Y$. By continuity in the phases the limit is the
torus expectation, uniformly in $U$. Indeed this holds first
for characters since the $\log p$ are rationally independent,
and then by uniform approximation. The imaginary test gives
weight one after integration at every ordinate except within
bounded distance of the two endpoints, where the count is
$O_X(1)$ by the compact bound for translates. Approximation
in the real coordinate now proves \eqref{eq:vert}, since
$D_X$ is continuous.

For \eqref{eq:vertld} use the selected primes of
Lemma~\ref{lem:smoothing} for $r=1$ and call their normalized
density $k(u,y)$. Write $T=S^0(s)$ and $T'=(S^0)'(s)$ for
the remaining sum and derivative. Conditionally on the other
phases the contribution to \eqref{eq:rice} is
\[
 a_X^{-2}\int_{\C}
     |T'-L(w-T)+a_X y|^2 k((w-T)/a_X,y)\,\dd^2 y.
\]
The upper bound follows from $|T'|\le X^{O(1)}$ and bounded
support of $k$. For the lower bound, if $|w-T|<c a_X$, the
density in this integral is bounded below on $|y|<c$ for
some $c>0$. The integral there of $|b+a_X y|^2$ is bounded
below by a constant times $a_X^2$ for every $b\in\C$, by
symmetry. Consequently
\[
 c'\PP(|T-w|<c a_X)\le D_X(s,w)
            \le X^C\PP(|T-w|<C a_X).
\]
Apply Lemma~\ref{lem:tiny} as in Theorem~\ref{thm:local}.
\end{proof}

Thus the logarithmic costs for $g_X$ and $D_X$ agree.
Equation~\eqref{eq:vert} takes the limit in $Y$ first.
The proof of Theorem~\ref{thm:allcount} was needed to
obtain a simultaneous statement in $X$ and $Y$.

\section{Relative comparison with the infinite product}\label{sec:transport}

The agreement of logarithmic costs inside $-\kappa<x<1$
suggests a closer comparison. We will match the sum with the
infinite product at a prescribed value, including any fixed
number of derivatives. A small error in the sum as a random
variable would be insufficient here. The density itself can
be much smaller than the error in the sum.

\subsection{Statements and the infinite product}

For $\Re z>1/2$ define
\begin{equation}\label{eq:inf}
 \Log Q_\infty(z)=
     \alpha\sum_p\sum_{k\ge1}\frac{f(p)^k}{k p^{kz}},
             \qquad Q_\infty(z)=\exp(\Log Q_\infty(z)).
\end{equation}
The terms with $k\ge2$ converge absolutely locally uniformly.
For the first harmonics, on any disk compactly contained in
the half-plane the sum of the expected squared area norms
of the independent terms is finite. Hence their sums converge
almost surely in the area $L^2$ norm. For instance apply the
$L^2$ martingale maximal inequality to the norms of tails
starting along a subsequence with summable tail variances.
The mean inequality gives local uniform convergence in the
interior. Taking a countable cover proves almost sure
holomorphy, and $Q_\infty$ has no zeros.

Use $p_{\infty,r},g_\infty,D_\infty$ as in
Section~\ref{sec:vertical} for this product. In this
section only nonzero values will be needed. For $r=0$ the joint density means
the density of the value alone.

\begin{thm}\label{thm:relative}
Let $J$ be a compact subset of $(-\kappa,1)$ and put
$x_X=(\log|w|)/V$. There is $c>0$ such that, uniformly in
$x_X\in J$ and the argument of $w$,
\begin{equation}\label{eq:relative}
 \frac{g_X(w)}{g_\infty(w)}=1+O(e^{-cV}),\qquad
 \frac{D_X(s,w)}{D_\infty(s,w)}=1+O(e^{-cV}).
\end{equation}
For fixed integers $r\ge1$ and $j\ge0$, allowing $c$ to
depend also on $r,j$,
\begin{multline}\label{eq:jets}
 \int_{\C^r}\big(1+\|v/w\|^j\big)
      |p_{X,r}(w,v)-p_{\infty,r}(w,v)|\,\dd^{2r}v\\
                       \ll e^{-cV}g_\infty(w).
\end{multline}
In particular the conditional laws of the derivatives given
the value $w$, defined using these densities, have total
variation distance $O(e^{-cV})$.
\end{thm}

Here and below the norm is Euclidean. Our proof moves a set
of angles so that the entire vector of derivatives, including
the value, is preserved while we interpolate between the two
functions. Three facts are needed. The error must be small in
two angle derivatives, the angles must move the vector in all
real directions, and both assertions must hold outside events
costing strictly more than the specified value.

\subsection{A uniform bound on the remainder}

Fix $r\ge1$. Use the primes of $\cP$ from
Lemma~\ref{lem:smoothing} at order $r$ for smoothing and the
disjoint band $\cB=\{p:B\le p\le2B\}$ for moving angles.
We will make all exceptional events independent of the phases
in $\cP$. For a small fixed $c_0>0$ we have
\begin{equation}\label{eq:gap}
          (1-c_0)e^{x-1}>|x|\qquad(x\in J)
\end{equation}
with a uniform positive margin, by \eqref{eq:kappa}
and $1+\log x<x$ for $0<x<1$.

Take $\lambda=x_X-1$ in the proof of \eqref{eq:remmom}.
Define $E$ by
\begin{multline}\label{eq:maj}
 E=C_r L^r e^{\lambda L'/R}
 \int_{-\pi}^{\pi}\int_\R
   |Q^0(s+e^{\ii\theta}/L+\lambda/R+\ii t)|\\
 \hfill{}\cdot |K_\lambda(t)|\,\dd t\,\frac{\dd\theta}{2\pi},
\end{multline}
omitting precisely the primes of $\cP$ in $Q^0$.
For $C_r$ sufficiently large this dominates each component in
modulus of $\cJ_r(Q_X-S_X)$, also after up to two derivatives
in individual angles of $\cB$. Indeed one first uses the full
product in the integral, whose omitted factors and their
inverses have bounded moduli. The first two angular derivatives
of its logarithm in the band are bounded uniformly on the
integration lines. The same estimates show that $E$ can grow
by at most a constant factor when the angles in $\cB$ change
by at most 1 in $\ell^1$.

The moment bound \eqref{eq:remmom} applies to $E$ itself.
At threshold $|w|e^{-c_0 V}$ the optimized argument of $I$
is
\[
            (x_X-c_0-\lambda)e^\lambda=(1-c_0)e^{x_X-1}.
\]
Hence by \eqref{eq:gap}, for some $\eta>0$ and large $X$,
\begin{equation}\label{eq:remainderprice}
       \PP(E>|w|e^{-c_0 V})
               \le\exp\{-(I(|x_X|)+2\eta)N\}.
\end{equation}
Uniformity follows from the compact range of the optimizing
positive moment parameters.

We also require, with $T=\Log Q_\infty-\Log Q_X$ and
$M=\Log Q_\infty$ with the primes of $\cP$ omitted,
\begin{equation}\label{eq:logbounds}
          \|\cJ_r T\|\le e^{-c_0 V},\qquad
          \|\cJ_r M\|\le B^2 .
\end{equation}
For every fixed $A_0>0$ the probability of failure is at most
$e^{-A_0N}$ for all sufficiently large $X$. The linear terms
have subgaussian tails by \eqref{eq:bessel} applied to real
projections. The sums of squares of their coefficients for
orders at most $r$ are $O(X^{1-2s}(1+L)^{2r})$ for $T$ and
$O(1)$ for $M$. The higher harmonics are bounded absolutely by
$O(X^{1-2s}(1+L)^r)$ and $O(1)$ respectively. These estimates
also give bounded moments of all fixed orders for $\|\cJ_r M\|$.

\subsection{Full rank from a band of prime phases}

Let $\theta$ be the vector of angles in $\cB$ and let
$\cJ_r^R$ have the same meaning as $\cJ_r^L$ with $L$
replaced by $R$. Consider the real Jacobian matrix
\[
          B^s\,\partial_\theta\cJ_r^R\Log Q_\infty.
\]
Its column at $p$ is
\begin{equation}\label{eq:column}
 \ii\alpha(B/p)^s f(p)\big((-\log(p/B))^j\big)_{j=0}^r
                      +O_r(B^{-s}(1+R)^r).
\end{equation}
The error comes from differentiating the higher harmonics.
For every $A_0>0$ its least singular value as a map onto
$\R^{2(r+1)}$ exceeds some $\delta>0$ outside an event of
probability at most $e^{-A_0 N}$, for large $X$.

To prove this, fix a unit real linear functional on
$\C^{r+1}$. Applied to the leading term of \eqref{eq:column}
it gives a sinusoid of amplitude
$\alpha(B/p)^s|P(-\log(p/B))|$, with $P$ a polynomial of
degree at most $r$ with coefficient vector of norm one.
There is a subinterval of $[1,2]$ of length bounded below
on which this amplitude is bounded below in the variable $p/B$.
The bounds are uniform by compactness of the sphere and
nonvanishing of the polynomial as a function. One may use
finitely many subintervals by compactness. There are at least
$c_1 N$ primes in the chosen interval for large $X$.
At each of them the projected column has modulus at most
$2\delta$ with probability $O(\delta)$ for fixed small
$\delta$ and sufficiently large $X$. These events are
independent. If the least singular value is at most $\delta$,
some unit functional gives modulus at most $\delta$ at every
column. A net of mesh $c_2\delta$ on the unit sphere suffices
to detect this with $2\delta$ since individual columns are
bounded. Its cardinality is independent of $X$. Taking
$\delta$ small enough proves the assertion.

\subsection{Moving the angles while preserving all derivatives}

Call a phase configuration good if $E\le |w|e^{-c_0 V}$,
\eqref{eq:logbounds} holds and the rank estimate just established
holds. Choose $A_0$ larger than the maximum of $I(|x|)+2\eta$
on $J$. The probability of the complement is at most
$\exp(-(I(|x_X|)+\eta)N)$ for large $X$. This complement
depends only on phases outside $\cP$.

Suppose at a good point either $|Q_\infty(s)-w|$ or
$|S_X(s)-w|$ is at most $|w|/10$. Then $|Q_\infty(s)|\asymp|w|$
by the bounds for $T$ and $E$. The same comparison with enlarged
constants holds throughout an $\ell^1$ ball in $\theta$ of
radius $B^{-C_1}$ for some fixed $C_1$. On this ball
$\cJ_r M$ and its first two angle derivatives are polynomially
bounded in $B$, by the series for the finitely many varying
factors. The vector $\cJ_r T$ does not vary. Using
$Q_X=Q_\infty e^{-T}$ and \eqref{eq:maj} we obtain
\begin{equation}\label{eq:smallerror}
   \left\|\frac{\cJ_r(S_X-Q_\infty)}{|w|}\right\|_{C^2_\theta}
                           \ll e^{-c_0 V/2}.
\end{equation}
Here any powers of $B$ from differentiating or counting
coordinates are absorbed by the exponential. The individual
vectors divided by $|w|$ have $C^2_\theta$ norms at most $B^C$
for a fixed $C$.

For $0\le t\le1$ write
\[
     A_t=\frac{(1-t)\cJ_r Q_\infty+t\cJ_r S_X}{|w|},
           \qquad J_t=\partial_\theta A_t .
\]
At the original point the least singular value of $J_0$ is
at least $B^{-C}$, with $C$ enlarged if necessary. Indeed
undoing the transformation in \eqref{eq:column} costs only
powers of $B$. Passing from the logarithmic derivatives
$(\Log Q_\infty)^{(j)}$ including order zero to the derivatives
of $Q_\infty/|w|$ acts on differentials by a complex triangular
matrix with diagonal $Q_\infty(s)/|w|$ and other entries
bounded by powers of $B$. Its inverse has the same polynomial
bound. By \eqref{eq:smallerror} and the $C^2$ bounds, after
increasing $C_1,C$ the polynomial lower bound persists for all
$t$ throughout the ball.

Fix the phases outside $\cB$. On the open domain of full row
rank solve
\begin{equation}\label{eq:flow}
       \dot\theta=-J_t^{\mathsf T}
                    (J_t J_t^{\mathsf T})^{-1}\partial_t A_t .
\end{equation}
The derivative of $A_t(\theta(t))$ along a solution vanishes.
The field, its first spatial derivative and its divergence
are $O(e^{-c_3 V})$ on the ball for some $c_3>0$. To see this
differentiate the matrix inverse using
$d(H^{-1})=-H^{-1}(dH)H^{-1}$. All factors cost powers of $B$
except $\partial_t A_t$ or its angle derivative, which supplies
\eqref{eq:smallerror}. This also bounds the speed in $\ell^1$,
with $c_3$ reduced if needed. The solution therefore stays
in the ball up to the opposite endpoint, starting at either end.

On the open set of starting points whose solutions persist in
the full rank domain until the opposite endpoint, the flow map
is injective by uniqueness in reverse time. Its real Jacobian
determinant on the good starting points above is
$1+O(e^{-c_3 V})$ by integration of the divergence. These
estimates are uniform in the fixed phases. Hence for any
nonnegative test of the vector of value and derivatives,
supported where the value is within $|w|/10$ of $w$, its
integral over good points for either function is at most
$1+O(e^{-c_3 V})$ times its full integral for the other.
This follows by change of variables on the angle torus,
then integration over the fixed phases. We have used only
goodness at the starting point. Its preservation under the
flow is unnecessary.

\subsection{The cost of the exceptions at an exact value}

Let $Z$ be either $S_X$ or $Q_\infty$. Condition on all phases
outside $\cP$, so goodness is fixed. For $S_X$ the conditional
density of the value is $O(a_X^{-2})$ and all derivatives
of order at most $r$ are $O(X^C)$. For $Q_\infty$ first apply
Lemma~\ref{lem:smoothing} to $\Log Q_\infty$, whose varying
part is the same as for $\Log Q_X$. This part in the value
coordinate has diameter $O(a_X)$, so each $u$ with
$|u-w|\le |w|/10$ has at most one preimage in that coordinate
in the support under exponentiation. Thus the conditional
density there is $O(a_X^{-2}|w|^{-2})$. Moreover
\[
      \left\|\big(Q_\infty^{(k)}(s)/w\big)_{1\le k\le r}
          \right\|\ll (1+\|\cJ_r M\|)^C
                            \qquad(Q_\infty(s)=u).
\]
Indeed each derivative divided by the value is a polynomial
in derivatives of the logarithm, and the omitted block contributes
$O(a_X(1+L)^r)$ to those derivatives.

For clarity these conditional joint densities are continuous
in $(u,v)$ near each $u\ne0$. The triangular exponential map
on the vector of logarithm and derivatives has real Jacobian
$|u|^{2(r+1)}$ and one can sum the densities over logarithm
branches locally, extending by zero outside each translated
support. For fixed outside phases the logarithm block is
compactly supported, and at most one branch contributes at
a point. The resulting uniform bound on compact subsets with
$u\ne0$ permits averaging. For a continuous test of $v$ bounded
by $1+\|v/w\|^j$, continuity after integration in $v$ also
holds. Use the conditional bound for the density of the value,
the polynomial estimate just obtained and the moment bounds
after \eqref{eq:logbounds}. These arguments apply after
restriction to good or bad configurations as well.

Write $\mu_Z$ for the measure on derivatives at value $w$
with density $p_{X,r}(w,\cdot)$ or $p_{\infty,r}(w,\cdot)$.
Let $\mu_Z^{\rm bad}$ denote its part on the exceptional
configurations, using the conditional densities. For some
$\eta'>0$,
\begin{equation}\label{eq:exceptionmass}
   \int(1+\|v/w\|^j)\,\dd\mu_Z^{\rm bad}(v)
               \le \exp\{-(I(|x_X|)+\eta')N\}.
\end{equation}
For $S_X$ the factor lost is at most a power of $X$.
For $Q_\infty$ also use H\"older with a sufficiently large fixed
moment of the polynomial in $\|\cJ_r M\|$. The loss in the
exponent from H\"older can be made smaller than $\eta/2$
since $I(|x_X|)$ is bounded on $J$, and $L=o(N)$.

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Apply the integral comparison from \eqref{eq:flow} to a
nonnegative continuous test of the derivatives of compact
support times an approximate identity in the value centred at
$w$. By continuity we obtain the measure inequalities
\begin{equation}\label{eq:measureflow}
        \mu_Z\le (1+C e^{-c_3 V})\mu_{Z'}+\mu_Z^{\rm bad}
\end{equation}
in both orders for $Z,Z'=S_X,Q_\infty$. Take masses and
then integrate $|v_1|^2$ using \eqref{eq:exceptionmass}
with $j=2$. By \eqref{eq:local} and \eqref{eq:vertld},
both $g_X(w)$ and $D_X(s,w)$ are
$\exp(-(I(|x_X|)+o(1))N)$. Thus the exceptional masses even
after multiplication by $|w|^{\pm2}$ are negligible in both
comparisons. This proves \eqref{eq:relative} including the
positivity of the denominators.

On good points at the specified value the derivatives divided
by $w$ have norm at most $B^C$, as proved before
\eqref{eq:flow}. Thus the integrals of $1+\|v/w\|^j$ against
either full measure are at most $B^{C'}g_\infty(w)$ by
\eqref{eq:exceptionmass}. Apply \eqref{eq:measureflow} on
the positive and negative parts of the difference and absorb
this polynomial factor into the exponential to obtain
\eqref{eq:jets}. Dividing the two densities by their masses
gives the assertion on conditional laws.
\end{proof}

\section{Where the relative comparison ends}\label{sec:product}

For $w\ne0$, $D_\infty(s,w)$ is also the density at $s+\ii t$
of the expected counting measure of the solutions of
$Q_\infty=w$. To verify this, first observe that $g_\infty(u)$
and $D_\infty(s,u)$ are continuous locally in $(s,u)$ for
$s>1/2$, $u\ne0$. On a compact subinterval fix one sufficiently
large smoothing block once and for all. The proof of
Lemma~\ref{lem:smoothing} for the logarithm works uniformly
there and gives continuity in $s$ by dominated Fourier inversion.
The contribution from the remaining logarithm is almost surely
continuous with its derivatives and has uniformly bounded moments
of every fixed order in these coordinates. The conditional
bounds after \eqref{eq:flow} thus give continuity after averaging
by uniform integrability.

Define $D_\infty(s,0)=0$. This gives continuity also at zero.
Indeed take the fixed smoothing block so far out that its
contribution to the logarithm has diameter less than 1.
Write $M_0$ for the remaining logarithm. At $u\ne0$ the
conditional density of the value is bounded by $C|u|^{-2}$,
and it vanishes unless $|\Re M_0-\log|u||\le C$. In
$D_\infty$ the squared derivative at value $u$ contributes
at most $C|u|^2(1+|M_0'|)^2$. Thus continuity at zero follows
from the moment bounds for $M_0,M_0'$, uniformly on compact
subintervals of $s>1/2$.

Use the regularized Laplacian from Section~\ref{sec:vertical}
with $h=Q_\infty-w$. On compact sets the logarithms
$\log(|h|^2+\delta^2)$ converge in mean area $L^1$ to
$\log|h|^2$. Indeed the negative parts are controlled by the
local bound on the value density near $w$ and the positive
parts by the second moment of the product. The latter is
locally bounded by the convergent product of second moments
of the factors, by Fatou's lemma. The derivative has locally
bounded second moment by Cauchy's formula. Thus the expectations
of the regularized densities converge locally uniformly to
$D_\infty(s,w)$ by the approximate identity near $w$, with
the part away from $w$ tending to zero by the derivative bound.
The random function is almost surely nonconstant, for example
by its Dirichlet series on $\Re z>1$. Fubini applied to the
distributional Laplacian now gives the asserted interpretation.

\begin{cor}\label{cor:maxrange}
For every fixed $A>0$, uniformly on
$e^{-AV}\le|w|\le e^{AV}$,
\begin{equation}\label{eq:productrate}
 \frac1N\log g_\infty(w)=-I(|x_X|)+o(1),\qquad
 \frac1N\log D_\infty(s,w)=-I(|x_X|)+o(1).
\end{equation}
If $x_X\to x$ with $x$ finite, then
\begin{equation}\label{eq:break}
 \frac1N\log\frac{g_X(w)}{g_\infty(w)},\qquad
 \frac1N\log\frac{D_X(s,w)}{D_\infty(s,w)}
       \quad\longrightarrow\quad I(|x|)-I(H(x)).
\end{equation}
In particular both ratios tend to infinity for $x<-\kappa$
and to zero for $x>1$.
\end{cor}

\begin{proof}
Apply Theorem~\ref{thm:relative} with the larger cutoff
$X'=X^b$, for fixed $b>1+A/\kappa$. Denoting the scales
for this cutoff by primes, we have
\[
 \frac{V'}V\longrightarrow b,\qquad
 \frac{N'}N\longrightarrow b^{1/(1-s)} .
\]
The same targets now have $(\log|w|)/V'$ in a fixed compact
subset of $(-\kappa,1)$. Apply \eqref{eq:local} and
\eqref{eq:vertld} at $X'$ and use the homogeneity of $I$
to obtain \eqref{eq:productrate}. Subtraction gives
\eqref{eq:break} and the strict signs follow from \eqref{eq:H}.
\end{proof}

Thus $(-\kappa,1)$ is the largest open interval of limiting
levels containing zero on which \eqref{eq:relative} holds
on every compact subinterval. At the endpoints the two costs
agree. This calculation leaves the ratios there undetermined.

\section{Ordinary values and shorter intervals}\label{sec:ordinary}

We return to the finite-height count. The formula at $x=0$
in Theorem~\ref{thm:allcount} does not distinguish between a
fixed target and one tending slowly to zero or infinity.
First we treat ordinary values. We allow all targets in this
first approximation, with an absolute error.

\begin{thm}\label{thm:ordinary}
If $\liminf(\log Y)/L>2-2s$, then
\begin{equation}\label{eq:ordinary}
 \sup_{U\in\R,\ w\in\C}
 \left|\frac{n_X(w;s,b;U,Y)}Y-
                 \int_s^{s+b} D_\infty(v,w)\,\dd v\right|
                          \longrightarrow0 .
\end{equation}
For each fixed $w\ne0$ the integral is positive. It vanishes
at $w=0$.
\end{thm}

\subsection{Moments of the count on a unit interval}

We give a bound that will also permit a logarithmic asymptotic
when the exponent grows more slowly than $\log\log X$.
Choose $\eta>0$ so small that $6\eta<2s-1$ and
$Y\ge X^{2-2s+6\eta}$ eventually. The estimates below also
hold on intervals enlarged by a bounded amount.

For $D\ge1$ let $F$ be the part of $P_X$ on any subinterval
of $D<n\le 2D$. For $\Re z\ge s-\eta$ we have
\begin{equation}\label{eq:shortsquare}
 \EE_Y|F(z+\ii t)|^2\ll_\eta
                    D^{1-2s+3\eta}(1+D/Y).
\end{equation}
Use the proof of \eqref{eq:mean} with relative error
$O(D\log(2D)/Y)$ and $d_\alpha(n)\ll_\eps n^\eps$ for every
$\eps>0$. The latter follows by majorization by an integer
divisor function, using the polynomial growth of its prime
power coefficients and absorbing the finitely many small
primes into the constant. By summing square roots over dyadic
intervals and squaring we get
\begin{equation}\label{eq:tail2}
 \EE_Y |(P_X-P_D)(z+\ii t)|^2
     \ll_\eta D^{1-2s+3\eta}+X^{-3\eta}\qquad (1\le D\le X).
\end{equation}
Both sums are geometric, one dominated by the bottom and one
by the top. On any compact subset of $\Re z>s-\eta$ we can
put the supremum inside the expectation by the mean inequality
on slightly larger disks, with a constant depending on the set.

Let $K(t)$ count solutions of $P_X=w$ with $s\le\Re z\le s+b$
and $|\Im z-t|\le1$. Then for every fixed $r>0$,
\begin{equation}\label{eq:countmom}
                \sup_{U,w}\EE_Y K(t)^r\ll_{r,\eta}1 .
\end{equation}
As in Lemma~\ref{lem:cover}, choose between the two points of
abscissa $s_1$ and ordinates $t$ and $t+\pi/\log2$. For $s_1$
large, at one of them $|(P_X-w)/(1+|w|)|$ is bounded below
by a fixed positive constant, using the separation for bounded
$w$ and the boundedness of $P_X$ there for large $|w|$. Take
two fixed radii about either point, the smaller disk covering
our rectangle and the larger still in $\Re z>s-\eta$. This is
possible since the necessary radius is $s_1-s+O(1/s_1)$.
Jensen's formula bounds $K(t)$ by a constant times one plus
the positive part of the logarithm of the supremum of $|P_X|$
on the two larger disks. This supremum has bounded second
moment by \eqref{eq:tail2} with $D=1$, giving \eqref{eq:countmom}.
Its deterministic bound $X^{O(1)}$ gives $K(t)\ll L$ for
arbitrary $w$.

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
For uniform $t$ on the interval, $P_X(\cdot+\ii t)$ converges
in law for local uniform convergence on $\Re z>s-\eta$ to
$Q_\infty$. Indeed for any fixed truncation the character
argument of Section~\ref{sec:vertical} applies uniformly in
the origin. The remaining terms are negligible in mean
square on compact sets as the truncation tends to infinity,
by \eqref{eq:tail2}. The corresponding series with $f(n)$
converges in mean square on compact sets in $\Re z>1/2$
by orthogonality and the mean inequality. Its limit is the
product by absolute convergence to the right of 1 and analytic
continuation, using an almost surely locally uniformly
convergent subsequence. These approximations prove the claimed
convergence, for example by testing bounded Lipschitz functions
for a metric of local uniform convergence.

Take any sequence of $U,w$ and pass to a subsequence with
$w$ converging on the Riemann sphere. For a finite limit,
the counts in the rectangle $[s,s+b]+\ii[0,1]$ for the
translated functions converge in law to the count for the
product at the limiting target. This is Rouch\'e's theorem,
since the limit is nonconstant and its expected count on the
boundary is zero by Section~\ref{sec:product}. At zero use
the absence of zeros instead. For $|w|\to\infty$ divide the
difference by $w$, so it tends in law to the constant $-1$.
By \eqref{eq:countmom} the expectations converge as well.
The integral in \eqref{eq:ordinary} is continuous at finite
limits. It tends to zero at infinity by the same conditional
bound involving $|\Re M_0-\log|w||$ in Section~\ref{sec:product}.

Averaging the translated count puts weight $1/Y$ on each
point except near the two endpoints, with total error
$O(L/Y)$ by the deterministic count. This proves
\eqref{eq:ordinary} by the subsequence criterion.
For nonzero fixed $w$, positivity follows already on a
subinterval of $(s,\min(s+b,1))$ by \eqref{eq:productrate}
at each fixed abscissa there.
\end{proof}

\section{Levels below the scale of the cutoff}\label{sec:intermediate}

For $w\ne0$ put $T=|\log|w||$. Suppose
\begin{equation}\label{eq:interlevel}
                 T\longrightarrow\infty,\qquad T=o(V).
\end{equation}
Let $B_0$ be the large solution of $B_0^{1-s}/\log B_0=T$.
Write $R_0=\log B_0$, $L_0=B_0^{1-s}$ and $N_0=B_0/R_0$.
Then $R_0 T=L_0=o(L)$ and $B_0=o(B)$ by monotonicity on the
increasing branch and comparison with each fixed positive
multiple of $B$. The level now determines the prime scale.

\begin{thm}\label{thm:inter}
Under \eqref{eq:interlevel}, suppose
\begin{equation}\label{eq:interlength}
 \liminf\frac{\log Y}{B_0}\ge\chi_s I(1),\qquad
 \liminf\frac{\log Y}L>2-2s .
\end{equation}
Uniformly in $U$ and the argument of $w$,
\[
 \frac1{N_0}\log\frac{n_X(w;s,b;U,Y)}Y
                                      \longrightarrow-I(1).
\]
For the lower bound alone one may replace the first condition
in \eqref{eq:interlength} by $\liminf(\log Y)/B_0>\lambda_s I(1)$.
Under \eqref{eq:interlength}, for a fixed sign $\sigma=\operatorname{sgn}(\log|w|)$ and a
uniform point $\rho$ of \eqref{eq:points} counted with
multiplicity, $R_0(\Re\rho-s)\to0$ in probability, and
\begin{equation}\label{eq:intercent}
           P_X(\rho+v/L_0)/w\longrightarrow e^{-\sigma v}
                       \quad\text{locally uniformly in probability}.
\end{equation}
For all $w$-points $\rho'$ put
$\xi'=R_0(\rho'-\rho)$. Vaguely in probability,
\begin{equation}\label{eq:intercloud}
 \frac1T\sum_{\rho'}\delta_{\xi'}
          \longrightarrow\frac1{2\pi}
                   \Delta\max\{\sigma,\Re(\sigma e^{-\xi})\}.
\end{equation}
For fixed $j,\eps$ as in Theorem~\ref{thm:spacing}, with
probability tending to one, the lattice conclusion holds
simultaneously for all $\xi'$ in a given compact set, using
coordinates $-L_0\sigma e^{-\xi'}(\rho''-\rho')$.
Moreover \eqref{eq:phasefamily} holds with $B_0,N_0$ in
place of $B,N$, $q=1$ and $c=\liminf(\log Y)/B_0$ if
finite. When the first inequality in \eqref{eq:interlength}
is strict, including for an infinite limit inferior,
\eqref{eq:phases} holds at these scales with $h_*=I'(1)$.
\end{thm}

The two signs give the same limiting measure since the
potentials differ by a harmonic function. The support is
$\Re\xi=\log\cos(\Im\xi)$ where $\cos(\Im\xi)>0$. It extends
indefinitely to the left. There is no second arc from the
edge of the sum on these compact sets.

\subsection{Reducing the length of the sum}

The difficulty for slowly growing $T$ is that even a power
of $\log X$ may be too large to lose in a probability estimate.
We first shorten the Dirichlet polynomial by two different
arguments on successive parts of its tail.

\begin{lem}\label{lem:compress}
Assume \eqref{eq:interlevel} and \eqref{eq:interlength},
allowing any positive lower bound in the first inequality
of \eqref{eq:interlength}. Fix
$A,M,K>0$. For every sufficiently large fixed $C$ and
$D=e^{C L_0}$, outside a set of $\PP_Y$-probability at most
$e^{-A N_0}$ we have
\begin{equation}\label{eq:compress}
        |P_X(z)-P_D(z)|\le e^{-KT}
\end{equation}
whenever $s-M/R_0\le\Re z\le s+b+M/R_0$ and $|\Im z-t|\le3$.
\end{lem}

\begin{proof}
Keep $\eta$ from Section~\ref{sec:ordinary} and take $c>0$
with $Y\ge e^{cB_0}$. For a large fixed $A_1$, first take
the tail beyond $\exp(A_1N_0)$ if this cutoff is below $X$.
The expected squared supremum there over the indicated window
is at most a constant times
\[
      e^{-(2s-1-3\eta) A_1N_0}+e^{-3\eta A_1N_0}
\]
by \eqref{eq:tail2}, since the window translated back by
$\ii t$ stays in a fixed compact subset of $\Re z>s-\eta$.
As $T=o(N_0)$, this suffices at threshold $e^{-KT}/2$ by
taking $A_1$ large.

For $D<n\le\min(X,\exp(A_1N_0))$ use blocks $F$ with
$a L_0<\log n\le2a L_0$, $a=2^j C$, $j\ge0$, stopping at
the upper cutoff. Thus $a\le A_1 B_0^s/R_0$. Fix
$0<2\theta<c$ and take $k=\lfloor\theta B_0^s/a\rfloor$,
which tends uniformly to infinity. The length of the $k$th
power is at most $\exp(2\theta B_0)$. Apply the proof of
\eqref{eq:mean} with $B_0$ and, as in \eqref{eq:outsidecost},
shift the majorant for the coefficients to the left. For
$\Re z\ge s-(M+1)/R_0$ and fixed $\lambda>0$ we get
\[
 \EE_Y |F(z+\ii t)|^{2k}
 \le (1+o(1))e^{-2ka\lambda T}
     \EE |Q_X(s-(M+1+\lambda)/R_0)|^{2k},
\]
where $Q_X$ is the random Euler product with parameter $\alpha$
up to $X$. Here $ka/B_0^s=\theta+o(1)$ uniformly.
By monotonicity of norms, the logarithm of the last expectation
divided by $N_0$ is at most
\[
                \Lambda\big((2\theta/C)e^{M+1+\lambda}\big)+o(1).
\]
Indeed use the moment of order $2\theta B_0^s/C$, bounding it
below by 1 if necessary when passing to the smaller power.
The upper estimate in \eqref{eq:productmgf} works verbatim
at scale $B_0$, since its two tail bounds were independent of
the upper cutoff on primes.

Use the mean inequality on disks of radius $1/R_0$ for
$|F|^{2k}$ to bound the expected supremum over the window
by the same estimate times $O(R_0^2)$, integrating over an
enlarged window of bounded area. The loss at threshold
$e^{-KT}/(10R_0^2)$ in the logarithm divided by $N_0$ is at
most $2K\theta/C+o(1)$. Choose $\lambda$ first so that
$\theta\lambda>A+5$, then $C$ large enough that the last
two costs are each below 1 for large $X$. Summing over
$O(R_0)$ blocks proves the lemma.
\end{proof}

\subsection{Voids, counts and centres}

We detail the transfer of the earlier estimates to this new
scale. In $Z_J$ and in the prime statistics use
$B_0,R_0,T,N_0$ in place of $B,R,V,N$. In the polynomials
of Section~\ref{sec:bands} use cutoff $D=e^{C L_0}$, and
call the product in \eqref{eq:aux} at this cutoff $Q_D^*$.
Take $c>0$ at most the first limit inferior in
\eqref{eq:interlength}, with $c\ge\chi_s I(1)$ for the
upper bound and the conclusions about centres. For the
lower bound alone take $c>\lambda_s I(1)$. The following controls hold for
any fixed $q'>0$ and any prescribed bounded range of $\xi$.
Write $z=s+r/R_0+\ii t'+\xi/R_0$, $0\le r\le bR_0$,
$|t'-t|\le1$, and take $A>I(1)+1$ as large as necessary.

\begin{itemize}
\item Up to probability $\exp((-J_c(q')+o(1))N_0)$ we have
$|Z_J(t+v)|\le q'$ for all $|v|\le D^{C'}$, with $C'$ as large
as needed. The proofs of Lemmas~\ref{lem:bandupper}
and~\ref{lem:bandlower} use only the prime scales, the length
bound and a grid costing $O_{C'}(\log D)=o(N_0)$ here.
\item Up to probability $e^{-A N_0}$, \eqref{eq:outsidegood}
holds at the new scales, with translations up to $D^{C'}$.
In \eqref{eq:outsidecost} the range of $(\log n)/L_0$ is now
$[0,2C]$. Take the small $h$ used on the long parts with
$h C<c$. All grids cost $O(\log D)$ in the logarithm for each
fixed choice of parameters. Widen the band last as before.
\end{itemize}

With these controls and \eqref{eq:compress}, for a fixed
window $|\xi|\le M_1$, we obtain
\begin{align}
 T^{-1}\log |Q_D^*(z)|
   &=\Re(e^{-r-\xi}Z_J(t'))+O(\eps)+o(1),\label{eq:interQ}\\
 T^{-1}\log |P_D(z)-Q_D^*(z)|
   &\le -C+q'e^{1-r-\Re\xi}+\eps+o(1).\label{eq:interG}
\end{align}
Indeed \eqref{eq:detA} is unchanged with the new scales.
For \eqref{eq:interG} use the proof of \eqref{eq:kernel}
with cutoff $D$ and shift $-1/R_0$. The prefactor is now
$e^{-CT+o(1)}$, and the $L^1$ norm of the kernel is
$O(\log D)=e^{o(T)}$. The tail beyond $D^{C'}/2$ is negligible
as in \eqref{eq:moving}, choosing $C'$ before the band.
Take $K$ in Lemma~\ref{lem:compress} large compared with
$1+q'e^{M_1}$ and then $C$ still larger. The two errors are
exponentially small relative to $Q_D^*$. Thus
\eqref{eq:interQ} holds for $P_X$ itself with the same error,
and the function has no zeros on the indicated window.
These bounds require only fixed parameters at each accuracy.

For $q'<1$ and $\eps$ sufficiently small they exclude
$P_X(s+r/R_0+\ii t')=w$. To convert this exclusion into a
bound for counts, let $E$ be the union of the exceptional
events for $t$ in the interval enlarged by one at either end.
Every solution forces $t\in E$ throughout the unit interval
on either side of its ordinate. More generally, if a family
of solutions has this property, its size divided by $Y$ is
\begin{equation}\label{eq:holder}
       \ll_j \left(\frac{|E|}{Y+2}\right)^{1-1/j}
                     \quad (j>1),
\end{equation}
by integrating $K(t)\mathbf1_E(t)$ and using
\eqref{eq:countmom}. Let $j\to\infty$ and $q'\uparrow1$ for
the desired upper bound.

For the reverse bound pass to a subsequence with fixed
sign $\sigma$, which suffices by the subsequence criterion.
Take $\tau>1$ with $\lambda_s I(\tau)<c$.
Require $|Z_J(t)+\tau|<\delta$ and impose the controls with
$q'=\tau+\delta$, taking $A>I(\tau)+1$. By
Lemma~\ref{lem:bandlower} with its simultaneous bound for
the translates, after subtracting the errors $O(e^{-A N_0})$
the joint event
has probability at least $\exp(-(I(\tau)+o(1))N_0)$.
Use the diagonal choice in Section~\ref{sec:lower}, now
letting the window grow, $\delta,\eps$ decrease and the
fixed cutoff multiplier $C$ increase in successive steps.
Then at $r=0,t'=t$, the logarithm of the modulus of $P_X$
divided by $T$ tends locally uniformly to $\Re(-\tau e^{-\xi})$.
For the difference from $w$, Lemma~\ref{lem:logs} gives
the maximum of this function and $\sigma$ as the $L^1_{\rm loc}$
limit, by dominance off their equality set. There is a
transverse crossing at $\Re\xi=\log\tau$ with imaginary part
0 or $\pi$. A small disk there therefore contains a $w$-point.
Count as in Section~\ref{sec:lower}, removing a unit interval
at either end, then let $\tau\downarrow1$.

Finally, at a sampled point $\rho=s+r/R_0+\ii t'$ take
$q'=1+\delta$. The exceptional proportion tends to zero by
\eqref{eq:strict} and \eqref{eq:holder} with $j$ sufficiently
large. Taking another diagonal sequence, \eqref{eq:interQ}
for $P_X$ forces $r\to0$ and $Z_J(t')\to\sigma$, since
$\Re(e^{-r}Z_J(t'))\to\sigma$ and $|Z_J(t')|\le1+o(1)$.
Thus the local logarithmic modulus divided by $T$ tends to
$\Re(\sigma e^{-\xi})$ and the same maximum argument gives
\eqref{eq:intercloud}. In the zero-free windows an analytic
logarithm of $P_X(\rho+\xi/R_0)/w$, zero at the origin,
divided by $T$ tends with its derivatives to
$\sigma(e^{-\xi}-1)$ as in Section~\ref{sec:centre}.
Taylor expansion proves \eqref{eq:intercent}. The same expansion
about any neighbouring $w$-point in a compact set, subtracting
the logarithm there, gives the claimed lattice by Rouch\'e's
theorem, since $|e^{-\xi}|$ is bounded below there.

Take $c$ as in the assertion on empirical measures, or
any $c>\chi_s I(1)$ if the limit inferior is infinite.
For \eqref{eq:phasefamily} use \eqref{eq:jointbad} at $q=1$ on a
grid of shifts $|t'-t|\le1$ of mesh $R_0^{-2}$. The phases
move by $O_J(1/R_0)$ between tests. Use uniform continuity
of the observables and $\log R_0=o(N_0)$, so the strict gain
survives slightly relaxed thresholds and \eqref{eq:holder}.
This finishes the proof of Theorem~\ref{thm:inter}.

\section{A conditional improvement using radicals}\label{sec:radicals}

The obstruction in \eqref{eq:profilesharp} used degree as
the measure of the cost of a frequency. A large power of a
single prime can cost much less if we measure only the product
of distinct primes. This section gives an implication of the
following inequality. None of the preceding theorems or their
bounds on $\lambda_s,\chi_s$ requires it.

\begin{hyp}\label{hyp:abc}
For each $\eps>0$ and coprime positive integers $a\ne b$,
\[
         \max(a,b)\ll_\eps \rad(ab|a-b|)^{1+\eps},
\]
where $\rad$ is the product of the distinct prime factors.
\end{hyp}

This is the rational $abc$ inequality of Masser and Oesterl\'e,
applied to the sum of the smaller integer and the difference. See the statement
with explicit constants in the recent manuscript
\cite[Theorem~A, p.~1]{OAabc}. We state the dependence
separately and use no effective estimate for the constant.

\begin{thm}\label{thm:abc}
Assume Hypothesis~\ref{hyp:abc}. For each $1/2<s<1$ there
is $\chi'_s$ with $\lambda_s<\chi'_s<\chi_s$ such that
the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item In Theorem~\ref{thm:allcount} for $q>0$, the asymptotic
 \eqref{eq:allcount} holds when $c\ge\chi'_s I(q)$.
 Theorems~\ref{thm:allcloud} and~\ref{thm:allspacing}
 hold with this same length condition. When $x<1$ and
 $x\ne0$ the single distribution in \eqref{eq:phases} also
 suffices at this length.
 \item In Theorem~\ref{thm:inter} one can replace $\chi_s$
 by $\chi'_s$ in \eqref{eq:interlength}, retaining the second
 condition. The count, displacement, limiting measure and
 spacings still hold, and the phase averages converge to the
 single law at $h_*=I'(1)$.
\end{enumerate}
\end{thm}

We do not estimate the largest possible gain. Even a very
small one shows how a different way of transferring mean
values can go beyond the optimum for degree alone.

\subsection{A test for alignment on a short band}

First consider monomials in \eqref{eq:laurent} with the
ratio $a/b$ in lowest terms. Suppose
\[
       \log\max(a,b)\le C B,\qquad \log\rad(ab)\le dB
\]
for a fixed $C$ and $d<\liminf(\log Y)/B$. Then
\eqref{eq:laurent} still holds under the same coefficient
bound, with no need for $C$ to be below this limit inferior.
Indeed for $a\ne b$,
\[
 |\log(a/b)|\ge\frac{|a-b|}{\max(a,b)}
       \gg_\eps \exp\big(-(d+\eps C/(1+\eps))B\big)
\]
by the hypothesis. Choose $\eps$ small after $C$ has been fixed.

Set $D=\beta C_s$, $W=(\alpha I'(q))^{1/s}$, so
\[
         I(q)=D W,\qquad H_u\omega(Wy)=R_s(u)y^{-s}.
\]
Fix $l>0$ with $lW<\liminf(\log Y)/B$, and put
$S=W[l,2l]$. For any separately rotated phases
$z_p=\theta_p p^{-\ii t}$, $|\theta_p|=1$, write
\[
             T_S=\frac1N\sum_{p/B\in S}(1-\Re z_p).
\]
There is $\rho_0>0$ depending only on $l,D$ such that
\begin{equation}\label{eq:atomicexclude}
                       \PP_Y(T_S<\rho_0 W)\le e^{-2I(q)N}
\end{equation}
for all large $X$, uniformly in the rotations and origin.

Indeed $k-\log I_0(k)\to\infty$ as $k\to\infty$ by
dominated convergence in $e^{-k}I_0(k)$. Take $k$ fixed with
$l(k-\log I_0(k))>4D$ and $k\rho_0<D$. On each circle majorize
$e^{-k(1-\Re z_p)}$ by a real Laurent polynomial to a fixed
relative accuracy, with ratio at most $e^{D/(2l)}$. Such
a polynomial exists by uniform approximation and strict
positivity. The product has coefficient sum in absolute value
$e^{O(N)}$. In each frequency, even before cancellation, the
logarithms of the two integers are $O(B)$ since the individual
degree is fixed. The logarithm of their radical is at most
\[
        \sum_{p/B\in S}\log p=(lW+o(1))B.
\]
The product therefore transfers with the error in
\eqref{eq:laurent}. Its mean on the torus is bounded by
$\exp((-7D/2+o(1))WN)$ by \eqref{eq:pnt}. Markov's
inequality proves \eqref{eq:atomicexclude}.

\subsection{Combining the two tests}

Choose $a$ strictly between $\lambda_s$ and $\chi_s$, and
set $U_1=1/a$. Take $0<u_0<U_1$ small enough that
\[
             \frac{1-R_s(u)}{2u}<a\qquad (0<u\le u_0).
\]
Choose $l<aD$ sufficiently small that
\[
       R_s(u)(2l)^{-s}>1+\sinh^{-2}u_0
                         \qquad(u_0\le u\le U_1).
\]
Use $\rho_0$ just obtained for this $l,D$. Fix $\delta>0$
so small that
\[
       \chi_s-\delta>a,\qquad 2U_1\delta D<\rho_0/2.
\]
All choices depend only on $s$. Take $\chi'_s=\chi_s-\delta/2$.

We first prove an upper estimate for a projection on any
sufficiently wide fixed band $J$ containing $S$. It suffices
here that $\liminf(\log Y)/B>d$ with
$d=(\chi_s-\delta)I(q)$. For any fixed rotations as above, write $Z_J$ for
$N^{-1}\sum_{p/B\in J}\omega(p/B)z_p$. Consider the event
$\Re Z_J\ge q$. By \eqref{eq:atomicexclude} we can
restrict to $T_S\ge\rho_0 W$, paying for the excluded set
separately. Use Lemma~\ref{lem:allocate} with this $d$ and
$b=I(q)$. At $0\le u<u_0$ use the usual test in
\eqref{eq:chooseF} with $h=H_u$. Its excess over $b$ in
\eqref{eq:allocate} is at least
$2u(\chi_s-\delta-a)I(q)-o(1)$.

For $u_0\le u\le U_1$ keep the test outside $S$ but add
$1-\Re z$ on $S$. This addition is free at these prices.
Indeed for $t=H_u\omega(y)$ on $S$, \eqref{eq:largeL} gives
\[
      \cL_u[t\Re z+1-\Re z]=1+L_u(t-1)=L_u(t)
\]
since $t-1\ge\sinh^{-2}u$. Thus \eqref{eq:localtest} still
holds. We can use separate continuous tests on the three
parts of $J$ by starting the partition in the lemma at the
two endpoints of $S$. The gain over $b$ is now at least
\[
       \rho_0 W-2u\delta I(q)-o(1)\ge \rho_0 W/2-o(1).
\]
The required price interval lies inside $[0,U_1]$.
Transferring the majorant by the original degree argument
proves the bound $\exp((-I(q)+o(1))N)$ for this projection.

\begin{proof}[Proof of Theorem~\ref{thm:abc}]
Suppose $\liminf(\log Y)/B\ge\chi'_s I(q)$. Then
$\liminf(\log Y)/B>(\chi_s-\delta)I(q')$ for every $q'$
in a neighbourhood of $q$. The projection estimate therefore
gives the envelope bound of Lemma~\ref{lem:bandupper} with
$I(q')$ in place of $J_c(q')$ there, for sufficiently wide
bands. Use the same net of directions and grid of shifts, with
a slightly smaller projected level tending to $q'$ after the
limit in $X$. A single band can contain the intervals $S$
for all these nearby levels since $W$ is continuous in $q>0$.
For the upper bound on the count let $q'\uparrow q$ as in
Section~\ref{sec:upper}. The lower bound is unchanged since
$\chi'_s>\lambda_s$. For the proofs from a sampled centre use
$I(q')>I(q)$ at $q'>q$ sufficiently close, as in
Section~\ref{sec:centre}. This gives the two geometric
conclusions.

For the phases use \eqref{eq:jointbad} with the exceptional
vectors now those at distance at least a fixed positive
number from $\mathbf m_0$. Rotate the phases by $\sigma$,
also adjusting the observables. On the restricted event the
modified tests have strict margins at all positive prices,
uniformly away from zero. Near zero use the perturbation of
the proof of \eqref{eq:jointbad} at $u=0$, which retains a
strict gain on a fixed neighbourhood of zero by continuity.
We can decrease the projection threshold to $q-\eta$ in
these tests while keeping their parameters at $q$, losing
at most $H_0\eta$. This leaves a uniform strict gain for
small enough $\eta>0$. The price interval remains inside
$[0,U_1]$ on raising $b$ slightly above $I(q)$, and
\eqref{eq:atomicexclude} has a strict gain as well. Thus
the same conversion to a proportion of centres proves
\eqref{eq:phases}.

All these arguments apply at $q=1$ with $B_0,R_0,T,N_0$ as
in Section~\ref{sec:intermediate}. In particular the bound
on the radical uses just the prime number theorem at $B_0$,
and the grid for shifts still costs $o(N_0)$ in the logarithm.
The second condition in \eqref{eq:interlength} is unchanged,
so the reductions using Lemma~\ref{lem:compress} and
\eqref{eq:holder} apply without further modification.
\end{proof}

\appendix
\section{The largest cost of the Fourier tests}\label{sec:fourier}

We show that the most expensive abscissae for the two
polynomial problems are near 1. In this appendix $\Gamma(u)$
denotes an integral, distinct from the curve in
\eqref{eq:amap}. Write
\[
 \Delta_u(t)=L_u(t)-l(t),\qquad
 \Gamma(u)=\int_0^\infty\Delta_u(t)\frac{\dd t}{t^2}.
\]
The integral converges by \eqref{eq:easyL} at zero and
$l(t)=t+O(\log t)$ at infinity.

\begin{prop}\label{prop:uniform}
Define the limiting coefficients
\[
 \lambda_*=\int_0^\infty D(t)\frac{\dd t}{t^2},
 \qquad \chi_*=\sup_{u>0}\frac{1-\exp(-\Gamma(u))}{2u}.
\]
Then $\lambda_s\to\lambda_*$ as $s\uparrow1$, and
\[
 \lambda_s<\lambda_*,\qquad \chi_s<\chi_*=\lim_{s\uparrow1}\chi_s,
 \qquad 0.7004<\lambda_*<\chi_*<0.71 .
\]
Also $\lambda_*<0.7014$. The supremum defining $\chi_*$ is attained at a positive $u$.
For $s\le3/4$ we have the stronger bound $\chi_s<0.60$.
\end{prop}

For the limits at fixed $u$, put $\beta=1/s-1$. We have
$\beta C_s\to1$ since by parts
$C_s=\int_0^\infty m(t)t^{-1-\beta}\dd t$ and $m(\infty)=1$.
Changing variable to $t=y^{-s}$ gives the stated limit for
$\lambda_s$ and $K_s(u)-C_s\to\Gamma(u)$ by domination.
Thus $R_s(u)\to e^{-\Gamma(u)}$, so
$\liminf_{s\uparrow1}\chi_s\ge\chi_*$. For the reverse
inequality we will compare integrals up to a variable upper
limit. This avoids any assumption of monotonicity in $s$.

We use
\eqref{eq:easyL} on one range and \eqref{eq:largeL} on
the other. The same argument applies without finding any
of the intermediate minimizing measures in \eqref{eq:dual}.
All terminating decimals in these estimates are exact.

\subsection{An upper bound for the penalty}

For all the bounds it suffices to consider $0<u\le5/6$
since $R_s(u)>0$ and the maximum in \eqref{eq:chi} is
attained. Put
\[
 c=0.798,\quad T=u^{-2}>1,\quad
 P=\frac{\sinh(2u)}{2u},\qquad Q=\left(\frac{\sinh u}u\right)^2.
\]
Recall $b=2D$ and $\mu(t)=t m(t)$ from Section~\ref{sec:price}.
We will use
\begin{equation}\label{eq:penaltybound}
 L_u(t)-l(t)\le H(t)=
 \begin{cases}
 Pu b(t)+\half u^2(Q\mu(t)-b(t)^2)+0.043 u^3\mu(t)^{3/2}
                                                 & (t\le T),\\
 0.919+\half\log(t/T) & (t>T).
 \end{cases}
\end{equation}
First,
\begin{equation}\label{eq:bmu}
                  b(t)\le c\sqrt{\mu(t)} .
\end{equation}
Indeed $U(x)=2\pi x e^{-2x}I_0(x) I_1(x)$ has derivative
$2\pi x e^{-2x}(I_0(x)-I_1(x))^2$ and tends to one. For
the limit, substitute $\theta=v/\sqrt x$ in the two circle
integrals and use $1-\cos\theta\ge2\theta^2/\pi^2$ for
$|\theta|\le\pi$. Thus $b(t)^2/\mu(t)=(2/\pi)U(t/2)^2/U(t)
<2/\pi<c^2$ for $t>0$.

For $t>T$, \eqref{eq:largeL} applies. On $t\ge1$,
$e^{-t}\sqrt{2\pi t}\,I_0(t)\ge1$. In fact the expression
decreases to one, since
\begin{equation}\label{eq:mODE}
      m'=1-m/t-m^2,\qquad m(t)<1-1/(2t)\quad(t\ge1).
\end{equation}
Use the Bessel identities, $m(1)<1/2$ by \eqref{eq:seriesweights},
and the strictly smaller derivative of $m$ at any contact.
Now use $\tanh u\le u$ and $\log(2\pi)/2<0.919$.

Suppose $t\le T$. As after \eqref{eq:Zexact}, put
$w=t\cosh u$. The first term costs
$l(w)-l(t)\le Q u^2\mu(t)/2$. In the integral use
\[
 b(w/\cosh r)\le b(t)\cosh^2u/\cosh^2 r,\qquad
 \frac{I_0(w/\cosh r)}{I_0(w)}
        \le e^{-w m(t)(1-\sech r)}.
\]
Set $x=u\sqrt{\mu(t)}\le1$, $z=u b(t)$ and
$y=x^2Q/\cosh u$. Put $v=\tanh r/\tanh u$.
Since $1-\sech r\ge\tanh^2 r/2$, the integral divided by
$I_0(w)$ is at most
\[
 zP\int_0^1 e^{-yv^2/2}\,\dd v
 \le zP(1-y/6+y^2/40)\le z(P-x^2/6+x^4/40).
\]
Here $y\le x^2\le Py$ as $Q\le\cosh u$ and
$PQ/\cosh u=(\sinh u/u)^3$. We use
\begin{equation}\label{eq:PQ}
 1+2u^2/3\le P\le1+0.74u^2,\qquad 1\le Q\le1+0.36u^2
                          \qquad(0<u\le5/7).
\end{equation}
On $0<u\le1/8$ the upper coefficients can be replaced by
$0.67,0.34$. On $0<u\le5/6$ take $0.77,0.37$ instead.
In particular $1+u^2/3\le Q\le\cosh u$ throughout.
For instance expand $\sinh(2u)/(2u)$ and
$(\cosh(2u)-1)/(2u^2)$ through $u^6$. The remaining tails
are at most twice the first omitted term by the ratios, and
the bounds follow at the indicated endpoints.

Put $Q_0=1-x^2/6+x^4/40$. For $0\le z\le cx$,
\begin{equation}\label{eq:cubic}
       \log(1+Q_0 z)-z+z^2/2\le0.043 x^3 .
\end{equation}
The left side is convex in $z$. At $z=cx$ write
$f=cx-c^2x^2/2+0.043x^3$ and $g=1+cxQ_0$.
Then $(f'g-g')/x^2$ is
\begin{align*}
 &0.019830408-0.003192 x-0.015055068x^2\\
 &\qquad -0.0012369x^3-0.0127042398x^4+0.00257355x^5 .
\end{align*}
This decreases on $[0,1]$, so $f-\log g$ takes its minimum at
an endpoint. At 1 use $\sum_{j=0}^4 f(1)^j/j!>g(1)$.
By \eqref{eq:bmu} we may apply \eqref{eq:cubic}. Adding
$z(P-1)$ inside the logarithm increases it by at most this
amount. This proves \eqref{eq:penaltybound}.

\subsection{Why the limiting supremum is attained away from zero}

The expansion in \eqref{eq:Kexp} used the integrability
of the variance $v(t)$ against $t^{-2-\beta}\dd t$ at
infinity. At $\beta=0$ the variance gives a logarithm.
We prove
\begin{equation}\label{eq:singular}
 \Gamma(u)=2\lambda_*u+(1-2/\pi+o(1))u^2\log(1/u)
                                      \qquad (u\downarrow0).
\end{equation}
This implies $\chi_*>\lambda_*$. Continuity on $u>0$ by
domination and decay of the quotient at infinity then give
a positive maximizer.

The point is a uniform expansion as $x=u\sqrt t\to0$,
for $t\ge1$,
\begin{equation}\label{eq:uniformexpand}
             \Delta_u(t)=u b(t)+\half u^2 v(t)+o(x^2).
\end{equation}
The upper bound follows at once from \eqref{eq:penaltybound}.
For the other direction we would like to take the measure
of density $e^{uA}\psi_t$ with $A z^k=2|k|z^k$ as in
Section~\ref{sec:price}. This need not be positive. It
suffices to retain the positive part of its linear
approximation.

Write $\psi=\psi_t$, $K=e^{-uA}$ and $f=\psi+uA\psi$.
For any real $g\ge0$ in $L^2$,
\[
             e^{\Delta_u(t)}\ge 2(\psi,g)-(g,Kg)
\]
by \eqref{eq:dual} and completing the square. We have
$\|A^2\psi\|_2\ll t$, since $A^2\psi=-4\partial_\theta^2\psi$
and
\[
 \psi(e^{\ii\theta})\asymp t^{1/4}
                \exp(-t(1-\cos\theta)/2),\qquad |\theta|\le\pi .
\]
In particular $\||\theta|^j\psi\|_2\ll_j t^{-j/2}$ for $j\ge0$.
By the scalar Taylor bounds for $(1+y)e^{-y}$ and
$(1+y)^2e^{-y}$ on $y\ge0$,
\[
 \|Kf-\psi\|_2\ll x^2,\qquad
 2(\psi,f)-(f,Kf)=1+u b(t)+\half u^2\mu(t)+O(x^3).
\]
Here $(1+y)^2e^{-y}=1+y-y^2/2+O(y^3)$, and the third
spectral moment is $O(t^{3/2})$ by Cauchy--Schwarz.

We claim $\|f_-\|_2=o(x)$, where $f_-=\max(-f,0)$.
In fact $\|A\psi\|_\infty\ll t^{3/4}$ by summing the
Fourier coefficients using the recurrence before
\eqref{eq:spectralmoment}. More explicitly,
$\sum_{k\ge1} k I_k(w)=w(I_0(w)+I_1(w))/2$.
Hence $f$ is positive on $|\theta|\le M/\sqrt t$ for any
fixed $M$ when $x$ is sufficiently small in terms of $M$.
Outside this arc,
\[
 \|f_-\|_2\ll (x/M)\|(1-z)A\psi\|_2\ll x/M .
\]
Indeed the commutator of $A$ with multiplication by $z$ has
norm at most two by the Fourier multipliers. Also
$\|A((1-z)\psi)\|_2=2\|\partial_\theta((1-z)\psi)\|_2\ll1$
by the moment bounds. This proves the claim.
Taking $g=f+f_-$ now changes the quadratic expression at $f$
by $2(\psi-Kf,f_-)-(f_-,Kf_-)=o(x^2)$ since $K$ is a
contraction. Taking logarithms gives \eqref{eq:uniformexpand}.

For fixed small $\eta>0$ integrate \eqref{eq:uniformexpand}
over $1\le t\le\eta^2/u^2$ against $t^{-2}\dd t$. Since
$v(t)/t\to1-2/\pi$ by the formula with $U$ above, the
quadratic term gives the stated logarithm. On $0<t<1$
the error from the linear term integrates to $O(u^2)$ by
\eqref{eq:negative} and \eqref{eq:penaltybound}. On
$t>\eta^2/u^2$ the integrals of both $\Delta_u$ and
$u b$ are $O_\eta(u^2)$ by \eqref{eq:penaltybound} and
\eqref{eq:bmu}. Letting $\eta\downarrow0$ after $u$ proves
\eqref{eq:singular}.

\subsection{A comparison independent of $s$}

To prove $\chi_s<\chi_*$ it suffices to take $0<u<5/7$,
as $\chi_*>0.70$ by the lower bound on $\lambda_*$
verified below. Write
\begin{equation}\label{eq:partialG}
 J=-\log(1-2\chi_* u),\qquad
 G(r)=\frac{\Delta_u(r)}r+\int_0^r\Delta_u(t)\frac{\dd t}{t^2}.
\end{equation}
Here and in using $J$ we take $2\chi_*u<1$, the remaining
case being immediate. By definition $\Gamma(u)\le J$.
It suffices to prove $G(r)\le Jm(r)$ for all $r>0$. This
gives, by Tonelli's theorem,
\begin{align*}
 K_s(u)-C_s
 &=(1+\beta)\int_0^\infty \Delta_u(t)t^{-2-\beta}\,\dd t\\
 &=\beta\int_0^\infty G(r)r^{-1-\beta}\,\dd r\le\beta J C_s .
\end{align*}
Consequently $R_s(u)\ge(1+\beta J)^{-1/\beta}>e^{-J}$.
Use the existence of the maximum in \eqref{eq:chi}.

For $r>0$ put
\[
 A(r)=\int_0^r\frac{b(t)}{t^2}\,\dd t,\quad
 B(r)=\int_0^r\frac{m(t)}t\,\dd t,\quad
 C(r)=\int_0^r\frac{b(t)^2}{t^2}\,\dd t,\qquad V(r)=B(r)-C(r).
\]
These letters denote functions of $r$ only in this appendix.
The following finite bounds are verified below. Define
\[
 A_*=\frac{A(r)+b(r)/r}{m(r)},\quad
 B_*=\frac{B(r)+m(r)}{m(r)},\quad
 V_*=\frac{V(r)+m(r)-b(r)^2/r}{m(r)} .
\]
We use the upper bounds
\begin{equation}\label{eq:boundtable}
\begin{array}{c|rrr}
 r&A_*&B_*&V_*\\ \hline
 (0,4]&1.14&2.7&2.1\\
 (4,16]&1.245&3.82&2.16\\
 (16,36]&1.29&4.57&2.41\\
 (36,64]&1.314&5.12&2.60
\end{array}
\end{equation}
and
\begin{equation}\label{eq:at64}
 F=A(64)+2c/8<1.4028,\qquad B(64)<4.08,\qquad V(64)<2.204 .
\end{equation}
Also $A(64)>1.203$. For $49/25\le T\le64$, with
$u=T^{-1/2}$, write
\begin{align*}
 J_a(u)&=\sum_{j=1}^6 a^j u^{j-1}/j,\\
 U_0&=(1+0.74u^2)A(T)+u\big(1.505+(V(T)+0.36u^2 B(T))/2\big).
\end{align*}
For $49/25\le T\le36$ we have
\begin{equation}\label{eq:compactG}
       J_{1.4}-U_0>0.01,\qquad (1-u^2)J_{1.4}+u/2-U_0>0.01 .
\end{equation}

For $36\le T\le64$ we have $J_{1.42}-U_0>0.01$.

\subsection{Two inequalities at large arguments}

For all $t>0$ we have
\begin{equation}\label{eq:thirdlower}
 m(t)>1-2/(3t),\qquad
 b(t)\ge0.797\sqrt t\,(1-4/(3t)).
\end{equation}
Indeed $(m(t)/t)'<0$ and \eqref{eq:mODE} imply
$m(t)>(\sqrt{1+t^2}-1)/t$. This suffices up to $4/3$.
Thereafter at a possible first contact \eqref{eq:mODE} gives
$m'-2/(3t^2)=(3t-4)/(9t^2)>0$. For the second, $U'/U=(1-m)^2/m$ for
the function in the proof of \eqref{eq:bmu}. Integrating
to infinity gives $U(x)\ge(1-2/(3x))^{2/3}$ for $x>2/3$.
For $t>4/3$ we also have $m(t)^2>1-4/(3t)$. Hence
\[
 \frac{b(t)}{\sqrt t}
     =\sqrt{\frac{2m(t)}{\pi}}\frac{U(t/2)}{\sqrt{U(t)}}
     \ge \sqrt{\frac2\pi}(1-4/(3t))^{11/12}.
\]
This proves \eqref{eq:thirdlower}, the smaller $t$ being
immediate. In particular
\[
 1.203+0.797(1/4-8/(9\cdot512))<2\lambda_*
                  = A(\infty)\le F<1.4028 .
\]
We also have $\lambda_s<\lambda_*$.
Indeed $A_*<2\lambda_*$ up to 64 by \eqref{eq:boundtable}.
Beyond 64, $b(t)>0.78\sqrt t$ for $t\ge r$ gives
\[
 A(\infty)-A(r)-b(r)/r>(1.56-c)/\sqrt r>
                          2\lambda_*(1-m(r)).
\]
Thus $A(r)+b(r)/r<2\lambda_*m(r)$ everywhere. Integrate
against $\beta r^{-1-\beta}\dd r$ as for \eqref{eq:partialG}.

\subsection{An upper bound at the limiting abscissa}

First prove $\chi_*<0.71$. Write $J'=-\log(1-1.42u)$,
taking $0<u<1/1.42$. Integrating the two branches in
\eqref{eq:penaltybound} gives
\begin{equation}\label{eq:pastT}
 \Gamma(u)/u\le P A(T)+u\big(1.505+(Q B(T)-C(T))/2\big).
\end{equation}
Here $1.505=0.919+1/2+2\cdot0.043$. For $T\le64$ the right
side is at most $U_0<J_{1.42}\le J'/u$ by the finite bounds.
It remains to consider $T\ge64$. In $H(t)$ on $[64,T]$
replace $b(t)$ by $c\sqrt t$ and $\mu(t)$ by $t$.
This gives an upper bound since $P-u c\sqrt t>0$. Put
\begin{align*}
 W={}&PF+u(1.505-2cP)+\frac u2\big[V(64)+(1-c^2)\log(T/64)\\
 &\hspace{44mm}+(Q-1)(B(64)+\log(T/64))\big].
\end{align*}
Thus $\Gamma(u)/u\le W$ and for $0<u\le1/8$,
\begin{equation}\label{eq:lastG}
 W\le1.40285+u(0.257+0.3632\log(1/u))+0.946u^2<J'/u .
\end{equation}
For the first bound use \eqref{eq:at64}, \eqref{eq:PQ} with
the smaller coefficients, $B(64)<\log64$ and $\log8>2.079$.
The term $u^3(0.34\log(1/u)-1.064)$ is at most $0.0055u^2$.
For the second use $J'/u\ge1.42+1.008u+0.954u^2$ and
$u(0.3632\log(1/u)-0.751)<0.017$. These two scalar bounds
follow from $\max_{u>0}u(v\log(1/u)-a)=v e^{-1-a/v}$ for
$v>0$. For example use the exponential series through degree
12 as a lower bound on $e^{1+a/v}$ in both cases.

The positive maximizer now gives $\chi_*<0.71$.

\subsection{Proof of the comparison at finite upper limits}

First let $r\le\min(T,64)$. From \eqref{eq:penaltybound}
and the monotonicity of $m$,
\[
 \frac{G(r)}{u m(r)}
 \le A_*+\frac u2 V_*+u^2(0.74 A_*+0.129\sqrt r)+0.18u^3 B_* .
\]
Here $0.129$ comes from the endpoint and
$\int_0^r t^{-1/2}\dd t=2\sqrt r$. By \eqref{eq:boundtable}
the bound is strictly less than
$1.4+0.98u+0.914u^2+0.96u^3\le J/u$.
To check, bound $\sqrt r$ by the square root of the right
endpoint. Substitute $u=u_0 z/(1+z)$ with
$u_0=5/7,1/2,1/4,1/6$ in the four rows, as permitted by
$r\le T$. The difference times $(1+z)^3$ has all four
coefficients greater than $0.002$ in each row.

If $r>T$ and $T\le36$, the second branch in
\eqref{eq:penaltybound} gives as in \eqref{eq:pastT}
\[
                 G(r)/u\le U_0-1/(2ur).
\]
Compare with $(1-1/r)J_{1.4}$ by \eqref{eq:compactG}
at $1/r=0,u^2$ and use linearity and \eqref{eq:thirdlower}.

For the other cases we use the actual penalty in the tail.
It suffices to show that $\Gamma(u)-G(r)\ge(1-m(r))J$.
If $r>T$ and $T\ge36$, we have $u\le1/6$ and $J<0.28$,
since $\chi_*<0.71$. By \eqref{eq:largeL} and \eqref{eq:mODE},
\[
            \Gamma(u)-G(r)=
                 \int_r^\infty (1-m(t))\frac{\dd t}t
                  \ge 1/(2r)>(1-m(r))J.
\]

Finally suppose $64\le r\le T$. Put $x=u\sqrt r\le1$.
Here $u\le1/8$ and $J<1.6u$. On $t\ge T$ we have
\[
 \Delta_u(t)=t-l(t)+\log\tanh u\ge0.90+\half\log(t/T).
\]
Indeed $e^{-t}I_0(t)\sqrt{2\pi t}\le(1-2/(3t))^{-1/2}$
by $U(t)\le1$ and \eqref{eq:thirdlower}, while
$\tanh u\ge u-u^3/3$. On $r\le t\le T$ use
\eqref{eq:negative} with $b(t)\ge0.78\sqrt t$, $\mu(t)\le t$.
At $r$ itself, \eqref{eq:penaltybound} gives
$\Delta_u(r)\le0.807x+0.19x^2+0.043x^3$ by increasing
$b(r),\mu(r)$ to $c\sqrt r,r$ as in the proof of
\eqref{eq:lastG}. Thus
\begin{align}
 r(\Gamma(u)-G(r))
 &\ge1.56 x(1-x)+x^2\log x+1.4x^2-\Delta_u(r)\notag\\
 &\ge x(0.753+x\log x-0.393x)>0.20x .\label{eq:tailmargin}
\end{align}
For the last step use $e^{-0.607}<0.55$. This is more than
$r(1-m(r))J\le2J/3$ since $x\ge8u$. This proves the claim
after \eqref{eq:partialG}.

\subsection{Reproducing the finite bounds}

Here is one rational calculation of \eqref{eq:boundtable}--%
\eqref{eq:compactG}. Use mesh $1/2048$ on $[0,64]$. At its
endpoints evaluate bounds for
\[
                 h(t)=b(t)/t^2,\qquad k(t)=m(t)/t
\]
by the averages in \eqref{eq:seriesweights}, using the limits
at zero. Sum indices $0$ to $80$ inclusive. An upper bound
for the omitted terms in each numerator and denominator is
one quarter of the last unweighted term $(t/2)^{160}/(80!)^2$,
as the subsequent ratios of the unweighted terms are at most
$(32/81)^2<1/5$. For a lower ratio add the tail bound only
in the denominator, and for an upper ratio only in the
numerator.

On each step $[a,r]$ increase the upper sums for $A,B$ by
$(r-a)h(a),(r-a)k(a)$, the lower sum for $A$ by $(r-a)h(r)$
and the lower sum for $C$ by
$(r-a)a^2h(r)^2$. In these instructions always take bounds
in the direction indicated by the inequality. On $0<t\le1/4$
use $k(t)>0.49$, $h(t)\le1/4$ and $k(t)\le1/2$. On each
later step use the following upper bounds in the three columns,
with $m(a)=a k(a)$ and $m(r)=r k(r)$,
\[
 \frac{A(r)+r h(a)}{m(a)},\qquad
 \frac{B(r)+m(r)}{m(a)},\qquad
 \frac{B(r)+m(r)-C(a)-a^3 h(r)^2}{m(a)} .
\]
These enclose the entire step by monotonicity of $h,k,m$.
For $T\in[a,r]\cap[49/25,64]$ use $r^{-1/2}\le u\le a^{-1/2}$
with lower and upper endpoints rounded outwards to multiples
of $10^{-10}$ by integer squaring. In $U_0$ use upper
$u,A(r),B(r)$ and lower $C(a)$ after expanding $V$.
For $J_{1.4},J_{1.42}$ and $u/2$ use lower $u$, for $1-u^2$ use upper $u$.

For comparison, rounding the resulting upper bounds up
and gaps down gives
\[
\begin{array}{c|rrr}
 & A_* & B_* & V_*\\ \hline
 {[1/4,4]}&1.126&2.653&2.000\\
 {[4,16]}&1.240&3.804&2.136\\
 {[16,36]}&1.287&4.559&2.396\\
 {[36,64]}&1.313&5.110&2.592\\ \hline
 & F & B(64) & V(64)\\
 &1.40267&4.07751&2.20264
\end{array}
\]
and the lower sum for $A(64)$ exceeds $1.20304$.
The two gaps in \eqref{eq:compactG} exceed $0.0136$ and
$0.0517$, and the gap for $J_{1.42}$ on $36\le T\le64$
exceeds $0.0189$. This verifies the finite bounds.

\subsection{A shorter interval up to $s=3/4$}

We strengthen the conclusion to
\begin{equation}\label{eq:threefifths}
                \chi_s<3/5\qquad(1/2<s\le3/4).
\end{equation}
The comparison in \eqref{eq:partialG} allows $\beta$ to be
arbitrarily small. Here $\beta\ge1/3$, so we can keep a
power of $t$ in the integrals. This reduces the effect of
the range where a single value of $H$ is most expensive.

For $0<u<5/6$ put $J'=3((1-1.2u)^{-1/3}-1)$ and write
\[
 \begin{split}
 G_1(r)&=r^{-4/3}H(r)+\frac43\int_0^r H(t)t^{-7/3}\,\dd t,\\
 M(r)&=r^{-1/3}m(r)+\frac13\int_0^r m(t)t^{-4/3}\,\dd t .
 \end{split}
\]
We shall prove $G_1(r)<J'M(r)$ for $r>0$, with strict
inequality also in the limit at infinity. If $\beta>1/3$, integrate
against $(\beta-1/3)r^{-1-(\beta-1/3)}\dd r$ as in
\eqref{eq:partialG}. For $\beta=1/3$ use the limit at
infinity. In either case $K_s(u)-C_s<\beta C_s J'$.
Since $((1-1.2u)^{-\beta}-1)/\beta$ increases with $\beta$,
this gives $R_s(u)>1-1.2u$, as required.

Denote by $A_1,B_1,C_1,E_1$ the integrals from zero to $r$
of $b,\mu,b^2,\mu^{3/2}$ respectively against $t^{-7/3}\dd t$.
For any of these integrals $F_1$ of $f$ write
\[
         F^\circ=\frac{\frac43 F_1(r)+r^{-4/3}f(r)}{M(r)} .
\]
The following are upper bounds. The variable in the first
column is $x=r^{1/3}$.
\begin{equation}\label{eq:thirdtable}
\begin{array}{c|rrrr|c}
 x&A^\circ&B^\circ&B^\circ-C^\circ&E^\circ&
                         u\ \text{if } r\le T\\\hline
 (0,2]&1.12&2.71&2.05&3.6&5/6\\
 (2,3]&1.15&3.11&2.06&6.1&0.36\\
 (3,4]&1.16&3.33&2.14&8.3&0.20
\end{array}
\end{equation}
For $r\le\min(T,64)$, using the first four bounds
$a_1,b_1,v_1,e_1$ in the applicable row gives
\begin{align*}
 \frac{G_1(r)}{u M(r)}
 &\le a_1+\frac{v_1}2u+(0.77a_1+0.043 e_1)u^2+0.185 b_1u^3\\
 &<1.2+0.96u+0.896u^2+0.896u^3\le J'/u .
\end{align*}
For the strict inequality substitute $u=u_{\max}z/(1+z)$
with $u_{\max}$ in the last column. The difference times
$(1+z)^3$ has four positive coefficients in each row.

\subsection{The remaining ranges for the improved bound}

We may increase $H$ in its first branch on $64\le t\le T$
by replacing $b(t)$ with $c\sqrt t$ and $\mu(t)$ with $t$,
as before. Denote by $\wt G_1$ the expression with this
replacement. When forming the integrals of $b,\mu,b^2$ over
the whole half-line we use these replacements for $t\ge64$,
including when $t>T$. Write $\wt A_1,\wt B_1,\wt C_1$ for
the resulting integrals up to infinity. We use
\begin{equation}\label{eq:thirddata}
 \wt A_1<0.966,\qquad 3.29<B_1(\infty)\le\wt B_1<3.30,
                     \qquad \wt C_1>1.32 .
\end{equation}
For $r>T$ we claim that
\begin{align}
 \wt G_1(r)&=\wt G_1(\infty)-\tfrac38 r^{-4/3}
                  \le W_1-\tfrac38 r^{-4/3},\label{eq:W1}\\
 W_1&=1.288 u+1.32u^2+0.992u^3+0.814u^4-0.34u^{8/3}.\notag
\end{align}
Indeed integration of the logarithmic branch contributes
$1.294u^{8/3}$ at infinity. In the first branch the cubic
term contributes at most $8\cdot0.043u^{8/3}$ since
$\mu(t)\le t$. For the two other terms first integrate over
the whole half-line with the replacements, obtaining at most
\[
       \tfrac43(0.966 P u+\half u^2(3.30 Q-1.32)).
\]
Then subtract the tail above $T$ using \eqref{eq:thirdlower}
and $b(t)^2\le c^2 t$, which also hold with the replacements
for $b,\mu$ in the corresponding bounds. The resulting
coefficient of $u^{8/3}$ is at most
\[
 1.638-\tfrac43 P\cdot0.797(6/5-8u^2/11)
           -2(Q-c^2)+\tfrac13 Q u^2\le-0.34 .
\]
For the last step use the lower bounds $P\ge1+2u^2/3$,
$Q\ge1+u^2/3$ on the negative terms and the upper bound
$Q\le1+0.37u^2$ on the last. The resulting quadratic in
$u^2$ is convex, so check zero and $25/36$. This proves
\eqref{eq:W1}.

Since $M'(r)=r^{-1/3}m'(r)$, \eqref{eq:thirdlower} gives
$M(r)\ge3.29/3-(2/3)r^{-4/3}$. By linearity in $r^{-4/3}$
we need just two inequalities
\begin{equation}\label{eq:thirdpoly}
     W_1-\tfrac38 i u^{8/3}<
          (3.29-2 i u^{8/3})J'/3 \qquad(i=0,1).
\end{equation}
Here is an exact polynomial check. Put $u=z^3$,
$B_i=3.29-2i z^8$ and $A_i=W_1-3i z^8/8$. Form
\[
 P_i(z)=\big(B_i^3-(1-1.2z^3)(B_i+A_i)^3\big)/z^3 .
\]
Both polynomials have degree 36. For $j=0,1,2,3$ all 37
coefficients of
\[
 (1+v)^{36}P_i\left(\frac{j+(j+1)v}{4(1+v)}\right)
\]
are positive. To reproduce the signs substitute by Horner's
rule, multiplying each successive coefficient by the
corresponding power of $1+v$ when clearing denominators.
The minima after dividing coefficient $k$ by $\binom{36}{k}$
exceed $0.013$ and $0.387$ respectively across the four
pieces. This proves \eqref{eq:thirdpoly} by taking cube roots.

If $64\le r\le T$, the derivative of $\wt G_1(r)$ in the
interior is at least $0.399 u r^{-11/6}$, by differentiating
the replaced first branch. This exceeds the derivative of
$(3.29/3-(2/3)r^{-4/3})J'$ since $u\le1/8$ and $J'/u<1.4$.
At $T$ from the left,
\[
 \wt G_1(T)-\wt G_1(\infty)=
      u^{8/3}\big(Pc+\half(Q-c^2)+0.043-1.294\big)
                              <-0.24u^{8/3}.
\]
This is enough by \eqref{eq:thirdpoly} at $i=0$, since
$2J'/3<0.12$. The comparison is now complete.

\subsection{Checking the integrals in the improved bound}

Use the same $h,k$ and series bounds as for
\eqref{eq:boundtable}. In the variable $x=r^{1/3}$ the four
integrands for $A_1,B_1,C_1,E_1$ are
\[
        3x h(x^3),\quad 3x k(x^3),\quad
        3x^7 h(x^3)^2,\quad 3x^4 k(x^3)^{3/2}.
\]
On $[0,4]$ take steps of length $1/1024$. Integrate the
powers of $x$ exactly, using the left endpoint for upper
bounds on $h,k$ and the right endpoint for lower bounds.
Round square roots upwards with error at most $10^{-10}$.
The endpoint terms $r^{-4/3}f(r)$ are respectively
$x^2h,x^2k,x^8 h^2,x^5 k^{3/2}$ with $h,k$ evaluated at
$x^3$, and $M=x^2 k+B_1/3$. On a step use these expressions
with every factor bounded separately, using the full step
in an upper integral and stopping before the step in a lower
integral. For $x\le1/2$ simply use $h\le1/4$ and
$0.49<k\le1/2$ under the integrals and in the endpoint
terms. On the rest of each row in \eqref{eq:thirdtable},
the resulting four upper bounds, rounded upwards, are
\[
          \begin{array}{rrrr}
          1.117&2.698&2.007&3.557\\
          1.149&3.107&2.059&6.064\\
          1.1598&3.3251&2.135&8.233 .
          \end{array}
\]
For \eqref{eq:thirddata}, add $6c/(5\cdot32)$ to $A_1(64)$
and $3/4$ to $B_1(64)$ for upper bounds. For lower bounds
add $3/4-1/512$ to $B_1(64)$ by \eqref{eq:thirdlower}
and $3c^2/4$ to $C_1(64)$ for the replaced integral.
The resulting bounds are respectively $0.96512,3.2983$ from
above and $3.294,1.333$ from below.

For the actual $A_1(\infty)$ add
$0.797(6/(5\cdot32)-8/(11\cdot2048))$ to the lower
sum for $A_1(64)$ by \eqref{eq:thirdlower}, obtaining a
lower bound greater than $0.9637$. Thus \eqref{eq:chi}
at $\beta=1/3$ gives
\[
           0.584<\lambda_{3/4}
                 =\frac{2A_1(\infty)}{B_1(\infty)}<0.586 .
\]

\section{A comparison using only the modulus}\label{sec:radial}

Here and in the remaining appendices we give a second way
to bound the degree. Its advantage is a short analytic
estimate depending on $s$ which is sharp in the limit
$s\downarrow1/2$. It also shows what one can gain by
choosing the roots of a polynomial in the squared modulus
instead of taking a single power. The particular functions
of a modulus used here will be called radial tests.

On a short band the amplitudes of the primes are almost equal.
Consider, therefore, the mean of $n$ independent uniform points
of the circle. If its modulus is near $x$, the probability cost
per point is
\begin{equation}\label{eq:circle}
 j(x)=\sup_{t\ge0}\{tx-l(t)\},\qquad
            l(t)=\log I_0(t),\quad m(t)=l'(t).
\end{equation}
We will verify the probability assertion when we use it.
The variance under exponential tilting is $l''(t)>0$.
The tilted real part tends to 1 as $t\to\infty$, by comparing
the integral away from 1 with that in a smaller neighbourhood.
Thus $m$ maps $[0,\infty)$ onto $[0,1)$, and
\[
        h(x)=j'(x)=m^{-1}(x),\qquad j(0)=h(0)=0 .
\]
We put $j(1)=+\infty$, since $e^{-t}I_0(t)\to0$.

To test an excursion with little loss in the exponent we want
a positive polynomial $W(x^2)$ whose logarithm is close to
$n j(x)$ up to a radius $b$, and stays below that profile
farther out, to leading order. The question is how much degree
this requires. The degree in the variable $x^2$ will be about
$n a(b)$, where
\begin{equation}\label{eq:ab}
 a(b)=\frac1\pi\int_0^b\frac{x h(x)}{\sqrt{b^2-x^2}}\,\dd x
     =\frac1\pi\int_0^b\sqrt{b^2-x^2}\,h'(x)\,\dd x,\quad 0<b<1.
\end{equation}
Set $a(0)=0$. The second identity is integration by parts.
This is the classical Mhaskar--Rakhmanov--Saff equation
\cite[(3.5)]{LubSurvey} for the even field $j(|x|)$, with
degree per unit scale $2a(b)$ in $x$. Only the field on
$[-b,b]$ occurs in that equation. We give the construction,
including bounds suitable for \eqref{eq:laurent}.

\subsection{The logarithmic profile}

The function $a$ is strictly increasing, $a(b)\asymp b^2$
near zero, and $a(1-)=\infty$. For the last claim integrate
the derivative of $\sin\theta\,e^{t\cos\theta}$ over the circle
to get
\begin{equation}\label{eq:riccati}
 m'=1-m/t-m^2,\qquad h'=\frac{h}{h(1-x^2)-x}.
\end{equation}
Thus $h(x)>x/(1-x^2)$ for $0<x<1$, which suffices in
\eqref{eq:ab}. Differentiating the second expression there gives
\begin{equation}\label{eq:aprime}
      a'(b)=\frac b\pi\int_0^b\frac{h'(x)}{\sqrt{b^2-x^2}}\,\dd x.
\end{equation}
For $0\le b<1$ define the profile at $x\ge0$ by
\begin{equation}\label{eq:Fb}
    F_b(x)=2\int_0^{\min(x,b)}\ach(x/v)\,\dd a(v).
\end{equation}
It is continuous, including at zero, and satisfies
\begin{equation}\label{eq:contact}
       F_b(x)\le j(x)\quad(0\le x\le1),\qquad
       F_b(x)=j(x)\quad(0\le x\le b).
\end{equation}
Indeed use $\ach(x/v)=\int_v^x(r^2-v^2)^{-1/2}\dd r$
for $x\ge v$. With no cutoff before $x<1$, insert
\eqref{eq:aprime} and use Tonelli's theorem and
\[
 \int_y^r\frac{2v\,\dd v}{\sqrt{r^2-v^2}\sqrt{v^2-y^2}}=\pi
 \qquad (0\le y<r).
\]
The result is $\int_0^x h(r)\dd r=j(x)$. The cutoff discards
only positive terms.

\begin{lem}\label{lem:polynomial}
For fixed $0\le b<1$ and real $n\to\infty$ there are real
polynomials $W_{n,b}$ positive on the real axis, of degree
at most $n a(b)$ and with sum of absolute coefficients
$e^{O_b(n)}$ or less, such that locally uniformly for $x\ge0$,
\begin{equation}\label{eq:Wprofile}
                 n^{-1}\log W_{n,b}(x^2)=F_b(x)+o(1).
\end{equation}
\end{lem}

\begin{proof}
For $b=0$ take the constant one. Otherwise mix the arcsine
laws on $[-v,v]$ with mixing measure $\dd a(v)/a(b)$ on
$(0,b)$. Denote the resulting probability by $\nu$. It has
bounded density, since $a'(v)\ll_b v$ and
$\int_{|y|}^b v(v^2-y^2)^{-1/2}\dd v\le b$.
For a power field this mixture after rescaling is the Ullman
distribution, see \cite[pp.~5, 7--8]{LubPX} for the density
and the corresponding equilibrium equations.

For $x\ge0$ the arcsine potential is
\[
 \int_0^\pi\log|x-v\cos\theta|\frac{\dd\theta}\pi
      =\log(v/2)+
      \begin{cases}\ach(x/v)&x>v,\\0&x\le v.\end{cases}
\]
Factor the quadratic in $e^{\ii\theta}$ and use the mean of
$\log|e^{\ii\theta}-z|$ on the circle, namely $\log^+|z|$.
By symmetry, integrating $\log|x^2-y^2|$ in $y$ gives twice
the potential. This suggests the following choice. Put
$k=\lfloor n a(b)/2\rfloor$, take the quantiles $y_i$ of
$\nu$ at $(i-1/2)/k$ for $1\le i\le k$, and set
\[
 W_{n,b}(z)=\exp\left(-2n\int_0^b\log(v/2)\dd a(v)\right)
              \prod_{i=1}^k\big((z-y_i^2)^2+n^{-2}\big).
\]
The normalization is finite. The bounds on coefficients and
degree follow at once.

For bounded $x$ the variation on $[-b,b]$ of
$\log((x^2-y^2)^2+n^{-2})$ is $O_b(\log n)$ with the bound
on $x$ fixed, by splitting at $0,\pm x$. The quantiles
therefore give an error $O_b((\log n)/k)$ in its average.
The regularization changes the integral of $2\log|x^2-y^2|$
by $o(1)$ uniformly. Indeed
$\nu\{|x^2-y^2|\le t\}\ll_b\sqrt t$ by the density bound.
On this set at $t=n^{-1/2}$ integrate the logarithmic
singularity using this estimate, at cost $O_b(n^{-1/4}\log n)$.
Off the set the error is $O(1/n)$. The potential formula and
$2k/n\to a(b)$ give \eqref{eq:Wprofile}.
\end{proof}

\subsection{Testing a group and putting mass at one point}

For a subinterval $D$ of length $w_D>0$ in the band write
\[
 k_D=\#\{p:p/B\in D\},\qquad
 S_D=\frac1{k_D}\sum_{p/B\in D} f(p),\qquad k_D\sim w_D N .
\]
Use the same notation at an ordinate $t$ by replacing $f(p)$
by $p^{-\ii t}$. We use disjoint intervals throughout, assigning
any common endpoint to just one. For fixed $0\le b<1$ let
$W_D=W_{k_D,b}(|S_D|^2)$ from Lemma~\ref{lem:polynomial}.
Then
\begin{equation}\label{eq:Wupper}
                 \limsup\frac1{k_D}\log\EE W_D\le0.
\end{equation}
To see this, a closed set of values of $S_D$ has upper
probability exponent, in units of $k_D$, at most the negative
infimum of $j(|z|)$ on the set. Indeed at each $z$ in the
closed unit disk apply Markov's inequality in its direction,
using $\EE\exp(t k_D\Re S_D)=\exp(k_D l(t))$ and rotational
symmetry. Choose a finite $t$ giving any strict lower
approximation to $j(|z|)$, valid also in a neighbourhood.
Use compactness, including at $|z|=1$ where arbitrarily large
bounds are available. Applying this argument in neighbourhoods
where $F_b$ varies by at most a prescribed tolerance proves
\eqref{eq:Wupper} by \eqref{eq:contact} and \eqref{eq:Wprofile}.

For $z_0$ with $|z_0|=b$ and $\delta>0$ fixed multiply $W_D$ by
\begin{equation}\label{eq:bump}
           (1-|S_D-z_0|^2/8)^{\lfloor\delta k_D\rfloor}
\end{equation}
and call the product $W_D^*$. It satisfies
\begin{equation}\label{eq:bumpmean}
 \EE W_D^*=\exp(o(k_D)),\qquad
 \EE W_D^* |S_D-z_0|^2=o(\EE W_D^*).
\end{equation}
For a lower bound in the first assertion tilt the $k_D$
circle variables independently by density proportional to
$\exp(h(b)\Re(e^{-\ii\theta} f(p)))$ with $e^{\ii\theta}b=z_0$.
Under this law $S_D\to z_0$ in probability, by its mean
and variance. In an arbitrarily small fixed neighbourhood of
$z_0$, the logarithm of the density of the new law relative to
the old, divided by $k_D$, is arbitrarily close to $j(b)$.
The same holds for the normalized logarithm of $W_D^*$.
This proves the lower bound. Outside any such neighbourhood
\eqref{eq:bump} is exponentially small, so \eqref{eq:Wupper}
gives the second assertion as well.

\section{Degree allocation for radial tests}\label{sec:radprice}

A large sum of phases can be produced by a moderate excess
in many groups or by a larger excess in a few. We can adapt
the polynomial to either configuration. Only a finite family
of polynomials will be needed at any fixed accuracy.

\subsection{The cost of another degree}

At a fixed $0<x\le1$ the gain $F_b(x)$ as a function of $a(b)$
is concave. By \eqref{eq:Fb} its derivative is $2\ach(x/b)$
for $0<b<x$ and zero for $b>x$. Charge $2u>0$ per unit of
degree. The best net gain is attained at $b=x\sech u$ and equals
\begin{equation}\label{eq:fu}
 f_u(x)=\max_{0\le b<1}(F_b(x)-2u a(b))
                  =2\int_u^\infty a(x\sech v)\,\dd v.
\end{equation}
To obtain the integral, write $\ach(x/b)-u$ as the length of
$\{v>u:b<x\sech v\}$ when $b<x\sech u$ and integrate in $b$.
The formula holds also at $x=0$. Set $f_0=j$, the increasing
limit as $u\downarrow0$ by \eqref{eq:contact} and monotone
convergence, including at $x=1$.

Let $w_i>0$ and $0\le x_i\le1$ be a finite list of sizes and
observed moduli. For any $d>0$,
\begin{equation}\label{eq:radallocate}
 \cG_d(\mathbf x)=
 \max_{\substack{0\le b_i<1\\ \sum w_i a(b_i)\le d}}
 \sum_i w_i F_{b_i}(x_i)
 =\min_{u\ge0}\left(2ud+\sum_i w_i f_u(x_i)\right).
\end{equation}
Each choice on the left gives at most each quantity on the
right. If $\sum_i w_i a(x_i)\le d$, take $b_i=x_i$ and $u=0$.
Otherwise choose $u>0$ by
$\sum_i w_i a(x_i\sech u)=d$ and put $b_i=x_i\sech u$.
Continuity and $a(1-)=\infty$ justify this choice even if some
$x_i=1$. The two sides then agree.

\subsection{A condition on the length}

To express the answer without the partition, let
\begin{align}
 \bar L_u(t)&=\max_{0\le x\le1}\{tx-f_u(x)\},\qquad
 \bar K_s(u)=\int_0^\infty \bar L_u(y^{-s})\,\dd y,\label{eq:radKu}\\
 \bar R_s(u)&=\left(\frac{C_s}{\bar K_s(u)}\right)^{s/(1-s)},
                                                     \label{eq:radratio}\\
 \bar\chi_s&=\sup_{u>0}\frac{1-\bar R_s(u)}{2u}.\label{eq:radchi}
\end{align}
Thus $\bar L_0=l$ on $[0,\infty)$ and $\bar K_s(0)=C_s$.
On bounded $u$-intervals, $f_u(x)\gg x^2$ by \eqref{eq:fu}
and \eqref{eq:ab}. Hence $0\le \bar L_u(t)\ll\min(t,t^2)$ for
$t\ge0$ and $\bar K_s$ is finite and continuous. For continuity
at zero, take convergent subsequences of maximizers and use
$f_u\ge f_\delta$ for $0<u<\delta$ before letting
$\delta\downarrow0$. This proves convergence of $\bar L_u$ also
when a limiting endpoint might be 1. Dominated convergence
applies in the integral. For $t>0$, testing at $x=m(t)$ shows
$\bar L_u(t)>l(t)$ if $u>0$. In particular $\bar\chi_s>0$. We now compare this coefficient with \eqref{eq:chi}.

\subsection{Comparison with the circle problem}

\begin{prop}\label{prop:radial}
For every $u>0$, $L_u(t)\le\bar L_u(t)$, strictly for all
sufficiently large $t$. Consequently
$R_s(u)>\bar R_s(u)$ and $\chi_s<\bar\chi_s$.
\end{prop}

\begin{proof}
Let $S$ be the average of $n$ phases. The polynomial
$W_{n,b}(|S|^2)$ is a squared modulus $|A_b|^2$. Indeed
choose one of the two conjugate factors in each quadratic
in its construction. Each monomial of $A_b$ has total
absolute degree at most $2\lfloor n a(b)/2\rfloor\le n a(b)$.
For fixed $t,u>0$ and $\eps>0$, a finite choice of $b$ gives
\[
 \sum_b e^{-2un a(b)} W_{n,b}(|S|^2)
       \ge \exp\{n(t\Re S-\bar L_u(t)-\eps)\}
\]
for all phases and all large $n$. In fact for each $x=|S|$
take $b=x\sech u$. Then $F_b(x)-2u a(b)=f_u(x)\ge
tx-\bar L_u(t)$. Use continuity for a neighbourhood of $x$,
compactness and \eqref{eq:Wprofile}. For the vector with
entries $e^{-un a(b)} A_b$ the squared norm with weights
$e^{2u(k^++k^-)}$ is at most $e^{o(n)}$ by \eqref{eq:Wupper}.
Apply the product conclusion of Lemma~\ref{lem:obstacle}
to conclude $L_u(t)\le\bar L_u(t)+\eps$.

To see strictness for large $t$, let $b_0(x)=x+x/(1-x^2)$.
One has $h(x)<b_0(x)$ on $(0,1)$. Indeed
$h(x)=2x+x^3+5x^5/6+O(x^7)$ by \eqref{eq:Ik}, and
\[
 b_0'-\frac{b_0}{b_0(1-x^2)-x}=\frac{x^4}{(1-x^2)^2}>0
\]
excludes a first contact by \eqref{eq:riccati}. Substitution
in \eqref{eq:ab} gives
\[
 a(x)<\frac12\left(\frac1{\sqrt{1-x^2}}-1\right)+\frac{x^2}4
                         <\frac{x^2}{2\sqrt{1-x^2}},
\]
where the difference in the last comparison is
$(1-\sqrt{1-x^2})^2/4$. Hence
\[
 f_u(1)<2\int_u^\infty\frac{\dd v}{\sinh(2v)}=\log\coth u .
\]
Now $\bar L_u(t)\ge t-f_u(1)>L_u(t)$ in the range
\eqref{eq:largeL}. Integration gives $R_s(u)>\bar R_s(u)$.
Use a positive maximizer in \eqref{eq:chi}, whose existence
was proved in Section~\ref{sec:price}, for the last assertion.
\end{proof}

The radial tests alone give an alternative passage to finite
height. In each cell of a fine fixed partition use
\eqref{eq:radallocate} with $x_i=|S_i|$ the modulus of its
phase average and $w_i$ the cell length. On the event
$|Z_J|\ge q$ one has $\sum_i w_i\omega(y_i)x_i\ge q-\eps$
for $y_i$ in the cell, with arbitrary fixed accuracy. For
the minimizing $u$ in \eqref{eq:radallocate}, use
$f_u(x_i)\ge h\omega(y_i)x_i-\bar L_u(h\omega(y_i))$ with
$h=\bar R_s(u)I'(q)$. The sum on the right of
\eqref{eq:radallocate} is at least
$\inf_{v\ge0}(2vd+\bar R_s(v)I(q))-O_q(\eps)$, by the
same integral as in \eqref{eq:Hopt}. The Riemann sum error
is uniform since $\bar L_u$ is 1-Lipschitz and $h\le I'(q)$.
For each vector of moduli the chosen radii give this lower
bound, up to another $\eps$, on the normalized log value of
the product of the tests throughout a neighbourhood. Use
\eqref{eq:Wprofile}, \eqref{eq:Wupper}, a finite subcover
and \eqref{eq:laurent} with strict slack in the length.

For the reverse direction one can prescribe the mean
$z_i=-m(H_0\omega(y_i))$ by \eqref{eq:bumpmean}.
The degree per $N$ in the limit of fine partitions and
arbitrarily small extra cost in \eqref{eq:bump} is then
$\int_J a(m(H_0\omega(y)))\,\dd y$. Over the full half-line
this integral is at most $\bar\chi_s I(q)$. In fact with
$h=\bar R_s(u)I'(q)$, testing the supremum for $I(q)$ at
$h$ and then the one for $\bar L_u(t)$ at $x=m(t)$ gives
\[
 I(q)(1-\bar R_s(u))\ge
 2\int_0^\infty\int_0^u a(m(h\omega(y))\sech v)\,\dd v\,\dd y .
\]
Divide by $2u$ and apply Fatou as $u\downarrow0$.
Transfer the product of the weights in \eqref{eq:bumpmean}
and its products with each $|S_i-z_i|^2$ by \eqref{eq:laurent}.
The means then concentrate at the prescribed values and
the log weight per $N$ there is at most $I(q)+o(1)$ in the
successive limits by \eqref{eq:Wprofile} and
\eqref{eq:meanprice}. When the available length strictly
exceeds $\bar\chi_s I(q)$, the unwanted translates beyond
$q+\eps$ can be subtracted by the radial upper bound, since
its exponent at this higher level is strictly larger than
$I(q)$ as in \eqref{eq:strict}.

\section{The radial coefficient as the abscissa varies}\label{sec:constant}

The following bounds on the sufficient length have different
ranges of usefulness. We derive the $s$-dependent estimate
and a first absolute bound here. We also reduce the best
uniform coefficient in \eqref{eq:radchi} to a single limiting
problem. This makes it possible to locate it within $0.001$.

\begin{prop}\label{prop:chi}
The coefficient $\bar\chi_s$ is nondecreasing on $1/2<s<1$.
It satisfies $\bar\chi_s<1/(2B_s)$ and
\[
 \lim_{s\downarrow1/2}\bar\chi_s=\tfrac12,\qquad
 \lim_{s\uparrow1}\bar\chi_s=\bar\chi_*,
             \qquad 0.749<\bar\chi_*<0.750 .
\]
The last pair of inequalities is proved in
Appendix~\ref{sec:absolute}. Independently of that calculation,
$\bar\chi_*<4/5$.
\end{prop}
The lower bound on $\bar\chi_*$ concerns only the radial
formula \eqref{eq:radchi}. Proposition~\ref{prop:radial}
and the estimate $\bar\chi_s<1/(2B_s)$ below finish
Theorem~\ref{thm:prices}. In particular the optimal coefficient
in \eqref{eq:chi} also tends to $1/2$ as $s\downarrow1/2$.
For the lower bound use $\chi_s\ge\lambda_s$ and
$D(t)/l(t)\to1/2$ at zero. After the substitution $t=y^{-s}$
the integral for $C_s$ diverges at that end as $s\downarrow1/2$,
while the parts bounded away from zero in the integrals of
both $l$ and $D$ stay bounded.

\subsection{A formula in terms of the slope}

Put $\beta=1/s-1\in(0,1)$ and $h_u=f'_u$ on $(0,1)$.
For $\tau=\tanh u$ we have
\begin{equation}\label{eq:slopes}
 h_u(x)=\frac2\pi\int_0^{\arccos\tau}
             h\big(x z(\theta)\big)\,\dd\theta,\qquad
 z(\theta)=\sqrt{1-\tau^2/\cos^2\theta}.
\end{equation}
At $u=0$ this reads $h_0=h$. For $u>0$ differentiate
$F_b(x)-2u a(b)$ at $b=x\sech u$. The terms from differentiating
$b$ cancel, leaving $2\int_0^b(x^2-v^2)^{-1/2}\dd a(v)$.
Insert \eqref{eq:aprime}. For $0<y<b$ the multiplier of
$h'(y)$ is
\[
 \frac2\pi\int_y^b\frac{v\,\dd v}
 {\sqrt{x^2-v^2}\sqrt{v^2-y^2}}
 =\frac2\pi\arccos\frac{\tau}{\sqrt{1-y^2/x^2}} .
\]
The angle on the right is the length of the set of $\theta$
in \eqref{eq:slopes} with $y<x z(\theta)$. Interchanging the
integrals once more proves the formula.

In particular $h_u$ is strictly increasing. We can write
$\bar L_u(t)=\int_0^1(t-h_u(x))_+\dd x$, by integrating up to
the maximizer in \eqref{eq:radKu}. Thus
\begin{equation}\label{eq:mellin}
 \bar K_s(u)=\frac1\beta\int_0^1 h_u(x)^{-\beta}\,\dd x .
\end{equation}
This follows by Tonelli's theorem, integrating
$(y^{-s}-h_u(x))_+$ in $y$. It includes the case in which
the maximizer of $tx-f_u(x)$ is 1.

\subsection{The estimate depending on $s$}

For a positive function $g$ on $(0,1)$ let
$M(g)=(\int_0^1g^{-\beta})^{-1/\beta}$. This mean is homogeneous
and concave. To see the latter, for a mixture of functions
$g_i$ normalize each by $M(g_i)$ and apply Jensen's inequality
to $t^{-\beta}$ with the original weights multiplied by
$M(g_i)$ and renormalized. Integration in $x$ gives
$M(\int g_i\,\dd\mu(i))\ge\int M(g_i)\,\dd\mu(i)$.
This argument applies directly when the means are positive
and their weighted sum is finite, as here. For $0<z<1$,
\[
 \frac{M(h(z\,\cdot))}{M(h)}
 =z^{1/\beta}\left(\frac{\int_0^1 h^{-\beta}}
                            {\int_0^z h^{-\beta}}\right)^{1/\beta}
 >z^{1/\beta}.
\]
Consequently for $u>0$,
\begin{equation}\label{eq:sechbound}
 \bar R_s(u)=\frac{M(h_u)}{M(h)}
  >\frac2\pi\int_0^{\arccos\tau} z(\theta)^{1/\beta}\,\dd\theta
  =\frac1{B_s}\int_u^\infty\sech^{p_s}v\,\dd v .
\end{equation}
For the last identity repeat \eqref{eq:ab}--\eqref{eq:fu}
with slope $x^{1/\beta}$ in place of $h$. Then $a(x)$ is
proportional to $x^{p_s}$, since $p_s=1+1/\beta$. The ratio
of $f_u$ to $f_0$ is the quotient of integrals on the right.
The same ratio for the derivatives is the angular integral
by \eqref{eq:slopes}.

The strict gain over the angular integral is $\gg_s u$ for
small positive $u$. Indeed restrict to $1/3\le z(\theta)\le2/3$,
where the gain in the preceding mean ratio has a positive
minimum. This interval of angles has length comparable to $u$
since $\cos\theta=\tau/\sqrt{1-z^2}$. Thus
$(1-\bar R_s(u))/(2u)$ stays strictly below $1/(2B_s)$ near zero.
It is strictly smaller at each positive $u$ by
\eqref{eq:sechbound}, and tends to zero at infinity. By
continuity $\bar\chi_s<1/(2B_s)$.

This also compares the upper bound \eqref{eq:shorter}
with the use of a single power. The normalized tail on the
right of \eqref{eq:sechbound} is at least $e^{-p_s u}$.
Indeed $\cosh(u+v)\le e^u\cosh v$. Replacing $\bar R_s(u)$ by
$e^{-p_s u}$ gives the smaller or equal cost
\[
 \begin{cases}
  I(q)(c/D)\big(1+\log(D/c)\big)&0<c<D,\\
  I(q)&c\ge D,
 \end{cases}
 \qquad D=p_s I(q)/2 .
\]
This is what the $2k$th moment gives with
$k/N\to\min(c,D)$, approaching the length bound from below.
For $q>0$, take $rI'(r)=2k/N$ and bound $z^{2k}$ for
$z\ge0$ by $(2k/(eNI'(r)))^{2k} e^{N I'(r) z}$ in
\eqref{eq:mean} and \eqref{eq:absmgf}. The cost at $q$ is
at least $I(r)+(2k/N)\log(q/r)+o(1)$, giving that expression.
For $0<c<D$ the improvement in \eqref{eq:shorter} over this
expression is strict, by attainment of its infimum and
\eqref{eq:sechbound}.

\subsection{The absolute estimate}

We first show that $k(x)=h(x)(1-x^2)/x$ is decreasing.
By \eqref{eq:riccati} the sign of $k'$ is that of
$2x-h(x)(1-x^4)$. The comparison function $b(x)=2x/(1-x^4)$
is below $h(x)=2x+x^3+O(x^5)$ near zero, by the series for
$I_0$. Also
\[
 b'-\frac{b}{b(1-x^2)-x}
       =-\frac{4x^2}{(1-x^2)(1+x^2)^2}<0 .
\]
At a first contact $h-b$ would have positive derivative,
which proves the claim.

Put $P=(1-x^2\sech^2u)^{1/2}$. In \eqref{eq:slopes} we can
bound $h(y)$ below for $y\le x$ by $k(x)y/(1-y^2)$. This gives
\begin{equation}\label{eq:compareslopes}
              \frac{h_u(x)}{h(x)}\ge1-\frac{\tau}{P}.
\end{equation}
Indeed for the slope $y/(1-y^2)$ formula \eqref{eq:ab} gives
$a(b)=((1-b^2)^{-1/2}-1)/2$, by substituting $y=b\sin\theta$.
Differentiate \eqref{eq:fu} and use $t=\tanh v$. The resulting
derivative is $x\int_\tau^1(1-x^2+x^2t^2)^{-3/2}\dd t$,
which is $x(1-\tau/P)/(1-x^2)$.

Write $D_u(x)=P/(P-\tau)$ and $J(u)=\int_0^1\log D_u(x)\dd x$.
Both $h_u^{-\beta}$ and $D_u^{-\beta}$ decrease in $x$.
The integral of their product on $(0,1)$ is therefore at least
the product of their integrals, as one sees by integrating
the product of their differences at two points. Hence
\[
 \bar R_s(u)^\beta
 =\frac{\int_0^1 h_u^{-\beta}(h_u/h)^\beta}
             {\int_0^1 h_u^{-\beta}}
 \ge \int_0^1 D_u^{-\beta}\ge e^{-\beta J(u)} .
\]
We have $J(0+)=0$ by dominated convergence, using
$D_u=P(P+\tau)\cosh^2 u/(1-x^2)$. For $u>0$,
$\partial_u\log D_u=1/P+\tau/P^2$. Integrating in $x$ gives
\[
 J'(u)=\cosh u\,\arccos(\tanh u)+\sinh u\,\log\coth(u/2).
\]
For $0<u\le1$ the right side is at most
\[
            \frac\pi2+u(\log(2/u)-1)+3u^2 .
\]
Indeed $\arccos(\tanh u)=\pi/2-\int_0^u\sech v\,\dd v
\le\pi/2-u/\cosh u$ and
$\log\coth(u/2)\le\log(2/u)+u^2/8$, using
$\log\cosh v\le v^2/2$. Now use the series bounds
$\cosh u\le1+u^2$, $\sinh u\le u+u^3/3$ and
$u\log(2/u)\le2/e$.

For $0<u<5/8$ it follows that
\begin{equation}\label{eq:elementary}
 J(u)\le\frac{\pi u}{2}+\frac{u^2}2\log(2/u)-\frac{u^2}4+u^3
                        <-\log(1-8u/5).
\end{equation}
For the strict inequality, keep only the first three terms
of the power series on the right. The difference divided by
$u$ is at least
\[
 \frac85-\frac\pi2
       +u\left(\frac{153}{100}-\frac12\log(2/u)\right)>0.
\]
Use $\log(2/u)=\log50+\log(1/(25u))<3+1/(25u)$,
since $e^4>50$, and $\pi<22/7$.

We obtain $(1-\bar R_s(u))/(2u)<4/5$ on this interval, and the
same is immediate for $u\ge5/8$.

\subsection{Reduction to a limiting mean}

Put $g_u(x)=h_u(x)/h(x)$. From \eqref{eq:riccati} we have
$xh'(x)/h(x)=1/(k(x)-1)$, increasing in $x$. Thus for every
$0<z<1$ the ratio $h(zx)/h(x)$ decreases in $x$. By
\eqref{eq:slopes} so does $g_u$ for $u>0$.
We have seen that $\bar R_s(u)$ is the power mean of order $\beta$
of $g_u$ for probability proportional to $h_u^{-\beta}\dd x$.
Increasing $\beta$ increases the mean in two steps. First
increase the order with the weight fixed, using Jensen's
inequality. Then multiply the weight by a decreasing function
of $x$ and normalize. This increases the average of the
decreasing function $g_u^\beta$ by the same covariance argument
as above. Hence $\bar R_s(u)$ is nonincreasing in $s$, proving the
monotonicity of $\bar\chi_s$.

As $\beta\uparrow1$ and $u>0$ is fixed, the weight concentrates
at zero. Indeed $h_u(x)\asymp_u x$ on $(0,1)$ by
\eqref{eq:slopes}, and $g_u(0+)=1-\tanh u$ by applying that
formula to the linear term at zero, or using \eqref{eq:compareslopes}
for the comparison slope to first order. Thus $\bar R_s(u)$ tends
to $1-\tanh u$. Let $u\downarrow0$ after taking the limit
at fixed $u$ for the lower bound $1/2$. The opposite bound
follows from $B_s\to1$.

As $\beta\downarrow0$ the limit is
\[
             \bar R_*(u)=\exp\left(\int_0^1\log g_u(x)\,\dd x\right).
\]
Indeed $1<k(x)\le2$, so $h(x)\asymp x/(1-x^2)$ and both
integrals of the negative powers in \eqref{eq:mellin} can
be differentiated at zero by domination. The two suprema
over $s$ and $u$ commute, giving
\begin{equation}\label{eq:limitprice}
            \bar\chi_*=\sup_{u>0}\frac{1-\bar R_*(u)}{2u}.
\end{equation}
Here $\bar R_*$ is continuous at every $u>0$ by the same bounds
locally in $u$. We have $\bar R_*(u)\ge e^{-J(u)}$ by
\eqref{eq:compareslopes}. The quotient in \eqref{eq:limitprice}
is strictly below $4/5$ at each $u>0$, has limit superior
at most $\pi/4$ at zero by \eqref{eq:elementary} and tends
to zero at infinity. This proves the first absolute bound.

\section{The limiting radial coefficient to within one thousandth}\label{sec:absolute}

We finish Proposition~\ref{prop:chi} by proving
$0.749<\bar\chi_*<0.750$. The comparison with $x/(1-x^2)$ in
Section~\ref{sec:constant} loses a little too much in
\eqref{eq:slopes}. We keep the same pole and change the
numerator. A differential inequality certifies the direction
of the comparison. The remaining computations use only
rational arithmetic. All finite decimals in the proof are
exact.

\subsection{A test for a comparison slope}

Put $t=x^2$, $K(t)=k(\sqrt t)$. For a polynomial $P$ positive
on $[0,1]$, form
\begin{align*}
 E&=(1+t)P+2t(1-t)P',\\
 G&=P'E^2+P^2\big(E+(1-t)E'\big).
\end{align*}
If $E,G>0$ on $[0,1]$, replacing $h(x)$ by $xP(t)/(1-t)$
in the ratio $g_u=h_u/h$ computed by \eqref{eq:slopes}
gives a lower bound. If $E>0$ and $G<0$, the replacement gives
an upper bound.

Indeed by \eqref{eq:riccati} we have
\[
 -\frac{K'}K=\frac{(1+t)K-2}{2t(1-t)(K-1)} .
\]
The right side increases in $K>1$ for $0<t<1$. The value
of $K$ at which $(K/P)'=0$ is $F=1+(1-t)P/E$. Moreover
$(F/P)'=-G/(P^2 E^2)$. For $G>0$ we have $K\ge F$, since on
any component where $K<F$, $K/P$ would increase from equality
at the left endpoint while $F/P$ decreases. Here $K(0)=F(0)=2$.
Thus $K/P$ is nonincreasing. In \eqref{eq:slopes} the numerator
uses only arguments of $h$ smaller than $x$, proving the lower
bound. Reversing the signs proves the other assertion.

Put $\tau=\tanh u$, $z=\tau^2$, $B_t=(1-(1-z)t)^{-1/2}$.
Given $P$, define
\begin{equation}\label{eq:polinputs}
 Q(t)=\frac{P(t)-P(1)}{1-t}=\sum_j q_j t^j,\qquad
 W(t,z)=\sum_j q_j t^j
            \sum_{i=0}^j\frac{\binom{2i}i}{4^i}(1-z)^i .
\end{equation}
The ratio for the replacement slope is
\begin{equation}\label{eq:replace}
 1-\tau B_t+\tau C,\qquad
 C=\frac{1-t}{P(t)}\big(B_t Q(t)-W(t,z)\big).
\end{equation}
To see this, the ratio for $x/(1-x^2)$ is $1-\tau B_t$
by the calculation in \eqref{eq:compareslopes}. Comparing
coefficients of its transformed series at zero, the slope
$x^{2j+1}$ has ratio $1-\tau\sum_{i=0}^j4^{-i}\binom{2i}i(1-z)^i$.
The angular integral acts linearly on slopes. Now use
$P(t)/(1-t)=P(1)/(1-t)+Q(t)$.

\subsection{The polynomial and the sign checks}

We found the polynomial by approximating a slight perturbation
of $K$ in Chebyshev polynomials. Only the following integer
coefficients are needed. Set $S=10^9$ and
$P(t)=\sum_{j=0}^{17}c_j T_j(2t-1)$, where
$T_0(y)=1$, $T_1(y)=y$, $T_{j+1}(y)=2yT_j(y)-T_{j-1}(y)$.
The list of $c_j$, in order across each row, is
\[
\begin{array}{rrrrrr}
1473397979&-519067086&23857003&21424218&4784962&-1525040\\
-1792885&-593116&167544&295555&142024&-5794\\
-57085&-40743&-8998&9278&11181&5353 .
\end{array}
\]
In particular $P(0)=1999999100$ and $P(1)=1001004350$.
We check positivity on $[0,1]$ for
\begin{equation}\label{eq:psigns}
 P,\ E,\ G,\ -P',\ P+(1-t)P',\ W(t,0),\ S/200-\partial_t W(t,0).
\end{equation}
Also, on $0\le t\le1$, $0\le z\le1/25$ the polynomial
\begin{equation}\label{eq:two}
              3S/2-\frac{W(t,z)-W(t,0)}{tz}
\end{equation}
is positive. The quotient cancels exactly by \eqref{eq:polinputs}.

Here and below the following finite test verifies the signs.
For each $i=0,\ldots,m-1$ substitute
\[
 t=\frac{i+(i+1)r}{m(1+r)},\qquad z=\frac{v}{25(1+v)}
\]
and clear each denominator to the degree in its variable.
Use $m=16$ for \eqref{eq:psigns} and \eqref{eq:two}. All
coefficients are strictly positive, including the top powers
which give the right endpoints. For clarity, the entire test
for a variable with substitution $a/b$ is to start with
$H=p_d,D=1$ for input $\sum_{j=0}^d p_j t^j$ and run
\[
         D\gets bD,\qquad H\gets aH+p_jD
                  \qquad(j=d-1,\ldots,0).
\]
For \eqref{eq:two} first do this in $z$ at degree 15, then
in $t$ at degree 15 for each coefficient in $v$. Test each
resulting coefficient against zero.

\subsection{A lower bound for the gain}

Suppose $0<u\le b\le1/5$. We bound the improvement over the
estimate $\bar R_*(u)\ge e^{-J(u)}$ of Section~\ref{sec:constant}.
Throughout the computation divide $0\le x\le1$ into $n=8192$
equal intervals. In interval $i$, $0\le i<n$, write
$l=(i/n)^2$, $r=((i+1)/n)^2$ for the endpoints in $t$.
Use the notation $[v]_d=\lfloor dv\rfloor/d$. Form
\begin{align*}
 y&=\left[(1-(1-b^2)l)^{-1/2}\right]_{10^7},\\
 a&=\left(\left(1-\frac{P(1)}{P(r)}\right)y
        -\frac{1-l}{P(l)}
          \left(W(l,0)+\frac S{100n}+\frac{3S}2 b^2 r\right)\right)_+,
                         \qquad d=y-a/2 .
\end{align*}
We have $B_t\ge y$ and $C_+\ge a$. Indeed $P$ and $(1-t)/P$
are decreasing, $\partial_t W(t,0)< S/200$ and $r-l\le2/n$.
Apply \eqref{eq:two} with $z\le b^2$. Since $0\le a\le y$
and $\tau y<1$, \eqref{eq:compareslopes} and \eqref{eq:replace}
give
\begin{equation}\label{eq:gainapp}
 \log\frac{g_u(x)}{1-\tau B_t}
 \ge\log\left(1+\frac{\tau a}{1-\tau y}\right)
 \ge\frac{\tau a}{1-\tau d}
 \ge\tau a(1+\tau d+\tau^2d^2).
\end{equation}
The middle inequality uses $\log(1+r)\ge2r/(2+r)$ for
$r\ge0$, by differentiation.

For each of the following three $b$, summing
$\lfloor 10^6 a d^j\rfloor$ over $i=0,\ldots,n-1$ gives
\[
\begin{array}{crrr}
\toprule
 b&j=0&j=1&j=2\\ \midrule
 1/20&715811157&1213348373&2597933199\\
 2/25&705554118&1178638105&2397129207\\
 1/5 &625232403& 974912864&1687342259\\
\bottomrule
\end{array}
\]
The entries require only integer operations. In particular
$d[v^{1/2}]_d$ is the integer square root of $\lfloor d^2 v\rfloor$.
After division by $10^6n$ the three columns dominate the
first three constants $A,B,C_2$ on the corresponding row below.
Use each row on the interval of $u$ ending at $b$ and starting
at the preceding $b$, starting at zero in the first row.
\[
\begin{array}{cccccc}
\toprule
 b&A&B&C_2&v&H\\\midrule
 1/20&0.08735&0.148&0.31&1/32&4.16\\
 2/25&0.086&0.14&0.28&1/20&3.69\\
 1/5&0.076&0.118&0.20&2/25&3.22\\
\bottomrule
\end{array}
\]
Since $\tau\ge u-u^3/3$, put $D=1-b^2/3$ to obtain from
\eqref{eq:gainapp}
\begin{equation}\label{eq:gainlower}
       (J(u)+\log \bar R_*(u))/u\ge D(A+B D u+C_2 D^2u^2).
\end{equation}

\subsection{The upper endpoint}

For $0<u\le1/4$ the bound for $J'$ before
\eqref{eq:elementary} holds with $u^2$ in place of $3u^2$.
Indeed use $\cosh u\le1+0.51u^2$, $\sinh u\le u+u^3/5$
by the series, and $u\log(2/u)\le(\log8)/4$. The coefficient
of $u^2$ is at most
$0.51\pi/2+(\log8)/20+(1+1/80)/32<1$.
By integration and three terms of the logarithm series,
\begin{equation}\label{eq:gainneeded}
 \frac{J(u)+\log(1-3u/2)}u
       \le 0.0708+\frac u2\log(2/u)-\frac{11}8u-\frac{19}{24}u^2.
\end{equation}
For $u\le1/5$ use the row of the second table containing $u$.
We have $u\log(2/u)\le v+(H-1)u$ by the tangent inequality
for the logarithm and $e^H>2/v$. For this last check sum
the exponential series up to degree 22. With this replacement
the right side of \eqref{eq:gainlower} exceeds that of
\eqref{eq:gainneeded} by more than $10^{-4}$.
Indeed the difference is a quadratic. Evaluating at the
vertex if inside the interval and otherwise at the nearer
endpoint gives, rounded down in millionths, $108,1161,872$
respectively.

For $1/5\le u\le1/4$ the right side of \eqref{eq:gainneeded}
is already negative since $\log 10<2.31$. For $1/4\le u<2/3$
use \eqref{eq:elementary}, which replaces $19/24$ by $1/8$
in this bound, and $\log 8<2.1$. It follows that
$\bar R_*(u)>1-3u/2$ for all $u>0$, using positivity for $u\ge2/3$.
The margin in the first interval gives a strict inequality
also for the limit superior of the quotient in
\eqref{eq:limitprice} as $u\downarrow0$. By continuity and
the bound at infinity, $\bar\chi_*<3/4$.

\subsection{The lower endpoint}

To see how close this bound is for the formula
\eqref{eq:limitprice}, take $\tau=3/100$ and $u=\operatorname{arctanh}\tau$.
Write $z=\tau^2$, $A=1-z$, $V_t=\sqrt{1-At}$.
Use $P_-=(2000-3t-3t^2)P$, $S_-=2000S$, forming
$E_-,G_-,Q_-,W_-$ by the same rules as for $P$.
Here $W_-$ denotes the univariate polynomial with $z$ fixed.
The coefficient test above, with $m=32$ in $t$ only,
gives positivity on $[0,1]$ for
\[
 P_-,\quad E_-,\quad -G_-,\quad -P_-',\quad Q_-,\quad W_-,
       \quad S_-/100-Q_-',\quad S_-/100-W_-'.
\]
Thus the comparison is now an upper bound. Since
$V_t^2-\tau^2=A(1-t)$, \eqref{eq:replace} gives
\[
 \frac{g_u(x)}{1-\tau/V_t}\le1+\tau D_t,\qquad
 D_t=\frac{(Q_-(t)-V_t W_-(t))(V_t+\tau)}{A P_-(t)} .
\]
On the same $n=8192$ intervals use
\[
 v=[V_r]_{10^7},\quad y=[V_l]_{10^7}+10^{-7},\quad
 q=Q_-(l)+S_-/(50n),\quad w=W_-(r)-S_-/(50n).
\]
We have $w>0$ on each interval by direct substitution.
The signs above give $Q_-(t)\le q$, $W_-(t)\ge w$ and
\[
             D_t\le d=\left(\frac{(q-vw)(y+\tau)}
                                        {A P_-(r)}\right)_+ .
\]
The sum of $\lceil10^6 d\rceil$ over the $8192$ intervals
is $767680832$. Hence $\int_0^1 D_t\dd x<0.09372$ and
$-\log \bar R_*(u)\ge J(u)-0.09372\tau$.

To finish, $0.030009<u<0.03000901$ by the series for
$\operatorname{arctanh}$, and $\log(2/u)>4.199$ by summing
the exponential series through degree 22 and bounding the
rest by a geometric sum. In $J'(v)$ use
$\arccos(\tanh v)\ge\pi/2-v$ and $\coth(v/2)\ge2/v$.
Together with $3.14159<\pi<3.1416$ these give
\[
 J(u)\ge\pi u/2+(u^2/2)\log(2/u)-u^2/4+\pi u^3/12-u^4/8
                                >0.0488105 .
\]
For $r=1.498u$, use six terms of $-\log(1-r)$ and remainder
at most $r^7/(7(1-r))$. We obtain
\[
       -\log \bar R_*(u)>0.0488105-0.03\cdot0.09372
                           >0.045996>-\log(1-1.498u).
\]
This proves $\bar\chi_*>0.749$.

The finite checks above can be reproduced with integer and
fraction operations and integer square roots. A run with
arbitrary-precision integers in standard Python took about
four seconds and less than $20$ MiB of resident memory on
one machine. The input consists of the displayed polynomial
and rational parameters only. No numerical evaluations of
inverse Bessel functions are required.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched the
literature, wrote the manuscript and prepared the sources.
Numerical checks covered the transforms, radial polynomials,
parametrization of Figure~\ref{fig:curve}, mass over a period
and costs of finite phase profiles.
For each of Appendices~\ref{sec:fourier} and~\ref{sec:absolute},
two Python implementations checked the finite bounds using
rational arithmetic. Lean with Mathlib checked the finite
rounding step given the active degrees and gains, the
algebraic sign following \eqref{eq:strictvariance}, the
inequality \eqref{eq:cubic}, the scalar comparisons in
\eqref{eq:lastG} and \eqref{eq:tailmargin}, and the passage
from the integrated bound after \eqref{eq:partialG} to a
strict bound for $R_s$. It also checked the finite radial allocation from the cell
inequalities, the logarithmic comparison in \eqref{eq:elementary},
the scalar differential comparison principle and its two
algebraic identities, and the scalar bound in \eqref{eq:gainapp}.
For finite phase spaces Lean checked the logarithmic dual
inequality after normalization and the sum of the two log
potentials for a coupling with prescribed marginals.
It also checked the passage from the assumed height bound
to a lower bound for a single frequency gap.
The estimates for the transforms, the probability arguments
and the results on zeros have written proofs.
No independent review or human verification is claimed.

\phantomsection

\end{document}